\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz,pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric}
\usepackage[colorlinks=true,linkcolor=blue!70!black,citecolor=blue!70!black,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Hidden Symmetries Quadruple With Each Independent Two-Plane Abelian Surface},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Splitting Fields and Solvable Kernels for Abelian Surfaces]{Hidden Symmetries Quadruple With Each Independent Two-Plane Abelian Surface}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.1\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25388312}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/WAGQQ.YMGUI}{mathpreprints.org/WAGQQ.YMGUI}
\end{center}
\vspace{0.35\baselineskip}

\begin{abstract}
This is Part~II of a series on Chebotarev--Sato--Tate laws for abelian surfaces in towers of number fields. For $r$ abelian surfaces with real multiplication or two elliptic factors whose $2r$ geometric planes are pairwise projectively independent, the simultaneous splitting field of the Frobenius polynomials over a fixed field containing the coefficient fields has degree $4^r$ at a set of primes of conditional natural density one, in every positive-density class with prescribed components. The individual splitting groups are the intransitive Klein group and the dihedral group of order eight on the ordered component, and the transitive Klein group on the exchanging component. For the restriction of scalars of a non-CM elliptic curve along a quadratic extension, with geometrically nonisogenous conjugates, we give a two-primary line-induction criterion on solvable kernels. The semicircle laws of Part~I hold on positive unions of the resulting parts, and for an unrestricted kernel the inert trace has second moment one in each exchanging class. Over $\mathbb Q$, for a mixed point field whose imaginary quadratic ordering field is the whole totally real or CM part of its solvable closure, the groups reachable under the full native line criterion have exactly the orders twice an odd number; every finite group of such an order occurs, with unbounded Fitting height. A two-primary centralizer condition extends the joint laws of Part~I to such solvable kernels. We also treat individual cycles of primes in fields of general degree.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.1}{5.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_splitting-fields-solvable-kernels-abelian-surfaces/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}[topsep=1pt,itemsep=0pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 21:53 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25330831}{doi:10.5281/zenodo.25330831} (latest \href{https://doi.org/10.5281/zenodo.25330830}{25330830}) $\cdot$ \href{https://github.com/david44hello/paper_splitting-fields-solvable-kernels-abelian-surfaces/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04533}{Hexagon 2612.04533}
\item \textbf{2026-12-18, 16:47 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25388312}{doi:10.5281/zenodo.25388312} $\cdot$ \href{https://github.com/david44hello/paper_splitting-fields-solvable-kernels-abelian-surfaces/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 12:40 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25566214}{doi:10.5281/zenodo.25566214} $\cdot$ \href{https://github.com/david44hello/paper_splitting-fields-solvable-kernels-abelian-surfaces/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_splitting-fields-solvable-kernels-abelian-surfaces/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 36 of 38 checked statements are proved unconditionally (six~Section~5 multiquadratic, simultaneous splitting-degree, quartic-radicand, trace-count, and splitting-group results, thirteen~Section~6 part-partition, solvable finite-group realization, sign-kernel, involution-conjugacy, centralizer-test, obstruction-example, and folded-semicircle results, eight~Section~7 cosine-integral, Fourier-coefficient, integer-vector, direction, and Chebyshev-positivity results, three~Appendix~A phase, path-form, and character-identity results, and six~Appendix~B exponent, recurrence, Hasse-coefficient, polynomial-row, trace-determinant, and mod-11 curve results), and 2 (the density-one splitting-degree statement of~Theorem~C and the twice-odd index statement of~Section~6.8(c)) are proved from unformalized results of this paper (geometric upper-density Chebotarev bounds of~Section~5.1 on nonempty radicand-product square events and eventually nonempty samples for~Theorem~C, and the native-containment step of~Section~6.1 and subnormal generation by complex conjugation for~Section~6.8(c)), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The arithmetic content of~Theorems~C and~D, Galois representations, Chebotarev--Sato--Tate laws on solvable kernels, field constructions and Fitting height in~Section~6.7, analytic arguments of~Sections~5.2--7.4, Lemma~A.1, Propositions~A.2--A.4, and completed L-function equations of~Appendix~B are not formalized as stated.}
}
\setcounter{footnote}{2}

\section*{Introduction}

This paper is Part~II of a series on Chebotarev--Sato--Tate laws for abelian surfaces in towers of number fields. Part~I \cite{PartI} proves the joint laws for all $33$ nongeneric Sato--Tate groups of abelian surfaces over $\mathbb Q$ in such towers (Theorem~A) and the inert semicircle laws of a quadratic restriction (Theorem~B). Here we determine the simultaneous splitting degree $4^r$ for independent two-plane surfaces (Theorem~C), and we push the laws of Part~I to solvable kernels by a line-induction criterion (Theorem~D). Part~III \cite{PartIII} treats the $S_5$ and wreath-product twists (Theorem~E), and Part~IV \cite{PartIV} the moments of generic and mixed-signature surfaces (Theorems~F--I).

Every part of the series retains the numbering of sections, theorems and displayed equations of the whole series. This paper consists of Sections~5--7 and Appendices~A and~B. References to Sections~2--4, to Theorems~A and~B and to displays numbered $(2.x)$--$(4.x)$ are to Part~I. References to Sections~8--9 are to Part~III, and references to Sections~10--13 are to Part~IV. For the reader's convenience we recall the setting of Part~I.

\needspace{4\baselineskip}
\subsection*{The setting}
All extensions in the statements are finite. A tower is a succession of cyclic extensions, possibly empty. Solvable Galois steps are allowed by refinement. A metabelian group has abelian commutator subgroup. A CM field is a totally imaginary quadratic extension of a totally real field. We work in a fixed algebraic closure and take the indicated composita there. By a class we mean a conjugacy class. We count primes by absolute norm on the current base and may always delete finitely many places.

We specify the joint law. For an abelian variety over $M$ and a finite Galois extension $P/M$ take the algebraic monodromy group of the rational Tate module together with the finite quotient $\Gamma=\operatorname{Gal}(P/M)$, using a faithful representation of the finite group. Extend scalars to an algebraic closure and then to the complex numbers. Take a maximal compact subgroup of the kernel of the polarization similitude, retaining the finite coordinate. We call this the joint compact group. In the cases used here the connected group has all scalar homotheties before taking that kernel. The kernel on the connected group is connected, as is also seen from the Hodge--Tate cocharacter pairing to one with the similitude. The explicit groups below verify these assertions. The joint group maps onto $\Gamma$. With $\mathcal C\subseteq\Gamma$ a class, the predicted probability on the compatible components is the restriction of Haar probability to its inverse image, divided by $|\mathcal C|/|\Gamma|$. Equivalently, pull back the compact group and the finite group over their actual common component quotient. This uses the fact that restriction to a finite extension does not change the connected algebraic group. In particular it does not assign independent probabilities to two copies of a common sign.

Write $g_v$ for the semisimple Frobenius conjugacy class after division by $(\mathrm N v)^{1/2}$ on the Tate module, and $s_v$ for the finite Frobenius. We use the compatible arithmetic or dual geometric convention specified in \S2.1. For any continuous class function $f$ on the joint compact group $J$, the assertion is

\begin{equation}\label{eq:1.2}\tag{1.2}
\lim_{X\to\infty}
 \frac{\displaystyle\sum_{\substack{\mathrm N v\le X\\s_v\in\mathcal C}}
               f(g_v,s_v)}
      {\displaystyle (|\mathcal C|/|\Gamma|)\operatorname{Li}(X)}
  =\frac{|\Gamma|}{|\mathcal C|}
      \int_{J} \mathbf{1}_{\mathcal C}(s) f(g,s)\,d(g,s).
\end{equation}
Here $d(g,s)$ denotes Haar probability. When an element of the finite image is fixed as representative the allowed conjugations on the compact coordinate include the marking action of its centralizer. We shall prove the ordered assertions before forgetting such markings. Away from ramification Chebotarev gives the denominator asymptotic.

\textbf{Terminology.} A finite \emph{record} is a finite Galois quotient kept together with Frobenius. A \emph{native line} is a unitary Hecke character of the field in use, with no descent requirement. A \emph{part} in Theorem D is one of the sets of elements indistinguishable by the specified line inductions, before taking conjugates. The joint compact group in (1.2) is as defined above, and towers are as in (1.3) below.

Throughout, $F$ is the base field, $R/F$ is a totally real or CM Galois extension and $K/F$ is a metabelian Galois extension of any signature. Take
\begin{equation}\label{eq:1.3}\tag{1.3}
F\subseteq X_0\subseteq R,\qquad Y/X_0\ \text{a tower},
       \qquad Y\subseteq M\subseteq P=YRK.
\end{equation}
Both $M$ and $Y$ may be nonnormal over $F$. Theorem~A of Part~I asserts (1.2) on these fields for every abelian surface over a totally real or CM field $F$ with nonscalar geometric endomorphisms, under the ordering hypothesis stated there. Statements about classes refer to the relative group $\operatorname{Gal}(P/M)$.

\needspace{4\baselineskip}
\subsection*{Main results}

\setcounter{maintheorem}{2}
\begin{maintheorem}\label{thm:C}
For $r$ surfaces as in Theorem A with algebras $\mathbb Q^2$ or real quadratic fields, assume the $2r$ geometric planes are pairwise projectively independent on every open subgroup. Fix any number field containing the real quadratic coefficient fields. In every positive-density finite class with a prescribed tuple of components, the simultaneous splitting field of the arithmetic Frobenius polynomials over this fixed field has degree $4^r$ at a set of conditional natural density one. This holds on every fixed finite extension of the base. On the ordered component the individual rational splitting groups in the two cases are the intransitive Klein group and the transitive dihedral group of order eight. On the exchanging component they are both the transitive Klein group.
\end{maintheorem}
Section 5 proves this by many independent reductions of the two-dimensional systems. The statement for arbitrary $r$ concerns splitting fields. For angles we give the precise mixed moments accessible by the available tensor products, and full joint laws when the two surfaces each have just one independent binary factor.

\begin{maintheorem}\label{thm:D}
Let $D/F$ and $A/D$ be as in Theorem B, with $A$ geometrically nonisogenous to its conjugate. In a finite Galois extension $L/F$ containing $D$, let $N$ be the solvable kernel over a totally real or CM Galois subfield containing that field. Write $y$ for the two-primary part of an element $g$, $d=1$ on the ordered side and $d=2$ on the exchanging side. Put $A_g=S_{N\langle y^d\rangle}(y^d)$, the least subnormal subgroup there containing $y^d$. The criterion concerns the reach of this line-induction argument. It gives no necessary condition for equidistribution itself. The parts $gA_g'$ give exactly the class functions accessible by the line inductions of \S6.1. All the conditional laws of Theorem B in the independent case hold on positive unions of conjugate parts. For an unrestricted such kernel the inert trace has second moment one in each exchanging class. Over $\mathbb Q$, for the group $H/B$ of \S6.8(c) associated to a mixed point field with imaginary quadratic ordering field equal to the entire totally real or CM portion of its solvable normal closure, the groups between the point field and its smallest enclosing tower obtainable under the full native line criterion have precisely the orders twice an odd integer. Every finite group of such an order occurs, with arbitrarily large Fitting height of the closure.
\end{maintheorem}
The square in Theorem D reflects the return to the ordered field. We need a root-exchange argument in density measured on the lower field. Section 6 proves the theorem and gives exact equations under additional layer hypotheses. Section 7 treats marked cycles in fields of general degree. It gives the first moment for independent cubic and quartic cycles and full distributions in the indicated short geometric periods. A stronger integer-order criterion there is conditional.

\needspace{4\baselineskip}
\subsection*{Relation to earlier work}
For ordinarity we use the criterion of Sawin \cite[Theorems 2.1 and 2.3]{Saw}. In the connected absolutely simple setting, Zywina \cite[Theorems 1.2 and 1.5]{Zy} gives the Weyl group after adjoining a fixed extension of the splitting field of the group, under the Mumford--Tate hypothesis. This already gives, on the ordered real multiplication side after adjoining the coefficient field, the two independent root flips. In that case the coefficient interchange also acts over the rationals. Theorem~C treats in addition the product algebra $\mathbb Q^2$, the exchanging component and the joint degree $4^r$. The simultaneous assertions for $r\ge2$ require independence across surfaces.

\textbf{Guide to the proofs.} Section~5 proves Theorem~C by many independent reductions of the two-dimensional systems. Section~6 proves Theorem~D; \S6.8(b) extends Theorem~A to the solvable kernels satisfying (6.13), and \S6.9 gives exact equations under additional layer hypotheses. Section~7 treats marked cycles of primes in fields of general degree. Appendix~A collects the simultaneous local comparison and Appendix~B the odd-degree twist argument used in \S6.9.

\setcounter{section}{4}
\section{Splitting fields, reductions and joint moments}\label{sec:5}

\needspace{4\baselineskip}
\subsection{Frobenius polynomials and geometric simplicity}\label{subsec:5.1}
\begin{theorem}
Take $B/F$ in \S4.3(a)--(b) with geometric endomorphism algebra either $\mathbb Q^2$ or a real quadratic field $M$. Write $D/F$ for the permutation field, possibly trivial. Retain the totally real or CM assumptions there. Take \textbf{any} finite $Y/F$ and any finite Galois class record over $Y$. In each positive-density relative class refined by the action on $D$, the following hold with conditional natural density one, counting by norm on $Y$. Here simple and split refer to isogeny over the stated residue field, and the group is for the arithmetic quartic over the rationals.
\end{theorem}
\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\toprule
Condition & Quartic and splitting group & Reduction \\
\midrule
Ordered, algebra $\mathbb Q^2$ & Two distinct irreducible quadratics, Klein four with two orbits & Ordinary product of two geometrically nonisogenous elliptic curves \\
Ordered, algebra $M$ & Irreducible quartic, dihedral of order eight & Ordinary and geometrically simple \\
Exchanging, either algebra & Irreducible quartic, transitive Klein four & Ordinary and simple, isogenous to an elliptic square over the quadratic residue extension \\
\bottomrule
\end{tabular}
\end{center}
For each \textbf{fixed} number field $P$ containing $M$ when relevant on the ordered real multiplication side, the splitting field still has degree four over $P$ after composition, in all three rows. In the last row one need not include $M$. Consequently the splitting fields occurring in each existing row of any given class can successively be chosen independent over their forced field, even inside any positive-proportion angle window supplied by \S3.1 or \S6.2 with null boundary. There is no quantitative uniformity in the changing $P$. This algebraic density-one result does not need the full angular law for the arbitrary $Y$ or finite record chosen here.

\needspace{3\baselineskip}
\noindent \textbf{(a) What can be discarded.}

It suffices to establish density-zero exceptions over $F$ separately on the two components. In $Y$ the primes of relative degree exceeding one cost $O(\sqrt X)$ through norm $X$. At degree one the polynomial and component are unchanged, and the number over any prime is bounded. Any class in the statement has its own positive Chebotarev density. Thus a zero-density exceptional set over $F$ suffices even without proving angular equidistribution in that new class.

We apply the ordinary-prime criterion of \cite[Theorems 2.1 and 2.3]{Saw} component by component. Here is its trace calculation in the present notation.

On $F$ discard primes not of absolute degree one. Write $q=p$ for the remaining rational prime norm. In the monic arithmetic polynomial write $a_2$ for the coefficient of degree two. Except on a set of density zero, $p\nmid a_2$. Indeed otherwise $a_2/p$ would be an integer in $[-6,6]$. On each component this trace of the exterior square divided by the similitude is a nonconstant algebraic function by the two independent special linear planes. Its compact expression is $2+xy$ or $-z$, respectively. Use algebraic Chebotarev for the finitely many levels. This is exactly ordinarity for a surface, since the degree of the reciprocal Frobenius polynomial modulo $p$ counts unit roots and the Newton polygon has reciprocal slopes. The same argument on the ordered component excludes any quotient of distinct root positions being a root of unity. Indeed the orders are uniformly bounded by the degree of a quartic splitting field. For each possible order the discriminant of the corresponding powered list is not identically zero, by independent diagonal tori. This also excludes repeated roots there.

\needspace{3\baselineskip}
\noindent \textbf{(b) Ordered primes.}

Over $D$ write the two quadratics as $X^2-a_j X+q$. In the product case both $a_j$ are rational integers. In the real multiplication case they are the two embeddings of an element of $M$ by the endomorphism trace comparison of \S4.3. They are distinct at the retained primes. Their two discriminants are independent square classes over any prescribed $P$ as in the statement, outside a set of density zero.

For precision choose arbitrarily many sufficiently large primes $l$ split completely in the normal closure of $P$ and the coefficient data as in \S6.2(a). The product of the two residual special linear groups occurs jointly at every selected prime and independently across the primes. In a fixed determinant coset of $\mathrm{GL}_2(\mathbb F_l)$ both signs of the nonzero discriminant have proportions bounded below uniformly in the determinant. Count nonrational pairs of prescribed norm for the nonsplit case, and pairs $(a,q/a)$ of distinct elements for the split case. The centralizers have orders $l^2-1$ and $(l-1)^2$ respectively. Thus for any nonempty subset of the two discriminants their product has a fixed positive probability of being a nonsquare in each reduction, independently conditional on the determinant cosets. Chebotarev gives upper density bounded by $(1-c)^r$ for some $c>0$ and $r$ selected primes for that product to be a square in $P$. Let $r$ increase, and use the three possible subsets. This is the two-coordinate splitting calculation, also valid for the two coefficient embeddings by the independence verified in \S4.3. Count marked degree-one primes over the ordered field and project back.

This gives the first group assertion. Over $M$ the degree is four as well. In the real multiplication case the rational splitting field contains $M$, since it contains the sums of the two reciprocal pairs, which are distinct conjugates. The two flips over $M$ are independent and a rational automorphism exchanges the two pairs. This is the full group of order eight preserving that pairing, transitive on the four roots. Transitivity persists on every powered list since its positions never coalesce. The reduction is thus simple over every finite extension, since a proper isogeny factor would factor a powered polynomial. In the product case the geometric nonisogeny of the two reductions follows by the same no-collision assertion and the necessary equality of their powered polynomials for an isogeny.

\needspace{3\baselineskip}
\noindent \textbf{(c) Exchanging primes.}

Write the polynomial as

\[
X^4-a X^2+q^2 .
\]
Here $a$ is the trace of the product of the two off-diagonal blocks and is rational integral, even for the real multiplication case. The four roots are $\alpha,-\alpha,\beta,-\beta$ with $\alpha\beta=q$. The splitting field is

\begin{equation}\label{eq:5.1}\tag{5.1}
\mathbb Q\big(\sqrt{a+2q},\sqrt{a-2q}\big).
\end{equation}
Indeed the square roots are $\alpha+\beta,\alpha-\beta$. We must exclude a square in $P$ of either radicand or their product. The nonsplit binary discriminant test alone would only exclude the product.

Take the second residual lattice to be the transport of the first by a chosen exchange. Its square preserves the first lattice. Keep the multiplier $q\bmod l$ fixed in each coset calculation. At a selected prime $l$ the product of the off-diagonal blocks is uniform on the determinant-$q^2$ coset after conditioning on a coset of the full joint special linear groups as in \S6.2. Its trace $a$ therefore has probability at least $1/(l+1)$ at every value except possibly $\pm2q$. For a regular trace this follows from the two centralizer orders in \S5.1(b) and the determinant-coset order $l(l^2-1)$. Thus each of $a+2q$ and $a-2q$ is a nonsquare with probability bounded below since translation preserves the number of nonsquares. Their product is the usual discriminant with the same lower bound. Apply the independent-prime Chebotarev argument of \S5.1(b) on the exchanging coset. This proves degree four for (5.1) after any fixed composition. The flips act transitively on the four roots, hence the quartic is irreducible. Its square-power polynomial is $(X^2-aX+q^2)^2$. By ordinarity $p\nmid a$, and the strict Weil bound follows since equality would force divisibility. Waterhouse \cite[Theorem 4.1]{Wat} supplies the ordinary elliptic curve of trace $a$ over the field of size $q^2$. Tate's finite-field isogeny theorem \cite{TaF} now gives the asserted square over that quadratic residue extension.

\needspace{3\baselineskip}
\noindent \textbf{(d) Simultaneous arithmetic statement for any finite list.}

Take $r$ surfaces of the theorem on the same ground field, and assume all $2r$ geometric binary positions are independent in the projective sense over a common ordering field. It suffices in addition to the individual assumptions that there be no geometric homomorphisms between distinct surfaces. Indeed a projective identification on an open subgroup becomes an actual identification on a further open subgroup by the determinants and then contradicts Faltings. Fix a positive class in any finite record with a prescribed compatible tuple of components. Enlarge $P$ to contain all the real quadratic coefficient fields. For a conditional density-one set in that class the simultaneous splitting field over $P$ has degree

\begin{equation}\label{eq:5.2}\tag{5.2}
4^r .
\end{equation}
This is genuine independence of the splitting fields \textbf{over $P$} at each retained prime, without an assumption of joint angular equidistribution of the named surfaces.

At common large split coefficient primes the joint commutator contains the product of all $2r$ special linear groups, by the graph exclusion and the induction in \S6.2 on the common ordered field. For any fixed nonempty subset of the $2r$ radicands of \S5.1(b)--(c), choose a surface where the subset is nonempty. In its ordered case either sign of the selected product has a uniform positive lower probability by \S5.1(b). In the exchange case either sign also has such a bound. For one radicand use the translated trace count, and for both use the split and nonsplit discriminant count. On the other surfaces require only that none of the selected radicands vanish, with uniformly positive probability by those same bounds. Condition on a coset of the joint product subgroup, fixing $q\bmod l$ as well. The geometric variables on distinct surfaces are independent in the remaining finite counting problem, even though their cyclotomic determinants coincide. Thus the entire product is a nonsquare with uniformly positive lower probability. This test is independent across the selected coefficient primes within each such coset. The Chebotarev bound and a finite union over nonempty subsets imply (5.2). For an ordering defined only after a finite extension one can test the union over the finitely many conjugate labellings, so no conjugacy-invariance issue arises.

\needspace{4\baselineskip}
\subsection{Pairs on prescribed components}\label{subsec:5.2}
Let $D_i/F$ and $A_i/D_i$ for $i=1,2$ be as in \S3.1, with each conjugate pair geometrically nonisogenous. Suppose first that all four geometric factors are pairwise nonisogenous. One can use four projectively independent weight-two systems as in \S3.2. Let $R$ in \S3.1 contain both fields. Use all fields $Y$ and every relative class there as in \S3.1. On the two surfaces use $x_i,y_i$ for marked split variables or $z_i$ for the inert variable. In a class where the combined marking has more than one possible orbit, take one orbit under the relative centralizer and average its markings uniformly. Fix any compatible determinant values on the marked variables. Write $C_m$ for the symmetric trace character, with $C_0=1$.

\begin{theorem}
Each of the following products of characters has mean equal to the independent product prediction, including cancellation with any native unitary lower line when the product has positive support. The list is symmetric in the surfaces and in both split markings.
\end{theorem}
\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
Components & Indices of the factors, omitting zeros \\
\midrule
Split, split & Any list on the four coordinates divisible into at most two blocks. A block is a singleton of arbitrary degree or a pair $(1,1)$ or $(1,2)$ in either order. \\
Split, inert & All split-only and inert-only products. With inert index one, any one split block as above. \\
Inert, inert & Every single index and the mixed indices $(1,1),(1,2),(2,1)$. \\
\bottomrule
\end{tabular}
\end{center}
In particular for the two \textbf{surface traces} every mixed polynomial moment through degree two in each trace is correct, including their fourth mixed moment of bidegree $(2,2)$. Indeed the ordinary trace is zero on the inert component and is $x_i+y_i$ on the split component in the elliptic case. Its square has, apart from constants, singleton degree two and the pair $(1,1)$. The same argument gives independence in the sense of zero covariance between any two linear combinations of $1$, trace, squared trace and middle coefficient on the two surfaces, \textbf{conditional on a fixed component pair}. For systems with extra determinant phases one fixes the compatible determinant cell as well, since averaging over a common phase can create correlations. For the inert middle coefficients all joint moments of total degree at most three are correct. No full simultaneous Haar assertion is made. If the quadratic fields agree the component signs agree, even unconditionally.

\needspace{3\baselineskip}
\noindent \textbf{(a) Passing to a cyclic field of the test.}

For the specified relative element $x$ first restrict to its cyclic subgroup in $\operatorname{Gal}(YR/Y)$ and count degree-one lifts with Frobenius $x$. The lifts mark the positions in a given centralizer orbit with constant multiplicity as in \S7.2(a), here with $N=1$. The cyclic fixed field has the form $YR^{\langle x\rangle}$. All ordered split labels become actual binaries on this field at the Galois level. All exchanging labels become binaries over the \textbf{same quadratic} since a cyclic group has only one subgroup of index two. This remains true after every auxiliary term on which the chosen Frobenius survives.

Select the requisite true powers simultaneously using \S3.1(b), resolving the finite tests on the potential field by elementary inductions. On a field $Z$ of a term with the specified Frobenius retained, every needed split binary power is an actual cusp. In the presence of an exchanging label, call the common quadratic $W/Z$. The true powers of those upper binaries are available on $W$. Every line on $Z$ coming from induction or lower tests is allowed. Place the indicator of the required cyclic element before expanding it by lines, so terms on which the component drops count nothing. Determinant tests are also lines here on the split positions, and diagonal restrictions on the exchanging positions.

\needspace{3\baselineskip}
\noindent \textbf{(b) Actual cusp comparisons.}

For two split components use the proof of \S2.8(a). On the elementary fields the disjoint blocks are genuine cusps, by the binary tensor and binary by ternary transfers for nonsingletons and their endomorphism counts. The product of the special linear groups is unchanged by finite restriction. A Rankin pole even after arbitrary translation and twist would identify two endomorphism characters on one factor acting nontrivially on only one side.

For a split and an inert component, use the genuine rank-four Asai transfer of the upper binary \cite[Theorem D(a)]{Ram02}, \cite{Kr}. It is cuspidal since its restriction to $W$ is the tensor of its two independent conjugates, which is cuspidal by the same count. At an inert prime its trace is $z_i$ up to the chosen determinant phase. Pair with the genuine cusp on the one split block by Rankin--Selberg. Again translated duality is impossible by changing to $W$ and comparing endomorphism characters. This includes rank four against rank four. Thus the partial product is a boundary unit.

For two inert components and $(a,b)$ in the stated range form on $W$ the genuine transfer

\begin{equation}\label{eq:5.3}\tag{5.3}
P=\operatorname{Sym}^a U_1\boxtimes
                         \operatorname{Sym}^b U_2 .
\end{equation}
This is rank four or six. The two selected positions are independent over $W$, and its conjugate uses exactly the two complementary positions. The endomorphism calculation in \S2.8 shows cuspidality and excludes every translated twisted conjugate duality. There is no need for the two original $D_i$ to agree over $F$. Use both signs of the analytic Asai product of $P$ and take the difference of the first coefficients. They give twice $C_a(z_1)C_b(z_2)$ on the selected inert component, with the constant determinant correction. The line argument of \S3.1 supplies boundary units and prime cancellation. This use of a common quadratic allows $(1,2)$ even though genuine rank-nine Asai transfer for an arbitrary ternary is not being used.

\needspace{3\baselineskip}
\noindent \textbf{(c) Additional mixed extensions and dependent orbits.}

For $L/F$ as in \S6.2 with $R$ containing both quadratic fields take $x,H,Y$ as in \S7.2. For a product with only exchanging coordinates take $d=2$ in (7.3). Otherwise take $d=1$. In the latter case $A$ fixes all positions used as split and may exchange the other positions, through the same permutation quotient as $\langle x\rangle$. More explicitly $A$ has image generated by $y$ modulo $N$, and $N$ fixes every position. Thus the permutation action of $U=A\langle x\rangle$ is still cyclic. \textbf{For products including a split and an inert coordinate use the following refinement:} the genuine upper field $L^A$ may miss the inert quadratic. First adjoin that quadratic to $L^A$. Over $V=L^U$ this is a cyclic extension of twice an odd degree when the exchange occurs, with odd index above the quadratic. For a split coordinate descend to $V$ from $L^A$, and for an inert one to the upper quadratic from this enlarged field. In the all-exchanging case $L^A$ already contains the required conjugate fields by (7.3).

On adjoining the tower and each potential term as in \S6.2, the split candidates and the ordered inert candidates thus descend across odd cyclic steps. The generic comparison at relative degree one and two was proved in \S6.2. Form the low transfers directly from these \textbf{individual} candidates, so there is no need for coefficient arithmeticity on nonregular blocks. Each candidate has the true cyclic change to the common enlarged top. In any pole or cuspidality test of \S5.2(b) one can first change to that top. In the mixed case the quadratic Asai changes there to the genuine tensor of the upper conjugates, and in (5.3) all factors are genuine there. Thus exactly the same pole exclusions apply. Marking is again as in \S7.2. This gives the table under (7.3) with the indicated value of $d$.

For elliptic curves the alternative to four independent factors is a shared geometric isogeny class. The two $G_F$-orbits of geometric isogeny classes then coincide. Their stabilizers coincide since each orbit has size two, hence $D_1=D_2$. After relabelling the curves are isogenous up to a quadratic twist over that field by \S3.2(a). The joint law is the full common-angle law with the recorded signs proved there on the fields of \S3.1. On fields of \S6.2 apply its native signed tests where available to the sign characters. In particular this case does not model independent angles.

Finally on the all-exchanging component the density $1+b C_4(z_1)C_4(z_2)$ relative to product semicircles with $0<|b|<1/25$ has both stated marginals and all displayed mixed moments yet a different higher mixed moment. The analogous four-factor perturbation of \S2.8 works on the split pair. These are limitations of the supplied tests. They explain why full independence of named surfaces does not follow formally from their individual laws.

\needspace{4\baselineskip}
\subsection{Independent multiplicity planes and torus partners}\label{subsec:5.3}
\needspace{3\baselineskip}
\noindent \textbf{(a) Two independent multiplicity surfaces.}

Take $B_1,B_2$ as in \S4.2 over the same totally real or CM field $F$, allowing either split or indefinite division quaternion algebra for each. Assume

\[
\operatorname{Hom}_{\bar F}(B_1,B_2)=0 .
\]
On all the fields of \S4.5 with all the specified relative classes the \textbf{full simultaneous} law holds. In each joint compatible class take the two matrices $M_i$ of (4.1) and use two \textbf{independent} Haar matrices $U_i$ in $\mathrm{SU}(2)$ to form

\begin{equation}\label{eq:5.4}\tag{5.4}
(U_1\otimes M_1,\ U_2\otimes M_2).
\end{equation}
The two multiplicity groups can have any common quotient, and all component counts are in their actual joint image with the chosen finite record. For quadratic restrictions of elliptic curves this covers two pairs each geometrically isogenous internally, with no cross isogeny. It also covers a geometric square together with a geometrically simple surface of indefinite quaternion type.

Indeed the two compatible binaries in (4.3) have independent connected special linear groups. A projective graph becomes an ordinary identification upon killing the finite determinant discrepancy and the scalar twist on an open subgroup. Trivialize the finite data there as well. The two four-dimensional systems would then admit a nonzero intertwiner on an open subgroup, contrary to Faltings. The two-fold multiplicity actions of finite image give a metabelian group together by (4.2) and the direct product embedding. Include them in the metabelian record of \S4.6(a). Every pair of symmetric powers of the two linear binaries is tested by the ordinary two-plane Rankin argument of \S3.1, with both determinant phases fixed on each cell. Thus all the irreducible characters of the two connected factors have the product law. Push forward by the actual multiplicity matrices. Further intermediates use the ordered finite projection of \S4.5(c), since the two linear binaries are defined on the starting field. This proves (5.4). The same argument works with the broader ordinary test (6.13) of \S6.8.

In contrast, for the pair of surfaces with \textbf{four} independent planes, the split--split component requires four distinct angles. The low mixed moments of \S5.2 do not claim (5.4) or its four-angle analogue in that setting.

\needspace{3\baselineskip}
\noindent \textbf{(b) A potentially abelian partner.}

Let $B$ be as in \S3.1 or \S4.3(a), including the ordered case, or as in \S4.2. Let $C$ be an abelian variety as in \S4.4. Assume that its \textbf{whole Tate-module component field} over $F$ is contained in a totally real or CM Galois extension $R_1/F$. Include $R_1$ in $R$. Then the joint law on the fields in \S4.5 is the product of the two angular laws \textbf{within each fixed joint component}, with arbitrary intersections of the finite records. Here use the two determinant-one planes for a surface of \S3.1 or \S4.3(a).

To see the connected assertion, over the common component kernel the binary derived factors are unchanged. They have no nontrivial torus quotient. In the algebraic closure of the joint image the derived group projects onto the binary special linear product and trivially onto the torus. The projection to the torus of the similitude kernel is full by the common multiplier and surjectivity to the torus before taking that kernel. Thus the connected compact law is the product.

For a joint finite element $g$ over $M$, take $Z$ as in \S4.6(a), corresponding to the cyclic subgroup generated by the restriction of $g$ to the enlarged real or CM field. First lift to $MZ$. Induce the indicator of the class of $g$ over $MZ$ to the subgroup over $Z$. In projection to either $M$ or $Z$ the corresponding class indicator is multiplied by the positive centralizer ratio of \S4.5(c). For split $g$ the field $Z$ contains the ordering field, so the labels can be retained. The whole action on the components of $C$ over $Z$ is now cyclic. Thus each invariant character on the torus needed on the given component extends as in \S4.4(b) over $Z$ itself. Its normalized value is a native unitary Hecke line times a constant on the component. The finite preimage over $Z$ still embeds in the product of the cyclic group and the remaining metabelian group. Pull this line to all subnormal inducing fields of \S4.6(a). Every nonconstant binary mode cancels with the torus test by \S3.1 and \S4.6(a). For ordered tests the finite reduction can first be made over the ordered field. On the exchange component use the difference of the two Asai signs. For the binary of \S4.2 keep the finite multiplicity record in the metabelian group. Purely toric tests are treated by \S4.4. Finite character and Fourier approximation on each component, then degree-one projection as in \S4.5(c), prove the joint law on each further intermediate.

\needspace{3\baselineskip}
\noindent \textbf{(c) Concrete torus examples.}

For a single CM elliptic curve over $F$ its component field is the compositum with its imaginary quadratic multiplication field, by \S4.3(c). More generally take a product of CM elliptic curves over $F$ whose imaginary quadratic fields are pairwise distinct. Over the compositum $R_1$ of $F$ and all these quadratic fields the coordinates are lines. Write $\alpha_i$ for one arithmetic line from each pair. The other is the common cyclotomic character divided by $\alpha_i$. The connected algebraic image over $R_1$ has the full torus given by these pairs and the common multiplier, so $R_1$ suffices.

Indeed any monomial in the $\alpha_i$ and the multiplier trivial on an open subgroup has labelled Hodge--Tate weight zero at every embedding. At each coordinate the two tangent types of a CM elliptic curve are exchanged on changing the embedding of its multiplication field. This can be read on the differential of a CM endomorphism and its conjugate. Thus as the embedding varies the weight of the selected line is $(1\pm\chi_i)/2$, using cyclotomic weight one, where $\chi_i$ is the corresponding quadratic character on the Galois group of the compositum of the multiplication fields over the rationals. Every such embedding extends to the common coefficient setting. Distinct nontrivial quadratic characters and the constant are linearly independent as functions, even when they satisfy multiplicative relations. All the monomial exponents must therefore be zero. This proves the torus assertion. It does not presume that a field ordering a general list of CM factors always kills every component from finite twists. For a general partner in \S5.3(b) the whole-component hypothesis is used.

\section{Finer classes in mixed extensions}\label{sec:6}

\needspace{4\baselineskip}
\subsection{An exact partition for line induction}\label{subsec:6.1}
Let $G$ be finite, $\epsilon:G\longrightarrow\{\pm1\}$, $G_0=\ker\epsilon$ and $N\triangleleft G$ solvable inside $G_0$. The map may be trivial. In the application $G=\operatorname{Gal}(L/F)$, $G_0=\operatorname{Gal}(L/D)$, $N=\operatorname{Gal}(L/R)$ for $R$ of \S3.1 inside $L$. On the split component there may be an extra marking, in which case use $G_0$-classes. Write $S_Q(a)$ for the smallest subnormal subgroup of $Q$ containing $a$, computed by iterating normal closure of $a$ in the current group until stable.

For $x\in G$ set $y=x_2$, its two-primary part, and put

\begin{equation}\label{eq:6.1}\tag{6.1}
d=[\langle x\rangle:\langle x\rangle\cap G_0],\quad
 a=y^d,\quad A=S_{N\langle a\rangle}(a),\quad
 U_x=A\langle x\rangle,\quad B_x=xA'.
\end{equation}
Here $d=1$ on split elements and $d=2$ on exchanging elements. In particular on the exchanging component the closure is formed on \textbf{the square}, not on $y$.

\begin{theorem}
Use lines on subgroups $U$ for which $U_0=U\cap G_0$ admits a normal subgroup $J$ of odd index subnormal in $NJ$. Their induced characters span exactly the complex class functions constant on every $B_x$. One can restrict to $U_x$ and $J=A$. For marked split classes use this result within $G_0$. The arithmetic force of this choice of subgroups is proved in \S6.2. Exactness here concerns this mechanism alone.
\end{theorem}
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item An individual class is detected precisely if it contains its part. A convenient sufficient test is $C_{A'}(x)=1$.
\item All classes on a specified component are detected precisely if for every two-element $y$ on that component one has $C_{A'}(y)=1$, with $a=y^d$. In particular every exchanging class of order twice an odd number is always detected.
\item For the two components together the all-class test on $G_0$ alone suffices and is necessary. Indeed a centralizer of $y$ is contained in the centralizer of $y^2$. For the marked version the same all-class test applies.
\end{itemize}
\needspace{3\baselineskip}
\noindent \textbf{(a) The parts.}

The solvable group $A$ is normally generated by $a$, so $A/A'$ is cyclic of two-power order generated by $aA'$. Also $A'\le N$. The element $x$ normalizes $A$ and acts trivially on its abelianization. Hence $U_x'=A'$ and $U_x/A'$ is cyclic generated by $xA'$. Moreover

\[
U_x\cap G_0=A\langle x^d\rangle
\]
has odd index over $A$. For $z\in xA'$ write $t=z_2$. Then $t^d$ belongs to $A$ and has the image of $a$ in $A/A'$ since $tA'=yA'$. It has the same image as $a$ modulo $N$. It normally generates $A$, for the remaining solvable quotient would have trivial abelianization. The group $N\langle t^d\rangle$ equals $N\langle a\rangle$. Intersecting subnormal chains with $A$ gives $S_{N\langle t^d\rangle}(t^d)=A$, since no proper subnormal subgroup contains a normal generator. Thus $B_z=B_x$. The parts form a conjugation-equivariant partition.

For a permitted $U$ containing $x$, $a$ belongs to $J$ by odd index. Intersection with the subnormal chain in $NJ$ gives $A\le J$. Thus all of $B_x$ is in $U$ with identical value under any line there. The same applies at every conjugate and proves necessity by the induction formula. Conversely the indicator of $B_x$ on $U_x$ is a combination of lines by Fourier inversion on $U_x/A'$. Its induction is the indicator of the union of conjugate parts multiplied by $[\operatorname{Stab}_G(B_x):U_x]$, since distinct parts are disjoint. This proves the span.

If $C_{A'}(x)=1$, conjugation by $A'$ fills $B_x$. For necessity in the all-class test take $x=y$ a two-element. Put $Q=A\langle y\rangle$. This is solvable, $Q'=A'$, and $y$ normally generates it. Every conjugator from $y$ into $yA'$ normalizes $A$ by the preceding proof and therefore also $Q$. If the entire part is fused, every element of $yQ'$ lies in one automorphism orbit of $Q$.

We prove the required finite group assertion. All elements of the coset have two-power order. If $Q'$ had even order, pass to a quotient by a characteristic subgroup inside $Q'$ maximal leaving the derived order even. A minimal nontrivial characteristic subgroup $V$ inside the remaining derived group is elementary abelian of characteristic two and $Q'/V$ is odd. In $Q'=V\rtimes M$ the odd Hall complements are conjugate by $V$. Write $\mathcal M$ for the set of complements. For each $M_1\in\mathcal M$, the elements of $yQ'$ fixing $M_1$ form one coset of $N_{Q'}(M_1)=C_V(M_1)\rtimes M_1$ by transitivity, of size $|Q'|/|\mathcal M|$. Summing gives one fixed complement on average. It is constant by the automorphism hypothesis. Thus $y$ fixes exactly one complement $M$. But if $[V,M]\ne0$, this subspace has a nonzero $y$-fixed vector. It gives a different fixed complement since $V=C_V(M)\oplus[V,M]$. Thus $M$ centralizes $V$ and is characteristic in $Q'$. Now $Q/M$ is a two-group normally generated by one element, hence cyclic, a contradiction. So $Q'$ is odd and any nonidentity member centralizing $y$ would give a non-two-element in the coset. This proves necessity.

\needspace{3\baselineskip}
\noindent \textbf{(b) Native tests on a prescribed intermediate.}

Let $H\le G$. For every two-element $y$ of $H$ on the desired component use the groups in (6.1) and require

\begin{equation}\label{eq:6.2}\tag{6.2}
A\le H,\qquad C_{A'}(y)=1.
\end{equation}
These conditions suffice for the corresponding relative class tests \textbf{inside $H$}, using the original $N$ in the admissibility condition. For $x\in H$ on that component, $U_x\le H$ and its class of $x$ is $B_x$. Induce first to $H$. Multiplying by any line on the field of $H$ just pulls it to the inducing fields. For a subnormal $H_1\le H$ the same conditions persist by intersecting with $A$ and using the normal generator $a$ whenever $y\in H_1$. This covers images after cyclic towers. On both components at once (6.2) reduces again to the ordinary test on $H\cap G_0$.

The criterion is exact also in the following enlarged sense. Require that every relative class test on the chosen component times every finite native line induce to a combination of the allowed inductions over the original base. Permit arbitrary finite Galois enlargements with residual solvable subgroup mapping onto $N$ at the first stage and onto the chosen residual group at every further stage, using the pulled-back $\epsilon$. Stable closures of lifts map onto the original closures by iterated normal generation. Thus constancy upstairs on parts still forces constancy downstairs for inflated functions. Failure of the centralizer condition is detected by inducing the indicator of the $H$-class of $y$ to $G$ and applying \S6.1(a).

If $A\not\le H$, use an odd prime $l$ prime to $|G|$ and the regular left module $V=\mathbb F_l[G]$. In $V\rtimes G$ let $\widetilde A$ denote the closure for the section lift of $a$ with residual group $V\rtimes N$. It projects onto $A$ and contains $[V,A]$ in $\widetilde A'$. Indeed repeated commutation with $\widetilde A$ puts $[V,A]$ inside $\widetilde A$ by subnormality, since $[[V,A],A]=[V,A]$ by coprime averaging. One further commutation proves the claim. The linear functional summing the coordinates indexed by $H$ has stabilizer $H$. Exponentiate it by a primitive $l$-th root and extend trivially over $H$ to a line on $V\rtimes H$. At the section lift $y$ its induction is a sum of ones over fixed cosets. At $vy$ for a suitable $v\in[V,A]$ the real part is strictly smaller, since the identity coset contributes a nontrivial phase and no other term has real part greater than one. This works also with the indicator of the selected component. These elements lie in the same lifted part. This obstruction persists under further enlargements whose residual group maps onto the residual group used for this comparison. Even if the residual image inside $V\rtimes G$ is only required to be normal and project onto $N$, it contains $[V,N]$ by commutation with $V$. On $V^N$ the functional is $A$-invariant since $A$ acts there through $\langle a\rangle$ and $a\in H$. Thus noninvariance is already detected in $[V,N]$ by coprime decomposition. One may choose the discrepancy there by using $[[V,N],A]$.

The regular module is realized over any number field by Grunwald--Wang at prime exponent \cite{NSW}. Prescribe a cyclic extension of $L$ ramified at just one selected place of a completely split fibre and split at the other places of that fibre. Choose residue size one modulo $l$. The conjugates are independent by inertia. The action on the embeddings of this extension embeds the resulting group into the regular wreath product, and equality of orders gives the split group. Its kernel over $R$ is still solvable. This proves necessity for the specified arithmetic character mechanism. No assertion about necessity for the prime law itself is made.

\needspace{4\baselineskip}
\subsection{Odd descent at the square of Frobenius}\label{subsec:6.2}
\begin{theorem}
Keep $D/F$, $A$ or the binary $U$ of \S\S3.1--3.2. Let $L/F$ be finite Galois containing a Galois totally real or CM field $R/F$ containing $D$. Assume $N=\operatorname{Gal}(L/R)$ solvable. Use $G,G_0$ and (6.1) of \S6.1. On either component, all the nonconstant character moments of the corresponding law in (3.2) vanish against every class function constant on the parts of that component, including multiplication by every unitary Hecke character on $F$. Thus the full conditional signed law holds on every positive union of conjugate parts, with Chebotarev weights. Use the determinant normalization in \S3.2 for a general system, fixing the two determinant values on the marked split side and the determinant at the upper prime on the inert side.
\end{theorem}
In particular (6.2) for $H=G$ gives the full relative laws on \textbf{every} intermediate with every finite class through $L$ and the indicated ground lines. For $E=L^H$ under (6.2) on a component, every tower $Y/E$ has the full law there in every class of $YL/Y$ on that component, with \textbf{native} lines of $Y$. For the marked split assertion apply the construction in $G_0$ with $H\cap G_0$ and the ordered field. For inert primes one can also use a line native to $YD$ evaluated at the upper prime. The assertions on only one component require only its own tests. If the quadratic splits after a change there are no inert primes there.

\needspace{3\baselineskip}
\noindent \textbf{(a) Root exchange on the thin set.}

For a good inert prime $v$ of $F$ let $\alpha,\beta$ be the arithmetic binary roots at the unique $w$ over it. For \textbf{any fixed number field} $M$, almost every such $v$, measured by $\mathrm N v$, has $\alpha,\beta$ exchanged by an automorphism fixing $M$ and $\alpha/\beta$ of infinite order. Enlarge $M$ to be Galois and contain the coefficient field and finite determinants. It suffices to prove the assertions before any change of base, since for a fixed extension of the lower field at most its degree many places lie over each prime, with norms no smaller. At a retained degree-one place over $F$ the upper prime in a nonsplit extension has exactly the original polynomial. Places of higher degree over $F$ cost $O(\sqrt X)$. More generally powering preserves exchange when the ratio has infinite order.

For the nontorsion assertion possible roots of unity have bounded degree, hence are a finite set. The connected derived group on $D$ is the product of the two special linear groups. In any exchanging component the two off-diagonal blocks can therefore be varied independently in their determinant cosets. The product of the two blocks represents the square on one plane. Its squared trace over determinant varies, excluding each prescribed ratio by algebraic Chebotarev on the induced system. This argument takes place \textbf{over $F$}.

Here are the residual details for exchange. Choose arbitrarily many sufficiently large distinct rational primes $l$ split completely in $M$. Require the conclusion of Allen et al. Lemma 7.1.3 for the two binaries at a common place, a Dirichlet-density-one requirement before imposing splitting. In the real case one may use their restrictions to a fixed CM quadratic for the lower bound on the images. The original residual matrices on $D$ are realizable over $\mathbb F_l$ by absolute irreducibility and the rationality of the reduced traces there, as in \S6.5(a). In detail Frobenius on the coefficient field gives an intertwiner by equality of characters. Normalize the scalar cyclic product by norm surjectivity and use finite-field descent. Each image contains $\mathrm{SL}_2(\mathbb F_l)$.

For all but finitely many such $l$ the commutator on $D$ surjects onto the product of the two special linear groups. Otherwise Goursat on these perfect groups gives a graph on their simple projective quotients. Over the prime field its automorphism is projective linear. Indeed the action on the Sylow $l$-subgroups gives a permutation of the projective line normalizing the projective special linear action. After composing with a projectivity fix infinity, zero and one. Normalization of the translation subgroup now forces additivity, hence the identity. The centralizer of the projective special linear group in the projective linear group is trivial. Normalization of the graph by the full image would therefore identify both projective actions. Infinitely many such primes give equality of the characteristic-zero squared traces over determinant at every good prime of $D$, contradicting the product image. Across distinct $l$ the nonabelian simple quotients have distinct orders, giving the entire product of commutators. For more than two positions repeat the argument by induction. Any map from a product onto a nonabelian simple group factors through one coordinate since the images are commuting normal subgroups. No assumption on independence of the determinants is involved.

In the jointly induced residual representations over $F$ condition on a coset of this full product inside the exchanging set. For each $l$ the product of the two off-diagonal matrices is uniform in a fixed determinant coset, independently across the selected primes. Indeed one can vary just one of the two matrices by a uniform special linear multiplier. For fixed determinant $d$ there are $l+1$ elements of norm $d$ in the quadratic extension, at most two rational. Pair the others by conjugation and use centralizer order $l^2-1$. Thus a proportion bounded below by an absolute $c>0$ has nonsplit characteristic polynomial. If both roots were in $M$ the polynomial would split at every selected $l$ away from the residue characteristic and the fixed exclusions. Finite Chebotarev bounds the upper density by $(1-c)^r$ for $r$ selected primes. Let $r$ grow. Since the polynomial is quadratic over $M$, this proves the claimed exchange. For the ordinary split calculation on $D$ one may test each position separately, or prescribe the two discriminant signs simultaneously by the same product argument.

\needspace{3\baselineskip}
\noindent \textbf{(b) Arithmetic on a part.}

To avoid ambiguity call the finite subgroup $A$ of (6.1) $A_*$ here. Work at $x$ and $U_x$ in (6.1). Set

\[
X=L^{N\langle x\rangle},\quad V=L^{U_x},\quad Q=L^{A_*}.
\]
The field $X$ is totally real or CM. The extension $Q/X$ is reached by cyclic steps. Indeed $N\langle a\rangle$ is normal in $N\langle x\rangle$, $A_*$ is subnormal in the former, and all these groups are solvable. Also $D\subset Q$, $Q/V$ is cyclic since $A_*$ is normal with cyclic quotient, and $Q/VD$ is cyclic of \textbf{odd} order. Thus even when $VD/V$ is quadratic, the upper ordered field needs only odd descent. This is the reason for squaring in (6.1).

For prime projection we can also replace $V$ by any tower $V'/V$. Choose a common potential field $P/F$ as in \S3.1(b) containing $R$ for the needed powers. Resolve the constant character of $\operatorname{Gal}(V'P/V')$ by Brauer induction. At a term $Z=V'P^J$ the selected true cusps over $P^J D$ change by towers to $M_*=ZQ$. Indeed $X\subset V'\cap P$ lies in $P^J$. First adjoin $Q/X$ by towers, then adjoin the tower $V'/V$ since $V\subset Q$. This argument needs no disjointness. The extension $M_*/ZD$ is cyclic odd by scalar extension. Any inducing line and any further line of $V'$ give a line on $Z$.

Descend each individual positive degree $m$ to $ZD$, uniquely normalized by duality times $\delta^m$ for its own unitarized determinant $\delta$ of the binary. Invariance holds by the original good data. On a cyclic prime step the possible descents form a torsor under the relative characters. A self twist through that step would split the cuspidal upper change. The duality operation acts by inversion followed by translation, with exactly one fixed point for odd order. Uniqueness makes each next step invariant. The complex infinitesimal exponents inherited from the true top give regular algebraicity and the arithmetic shift $-m/2$ over the possibly mixed number field. Clozel, Th\'eor\`eme 3.13, puts the good arithmetic polynomials in a fixed number field. We use no attachment theorem on a mixed field.

At a generic inert prime of $Z$ when $ZD/Z$ is quadratic, use \S6.2(a) with the coefficient field enlarged by the roots of unity of order dividing $[M_*:ZD]$. The good candidate list at the upper place has the form

\begin{equation}\label{eq:6.3}\tag{6.3}
u_i\alpha^{m-i}\beta^i,\qquad
         u_i^f=1,\quad 0\le i\le m,
\end{equation}
where $f$ is the residue degree in $M_*/ZD$. The powered list is simple. Exchange over that fixed field gives $u_i=u_{m-i}$. The duality, in arithmetic units with paired product $(\alpha\beta)^m$, gives $u_i u_{m-i}=1$. Thus all $u_i=1$ by oddness. This proves equality in density measured on $Z$. For split tests use ordinary root exchange on the ordered field. All retained good roots are bounded in unitary normalization even at exceptional primes, by powering.

At a nonsplit field term the descended cusp is not conjugate dual up to any line. Such a relation would persist on $M_*$, stable under the exchanging automorphism since $Q/V$ is Galois. The two endomorphism characters there contradict connected independence. Thus the two actual Asai tests of \S3.1(b) with opposite signs isolate the inert trace with cancellation. There is no need to compare their split traces to the target on this term. If $D\subset Z$ the projected inert contribution is empty at degree one. For the marked split tests start over $D$ and use the ordinary pair of descents and Rankin argument. Both conclusions survive bounded replacement on the exceptional sets.

\needspace{3\baselineskip}
\noindent \textbf{(c) Projecting back.}

Only first coefficients are projected in this argument. At a degree-one lift the prescribed geometric test is unchanged. At higher relative degree the number of upper prime ideals through norm $X_1$ is $O(\sqrt{X_1})$. The induction formula for every finite test and norm pullback of the line therefore give precisely the desired means on $V'$. Now use \S6.1(a) to induce to the initial field. On an intermediate, inducing its relative class indicator gives a nonzero multiple of the ambient indicator of the same element. For marked split tests use this assertion on the ordered group. When a marking is not specified, average over the two marked primes.

For native tests let $H_1=\operatorname{Gal}(YL/Y)\le H$. This is subnormal by cyclic restriction, and (6.2) passes to it. The induction to $H_1$ uses exactly the fields $Y L^{U_x}$, towers over $L^{U_x}$ treated above. The permutations and lines used in the argument are on the \textbf{actual} image, with no ignored intersections. Determinant records for split markings are native upper lines. Inert determinants at the square are diagonal restrictions, also lines. Finite Fourier expansion in these values and Chebotarev in the joint finite image give the normalization in the theorem. Apply \S3.1(c) to conclude.

\needspace{4\baselineskip}
\subsection{Ordered pairs and the obstruction at a transposition}\label{subsec:6.3}
Let $L/F$ be Galois with $F$ CM, $R/F$ CM Galois in $L$, $N=\operatorname{Gal}(L/R)$ solvable, $G=\operatorname{Gal}(L/F)$. Use one or two non-CM elliptic curves over $F$, geometrically nonisogenous for two. For $g\in G$ let $y$ be its two-primary part and put

\begin{equation}\label{eq:6.4}\tag{6.4}
A_y=S_{N\langle y\rangle}(y),\qquad U_g=A_y\langle g\rangle,\qquad
                              B_g=gA_y'.
\end{equation}
Here $S_D(x)$ is the smallest subnormal subgroup containing $x$, obtained by iterated normal closure. The prime mean of every nonconstant signed joint symmetric moment over $F$ vanishes against every class function constant on each $B_g$, including multiplication by any unitary line of $F$. In particular if $C_{A_y'}(y)=1$ for every two-element of $G$, the signed joint law holds in every class over every intermediate field with these lower lines. For any individual class over $F$ it suffices that the class contain its entire part.

For a specified $H\le G$, assume $A_y\le H$ and $C_{A_y'}(y)=1$ for all two-elements of $H$. Then on every cyclic tower $T/L^H$ the signed joint law holds in each class of $TL/T$, with every native line on $T$ in the nonconstant tests. In particular this includes arbitrary odd-order stabilizers and every $H$ when $N$ is a two-group. The finite span assertion below is exact for the indicated class expansion; failure of the test is not failure of the arithmetic prime law.

\needspace{3\baselineskip}
\noindent \textbf{(a) The finite calculation.}

The group $A=A_y$ lies subnormally in the solvable $N\langle y\rangle$ and is normally generated by $y$. Its abelianization is cyclic of two-power order generated by $yA'$. The element $g$ normalizes $A$ and acts trivially on this generator. Thus $U_g'=A'$, $U_g/A$ is cyclic odd, and $U_g/A'$ is generated by $gA'$. For $z\in gA'$ the two-part $t$ lies in $A$ and has $tA'=yA'$, $tN=yN$. It normally generates $A$ because a nontrivial solvable quotient cannot be perfect. Intersecting subnormal chains with $A$ now gives $A_t=A$. Thus the $B_g$ form a partition equivariant under conjugation.

If $U$ has a normal subgroup $J$ of odd index subnormal in $NJ$, and $g\in U$, then $y\in J$ and $A\le J$ by intersection. Consequently $U$ contains $B_g$ and its lines are constant there. Applying this to each conjugate coset in the induction formula shows that line inductions from these $U$ are constant on parts. Conversely the indicator of $gA'$ on $U_g$ is a linear combination of lines by Fourier inversion on $U_g/A'$. This subgroup qualifies with $J=A$. Inducing the indicator multiplies the indicator of the union of its conjugate parts by the index of $U_g$ in the set stabilizer of $B_g$. This proves exactness of the span. If $C_{A'}(y)=1$, then $C_{A'}(g)=1$ since $y$ is a power of $g$. The orbit under $A'$ fills $B_g$.

\needspace{3\baselineskip}
\noindent \textbf{(b) The arithmetic comparison.}

It suffices to treat the inducing line on $Y=L^{U_g}$. Put $D=L^{N\langle g\rangle}$, a CM subfield of $R$. We have a tower from $D$ to $L^A$ since $A$ is subnormal in $N\langle y\rangle$, itself normal in $N\langle g\rangle$, with solvable ambient group. The last comparison $L^A/Y$ is cyclic odd. There is no assumption of modularity over $D$.

For the current pair of degrees use \S2.5 with both initial fields equal to $D$ and avoidance extension $L/D$. This supplies a CM extension $W/D$ Galois and disjoint from $L$ over $D$. Resolve the unit character of $\operatorname{Gal}(W/D)$ as a rational combination of permutation representations from cyclic subgroups $C$. Their evaluations on generators of the cyclic subgroups up to conjugacy form a triangular matrix when ordered by size, with nonzero diagonal. Over $W^C$ the selected powers are genuine by \S2.5. Change along the tower to $W^C L^A$ and descend across the odd cyclic comparison to $W^C Y$ by \S6.9(c). The selected self-dual cusps agree with the true prescriptions on natural density one and give the prime cancellation by the two independent special linear actions. The auxiliary expansion is legitimate on $Y$ since $Y$ and $W$ remain disjoint over $D$. The given line on $Y$ pulls back by norm. First-prime projection ignores only higher relative degrees costing $O(\sqrt Z)$ through norm $Z$ on the upper field. For a class on an intermediate field use induction of its indicator, a constant multiple of the corresponding ground class indicator by the fixed-coset formula.

For the native assertion put $H_0=\operatorname{Gal}(TL/T)\le H$. It is subnormal by cyclic restriction. For $g\in H_0$ the intersection $A_y\cap H_0$ is subnormal in $A_y$ and contains its normal generator, so $A_y\le H_0$. The $U_g$-class is the entire $gA_y'$. Induce its indicator to $H_0$, obtaining a positive multiple of the desired single class indicator there. Each inducing field is $TL^{U_g}$, a cyclic tower over $Y$. In selecting $W$ avoid also the normal closure over $D$ of these finitely many fields. This keeps the auxiliary permutation expansion valid after the tower and one makes the actual cyclic changes of the odd descents. Bounded-degree pullback preserves their density-one comparison. Finite twists by the inducing lines combine with the native one on $T$. Chebotarev and approximation as in \S2.7 finish the proof.

\needspace{3\baselineskip}
\noindent \textbf{(c) Why the qualifier on a solvable closure matters.}

For example in $G=S_4$ with $N=G$, a transposition has stable closure $G$ and centralizes the nontrivial double transposition on its pair and its complement. Its part is the odd coset and includes four-cycles. The permutation character of the four-letter action takes the values two and zero there. Thus this permutation cannot be expressed by the signed class expansion above. Such examples exist over a CM field. Over the rationals impose separable reduction types $(4),(3,1),(2,1,1)$ at large odd primes on a monic quartic, and two real roots with one complex pair by weak approximation. The group is $S_4$ by transitivity, double transitivity and the transposition. Choose an imaginary quadratic field different from its sign field. The group remains $S_4$, and the resulting point field is non-CM since the products of conjugate complex conjugations generate $A_4$ and do not fix the point. The example isolates an obstruction to a method. It does not assert a counterexample to joint Sato--Tate.

\needspace{4\baselineskip}
\subsection{Folded traces without a class test}\label{subsec:6.4}
\begin{theorem}
Let $F$ be CM, $R/F$ any CM Galois extension and $L/F$ finite Galois, solvable over $R$. For any intermediate $E$, every cyclic tower $T/E$, every finite Galois $P/T$ containing $TL$ and solvable over $TL$, in every class of $P/T$ the absolute normalized traces of a non-CM curve $A/F$ have measure
\begin{equation}\label{eq:6.5}\tag{6.5}
\frac{1}{\pi}\sqrt{4-x^2}\,dx\quad(0\le x\le2).
\end{equation}
\end{theorem}
The nonconstant even symmetric moments cancel also with every native unitary Hecke twist on $T$. For two geometrically nonisogenous non-CM curves over $F$ the mixed symmetric moments of orders $(2,2),(2,4),(4,2)$ cancel with these same tests. No condition on the action or nilpotence class of the solvable kernel is used. Every intermediate includes the nonnormal fields; on these the theorem concerns the folded law.

\needspace{3\baselineskip}
\noindent \textbf{(a) Genuine upper products.}

Let $L'$ be the normal closure over $F$ of the field in the test. Over $L$ adjoining conjugates of the tower steps gives successive abelian extensions, then adjoining the conjugates of $P$ gives a solvable extension. Thus $L'/R$ is solvable. Take $B$ of \S2.5 with avoidance $L'/R$, and put $M=L'B$. Resolve the test by integral Brauer on $\operatorname{Gal}(M/T)$, projecting the prime coefficients. On each inducing field $Y$ there remains an arbitrary line and $M/Y$ is solvable. All needed symmetric cusps are supplied on $M$ by cyclic changes from $B$.

Write $C_j$ for the binary symmetric trace polynomial with determinant one. For a target even vector $2\vec{b}$ discard the zero positions. The remaining vector $\vec{b}$ has one entry, or equals $(1,1)$ or $(1,2)$ up to exchange. At the indices $a_i=b_i,b_i-1$ write $P_{\vec{a}}$ for the tensor of the indicated individual powers. In \S2.5 include the individual positive degrees through $2\max b_i$ for each curve. The positive two-coordinate tensors required on $M$ are binary by binary and binary by ternary, genuine by Ramakrishnan and Kim--Shahidi. They are cuspidal by the endomorphism pole criterion, since on each factor the endomorphism is the sum of even powers from zero through twice that degree and the mixed positive terms have no pole by \S2.7(c). They stay irreducible on every open Galois subgroup by the two special linear factors. Use the same reasoning for the singleton, and a line at the all-zero vector.

\needspace{3\baselineskip}
\noindent \textbf{(b) Corrected descent for a single factor.}

\textbf{Descent lemma.} For one regular positive degree on the common top there is a cuspidal descent up to a finite character on that top. Its finite duality character squares out the error on individual generic eigenvalues as described below. This assertion allows an even degree of the comparison field.

For each nonzero single degree write $P$ temporarily for its true cusp on $M$. One obtains a cusp $B_0$ on $Y$ and finite characters $\nu$ on $M$ and $\delta$ on $Y$ satisfying

\begin{equation}\label{eq:6.6}\tag{6.6}
(B_0)_M=P\nu,\qquad B_0^\vee\delta=B_0,\qquad
                                  \delta_M=\nu^2 .
\end{equation}
Here is the argument so that no assumption on the signature of the descent field is implicit. There are no finite self twists of $P$, by comparison of good polynomials on the open kernel. A descent with this cuspidal top up to finite twist also has no finite self twist, since a relative nontrivial twist would split a cusp on some prime step towards that top. Two such descents differ by a unique finite character having the prescribed difference upstairs. Indeed at a cyclic step the comparing character is invariant by uniqueness, extends by choosing a root on a generator lift, and the remaining discrepancy is relative by cyclic fibres. Iterate.

At a prime step $X/Y_0$ of degree $r$ the cusp so far satisfies $C^s=C\eta$ for a finite line, $s$ lifting a generator. Use conjugation $u\mapsto sus^{-1}$ and the same convention for superscripts. The product of the $r$ translates of $\eta$ is one. Also $\eta(s^r)=1$. For this last assertion take a good inert prime with simple powered spectra on the top and no scalar symmetry there. This is possible since the binary ratio has infinite order on a set of natural density one by Serre, and the exceptions pull up with bounded degree. At this prime $C$ has a scalar symmetry by the value of $\eta$ on the upper Frobenius. Powering towards $M$ shows this value is one, since the resulting list is simple and has no scalar symmetry. Indeed the scalar at the lower place permutes its entries. After powering, the induced scalar is trivial by the upper list, and that list has no repetitions. Thus the original permutation fixes every entry. Choose $s$ to lift this Frobenius, or use the translate product identity to get the assertion on any generator lift.

To correct $\eta$, take a finite quotient of the lower absolute group remembering the step and the character on the upper subgroup $J$, and let $Z$ contain its scalar values in a finite group of roots of unity. The map

\[
(z,u)\mapsto(z\eta(u),sus^{-1})
\]
on $Z\times J$ has $r$-th power conjugation by $(1,s^r)$ and fixes this element. Adjoining a generator with this action and this $r$-th power gives a central extension. Induce the faithful scalar of $Z$ and take the finite linear lift of the projective action on the absolute group by Tate vanishing, as in \cite[Theorem 2.1.1]{Pat}. On the upper subgroup the lift is the given linear section times a character $\mu$. Conjugation gives $\mu^s=\mu\eta$. Thus $C\mu^{-1}$ descends. Repetition and comparison with the dual give (6.6).

The descent has the prescribed complex exponents and the common arithmetic shift by splitting at infinity and finite twisting. Clozel's arithmeticity theorem gives a number field of good arithmetic polynomials. At a density-one set the original binary roots interchange over that field enlarged by all possible scalar roots of unity from the degree and twists. For this assertion use the independent split reductions of \S6.9(c), enlarging the specified cyclotomic field to this fixed number field. Label the candidate entries by the true symmetric monomials times multipliers, unique since the prescribed powered list is simple. Interchange makes opposite multipliers equal. Duality gives their product $\delta(v)$. In particular their squares are all $\delta(v)$. Apply this separately to both regular single factors and then take their available low tensor when two are used. This avoids arithmeticity of a nonregular tensor. The tensor is cuspidal by its actual upper change. Use the product of the correcting characters as $\delta_{\vec{a}}$ and call the candidates $B_{\vec{a}}$.

\needspace{3\baselineskip}
\noindent \textbf{(c) The two expansions.}

Let $\Psi_2$ have trace at $g$ equal to the trace at $g^2$. There is the determinant-one character identity

\begin{equation}\label{eq:6.7}\tag{6.7}
\prod_i C_{2b_i}(x_i)
   =\sum_{\vec{a}}\Psi_2(P_{\vec{a}})
   =\sum_{\vec{a}}(-1)^{\sum_i(b_i-a_i)}
                       P_{\vec{a}}P_{\vec{a}}^{\vee}.
\end{equation}
It is an identity of traces. The first equality separates weights of the two parities and the second uses $C_b^2-C_{b-1}^2=C_{2b}$. Replace the middle expression by $\sum_{\vec{a}}\delta_{\vec{a}}^{-1}\Psi_2(B_{\vec{a}})$. It has the desired first traces on a natural-density-one set and after change to $M$ it is the given expression on every good power.

Twist by any native line on $Y$. The incomplete functions of the new sum are quotients of the twisted symmetric and exterior squares, using the ordinary Hecke term for a line. They are meromorphic at the line of one, with both squares nonvanishing there by Shahidi (1997), Theorem 1.1. Their product is the corresponding Rankin square. A pole is therefore possible only at the translate making the extra twisting line trivial, by (6.6) and absence of self twists, including after every change on the path to $M$. For that translate the last expression in (6.7) upstairs has order zero since each endomorphism pole is simple and the signed count is zero. Descend this order step by step. The upper product is the product of lower twists by all characters of the cyclic step, and every nontrivial such twist is already a unit at the point in question. Thus the required product too is a unit there. Remove the same finite set throughout. Bounded good entries follow by powering to $M$.

The prime argument of \S2.7 now applies to the corrected list on $Y$. Bounded replacement on a natural-density-zero set costs $o(\operatorname{Li}(Z))$. Projection from the inducing fields only needs first coefficients at places of relative degree one. This proves all the stated cancellations. Even symmetric characters span the even polynomials, giving (6.5) after class normalization. The calculation does not identify arbitrary pair moments, nor a global lower cusp for the uncorrected list.

\needspace{4\baselineskip}
\subsection{Nontrivial determinant and low joint moments}\label{subsec:6.5}
\begin{theorem}
In \S6.4 and \S6.3 replace the elliptic curves by a finite list of weight-two systems as in \S\S2.6--2.8, under the same pairwise projective independence. Interpret the traces by fixing a cell of the joint finite determinant and Galois records and normalizing by square roots as in \S2.8. For the absolute values no orientation of the square roots is needed. Then:
\end{theorem}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item The unrestricted solvable-kernel folded assertion (6.5), including its native line tests, holds for every coordinate. The even moments with two nonzero entries $(2,2),(2,4),(4,2)$ also vanish in the same relative classes. These include every single regular half-index block for any size of the initial list.
\item The signed partition assertion of \S6.3 holds for all the two-block vectors of \S2.8, including full signed joint Sato--Tate for any pair under the stated class conditions. For this statement impose the class test on the actual finite group used for the class projections. Determinant values of the systems are already supplied by lines on the original ground field.
\item Part 1 of \S6.9, under its two-element layer test, likewise holds for these two-block vectors and arbitrary native lines. In particular the odd-index nilpotent case gives all signed pair laws on arbitrary intermediates and their towers.
\end{enumerate}
No unrestricted higher joint law is inferred. The proof uses the true transfer of individual powers only on the upper fields of \S2.6. It needs neither an elliptic torsion lattice nor a full tensor automorphy theorem.

\needspace{3\baselineskip}
\noindent \textbf{(a) The replacement for elliptic open image.}

At any common characteristic-zero coefficient place as in \S2.6, the connected derived image of each system contains the special linear group. Exclude every fixed finite set of root ratios by algebraic Chebotarev on the function trace squared over determinant. It is nonconstant on each connected component. The possible roots of unity among ratios have bounded degree since the coefficients belong to a fixed number field and the roots are quadratic over it. Thus on a set of natural density one the ratio has infinite order.

Let $B'$ be any fixed field containing the good coefficients, enlarged as needed. By Allen et al. Lemma 7.1.3 the residual images contain the prime-field special linear group at a set of rational primes of Dirichlet density one, because the induced and projectively finite alternatives are excluded by strong irreducibility and distinct weights. Choose arbitrarily many large such primes splitting completely in the normal closure of $B'$. The residual matrices at a chosen place there can be viewed over the prime field. Indeed their characteristic polynomials lie there on every element by finite Chebotarev. Absolute irreducibility and conjugation of matrix entries give a descent intertwiner for finite-field Frobenius. Over a finite field of definition the cyclic product of the intertwiners is scalar, fixed by Frobenius, and is removed by norm surjectivity. Descent gives the desired basis. The image still contains the full special linear group, by order inside the determinant kernel.

For one system the commutator of the joint image at the chosen primes is the product of the special linear groups. It projects onto each by perfection and they have no common nontrivial simple quotients at distinct sufficiently large primes. In every fixed determinant coset a proportion bounded away from zero has nonsplit polynomial, by counting the nonrational elements of the given norm in the quadratic extension in conjugate pairs. Thus the upper natural density of primes with roots in $B'$ is bounded by $(1-c)^k$ at $k$ auxiliary primes for an absolute $c>0$, by finite Chebotarev. This tends to zero. The Dirichlet density for the selection of coefficient primes plays no other role.

Consequently the two arithmetic roots are interchanged over every prescribed fixed enlargement at a natural-density-one set. The assertion persists for powered roots at bounded residue degree by infinite order and bounded-degree pullback. We need only intersections of finitely many such density-one sets. Simultaneous independent interchanges of all pairs are not required, since the scalar comparison is applied separately to the regular single-coordinate cusps.

\needspace{3\baselineskip}
\noindent \textbf{(b) Dualities and the second Adams calculation.}

For an individual degree $a$, put $d=\epsilon^a$ in the unitary normalization, with $\epsilon$ the finite binary determinant. The corrected descent of \S6.4(b) gives a cusp $B$ and finite characters with

\begin{equation}\label{eq:6.8}\tag{6.8}
B_M=P_{a,M}\nu,\qquad B^\vee d\delta=B,\qquad
                                  \delta_M=\nu^2.
\end{equation}
Use $P_{a,M}^\vee d_M=P_{a,M}$ to get the middle and last equalities. Absence of self twists on every step follows from the connected image as in \S2.6. The scalar obstruction at a cyclic step is killed by exactly the Tate argument of \S6.4, since an inert prime with simple powered lists without scalar symmetry exists by \S6.5(a). The archimedean exponents of the descents are those of the weight-zero input, since all base fields contain a CM field. Thus Clozel conjugation in the common shift applies. Include the determinant values and the roots of unity from the bounded twisting orders in the field fixed in \S6.5(a). Opposite labels in a single degree now have identical multipliers, and the product of these multipliers is $\delta(v)$ because $d$ was already the determinant pairing of the true monomials. For odd descent the ambiguity group has odd order and there is a unique fixed choice under duality times $d$. Its multipliers are one.

For a low pair use the two separate descents and their genuine tensor of degree four or six. Multiply the $d$'s and the $\delta$'s. The tensor is cuspidal by its upper realization and the pole calculation of \S2.8. A finite self twist cannot survive that upper comparison or split on the way. The tensor need not be regular. For a half-index $b$ and binary parameter $U$, the even character with determinant removed has the two expansions

\begin{equation}\label{eq:6.9}\tag{6.9}
\epsilon^{-b}\operatorname{Sym}^{2b} U
 = \epsilon^{-b}\Psi_2(P_b)+\epsilon^{1-b}\Psi_2(P_{b-1})
 = P_b P_b^\vee-P_{b-1}P_{b-1}^\vee .
\end{equation}
The first equality follows by separating the two parities in the string of monomials. Multiply over the active coordinates. For each term in the first expansion use $(d\delta)^{-1}\Psi_2(B)$. On generic primes its scalar correction is exact by (6.8). Over the common upper field it is exact on every retained power. The product of the two analytic twisted squares has only the possible constant-mode translated pole by (6.8), and both are nonvanishing at the line by Shahidi's twisted square theorem. The alternate endomorphism expansion has cancelling orders there. Cyclic projection carries order zero down one step at a time, since the other characters of a prime step are units at that point. This is the argument of \S6.4(c) with the finite determinants displayed. It proves assertion 1 after finite class expansion and polynomial approximation.

\needspace{3\baselineskip}
\noindent \textbf{(c) Signed moments.}

For a qualifying part in (6.4) the residual upper step is odd, hence the individual comparisons have no scalar left. The CM field of (\S2.6) is chosen over the CM field fixed by $N\langle g\rangle$, disjoint from the prescribed normal closure. Use the auxiliary permutation resolution and the inducing fields exactly as in \S6.3(b). Form each low pair by an actual transfer. The two disjoint blocks have no pole by \S2.8(a). The same proof applies to \S6.9(b) on the elementary fields, where the last comparison is odd nilpotent. Bounded replacement and projection give the stated cancellations. Determinant indicators and their chosen scalar normalizations only multiply each summand by native Hecke characters and constants, and the cell masses use ordinary Chebotarev. In particular no independence of the determinant fields is being assumed.

For a weight-two source with general coefficient field, inferring the higher binary root tests of \S6.9(d)--(e) from rational elliptic discriminants would be unwarranted. Neither those tests nor power-by-power perfection of the signed tuple has been used.

\needspace{4\baselineskip}
\subsection{The second moment on every exchanging class}\label{subsec:6.6}
\begin{theorem}
Use \S6.2 with no condition (6.2). For every intermediate $E$ of $L/F$, every cyclic tower $Y/E$, and every finite Galois extension $P/Y$ containing $YL$ and solvable over $YL$, take any relative class in $\operatorname{Gal}(P/Y)$. The following centered observables have mean zero in the class, including multiplication by every native unitary line of $Y$.
\end{theorem}
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item On the inert component, $z^2-1$, with the determinant convention of \S3.2. Equivalently the absolute square of the middle coefficient of the unitary polynomial has mean one before centering. Here $z$ denotes the real determinant-normalized trace.
\item On the split component, every nonconstant even symmetric character separately in either marked coordinate, and the products of indices $(2,2),(2,4),(4,2)$. Hence each marked absolute trace has the full folded semicircle law. Take the symmetrization for an unmarked class.
\end{itemize}
One may add a native line upstairs at the unique inert place, or on the marked split side. In particular the inert law with these partial conclusions is meaningful even for orders divisible by four. We do not infer a full folded joint split law or full folded inert law from this theorem.

\needspace{3\baselineskip}
\noindent \textbf{(a) The upper field and the candidate.}

Enlarge $L$ to the normal closure of $P$ over $F$. It is still solvable over $R$, since after adjoining $L$ the conjugates of the tower have solvable normal closure by successive abelian layers, and the final conjugate extensions are solvable. Use a common potential field of \S3.1 and let $M$ be its compositum with the enlarged $L$. Over $M$ both powers at each of the finitely many required degrees are actual by cyclic steps. Use integral Brauer on $\operatorname{Gal}(M/Y)$ to handle the finite weight. At a field $Z$ of a term, $M/Z$ is solvable Galois and we have an arbitrary line on $Z$. We need only first coefficients at degree-one places in projection. A term with $D\subset Z$ contributes nothing on the inert component. Otherwise put $W=ZD$.

On $W$ there is a binary cusp $\pi$ whose change to $M$ is the actual binary times a finite character. We include the descent argument for this particular use. The top has no finite self twist by open irreducibility. A cusp with this top up to finite character has no finite self twist either. Such a twist would be trivial on $M$ and at the first prime cyclic step killing it would force splitting. Two descents agreeing up to a finite character upstairs agree up to a unique finite character downstairs. At a cyclic step the comparing character is invariant by uniqueness and extends by choosing a root at a generator lift. The residual discrepancy is relative by the cyclic fibre theorem. Iterate along a series.

For a descending prime step with upper cusp $C$ and generator lift $s$ of order $r$ modulo the upper absolute group, write $C^s=C\eta$ with $\eta$ finite by this comparison to the common top. The construction uses a subnormal tower inside $M/W$, so $s$ preserves $M$. The product of the translates of $\eta$ is one. Moreover $\eta(s^r)=1$. Indeed choose $s$ to be a good inert Frobenius lift with simple powered binary list and infinite root ratio on the top. Such places exist by the ordinary density-one result over the field below the step. At its unique upper place the multiset is invariant under the scalar $\eta(s^r)$, which is impossible for two entries of infinite ratio unless this value is one.

For precision on removing the obstruction, use a finite quotient remembering the step and all conjugates of $\eta$, with upper subgroup $J$. Write $Z_0$ for a finite cyclic scalar group containing the values. On $Z_0\times J$ take the automorphism $(z,u)\mapsto(z\eta(u),sus^{-1})$. Its $r$-th power is conjugation by $(1,s^r)$ and it fixes that element. Adjoin a generator implementing this automorphism with that prescribed power, giving a central extension of the quotient. In the representation induced from a faithful scalar of $Z_0$ use the tautological scalar identification. Tate vanishing for the absolute group of a number field gives a finite linear lift of the resulting projective representation, as in \S8.1(a). Comparing with the linear section on the upper group gives a finite scalar $\mu$ with $\mu^s/\mu=\eta$. Thus $C\mu^{-1}$ is invariant and descends cyclically. The top remains a finite twist, completing the induction. No assertion of exact signed binary change is needed here.

\needspace{3\baselineskip}
\noindent \textbf{(b) Removing the remaining signs without assuming an Asai lift in high rank.}

At a good upper place let $\alpha,\beta$ be the two arithmetic roots of the original binary. Enlarge their coefficient field by the arithmeticity field of $\pi$ (Clozel, Th\'eor\`eme 3.13) and the roots of unity of bounded order from the top degree and finite twist. The complex infinity exponents give the regular algebraic shift $-1/2$. At inert primes generic in the \textbf{lower} count, \S6.2(a) gives exchange over this enlarged field and infinite ratio. The arithmetic roots of $\pi$ at that place are therefore $u\alpha,u\beta$ with a \textbf{common} unitary scalar. Indeed powering to $M$ labels the two roots separately up to roots of unity, and the exchange fixes the multipliers and interchanges the labels. For good places away from this generic set the two entries are still bounded in unitary normalization by powering.

The actual binary Asai transfer $S$ of $\pi$ to $Z$ exists by Ramakrishnan \cite[Theorem D(a)]{Ram02}, with a harmless possible sign convention. It is cuspidal. Over $M$ the good data are a finite twist of the tensor of the two original independent binaries. This tensor is a cusp by the endomorphism calculation of \S2.8(a) with both indices one. A sum downstairs cannot become one cusp on cyclic changes. The same proof gives no finite self twist after change to $M$ by irreducibility on every open subgroup, and hence none on $Z$. More generally a unitary self twist is finite by taking determinants.

For a good inert prime $v$ of $Z$, writing $w$ for its unique upper place, we get at the generic primes

\begin{equation}\label{eq:6.10}\tag{6.10}
|\operatorname{tr} S(v)|^2
          =|\operatorname{tr}\pi(w)|^2=z_w^2 .
\end{equation}
Use the first coefficient of the Rankin product $S\times S^\vee$ minus the trivial line. With every unitary line twist this is regular in the logarithmic derivative at the line of one. Indeed a translated pole requires a self twist, hence only the translated trivial line, and then the simple poles cancel. All incomplete good lists are bounded, and removed local factors do not change this calculation by the strict generic bounds. Apply also the quadratic twist to isolate inert primes. The prime argument of \S3.1(c), density-zero replacement by (6.10) and induction as in \S6.2 prove the inert assertion.

For the split assertion start on the ordered field with the two conjugate binaries. The all-solvable comparison of \S6.4(a)--(c) and \S6.5(a)--(b) applies. For a totally real binary use the common CM auxiliary of \S3.1 and the finite determinant correction (6.9). In detail the actual top powers through twice the half-indices and the low pair tensors are present there. Descend each regular single power up to finite twist as in \S6.6(a). Opposite labels have equal multipliers by ordinary root exchange, and their products equal the correcting character by duality. The corrected second Adams characters recover both parities of each even symmetric trace. Shahidi's twisted square nonvanishing and the alternating endomorphism expansion (6.7) cancel the possible constant pole by cyclic projection. These are calculations on \textbf{ordinary} primes of the ordered field. No second Adams transfer of a high-rank Asai product on $Z$ is used. This distinction is why (6.10) furnishes just the inert second moment here.

\needspace{3\baselineskip}
\noindent \textbf{(c) Two genuine finite examples.}

Let $F=\mathbb Q$ and let $L$ split $t^4-t-1$. Its discriminant is $-283$ and it has two real roots. Modulo two the quartic is irreducible, and modulo seven its unique root is three and simple. The transitive group thus contains a four-cycle and a three-cycle, forcing $S_4$. Take $D=R$ the imaginary quadratic sign field. Then $N=A_4$. Each two-element of $G_0$ lies in its normal Klein group, so its cyclic subgroup is subnormal in $N$. The same is true of the square of each exchanging two-element. Thus (6.2) holds for every $H$, for both components and all native tests. In contrast the ordinary closure of a transposition in $S_4$ is all of $S_4$, whose derived group contains a double transposition centralizing it. The point field is of mixed signature. Curves with the required independence exist over $D$ by prescribing negative valuation of $j$ at one of a split pair and nonnegative valuation at the other. This excludes CM and conjugate isogeny by potential multiplicative reduction.

For a real limitation choose an imaginary quadratic $D/\mathbb Q$ and an $S_4$ field Galois over $D$ disjoint from its conjugate there. For instance prescribe the same two separable cycle patterns at fresh large places by weak approximation. Impose discriminant valuation one at just one of a conjugate pair away from two, using a local quadratic ramified factor and two separated linear factors, and separable reduction at the other. The two quadratic sign fields differ, hence the intersection is trivial since every nontrivial quotient of $S_4$ has the sign quotient. The full group over the rationals is $S_4\wr C_2$ by the two ordered factors and conjugation. Write $s$ for the pure swap. Take $R$ fixed by the subgroup $N$ of ordered pairs of equal sign. This quotient is generated by sign product and swap, hence is an elementary abelian two-group and the field is CM. Write $y=(t,1)s$ for a transposition $t$. Then $y^2=(t,t)$. Its normal closure in $N$ is $N$ since independent conjugations by $A_4^2$ give all pairs of transpositions, generating $N$. Also $N'=A_4^2$, by commutation of $(t,t)$ with the two separate alternating groups and their conjugates. The part $yN'$ contains both $y$ of order four and $(r,1)s$ of order eight for a four-cycle $r$. Thus even the refined inert test genuinely groups distinct classes. Formula (6.10) still applies separately in these classes. Neither example claims any failure of arithmetic equidistribution.

\needspace{4\baselineskip}
\subsection{Prescribed groups over mixed point fields}\label{subsec:6.7}
\begin{theorem}
Fix an imaginary quadratic $D/\mathbb Q$ and a finite group $H$ of order twice an odd number. For any specified lower bound on Fitting height there are infinitely many mixed-signature fields $E$ with normal closure $L/\mathbb Q$ satisfying all the following.
\end{theorem}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item The extension $L/D$ is Galois of odd order and the Fitting height of its group exceeds the bound. Every totally real or CM subfield of $L$ lies in $D$. In particular $E$ contains no such subfield other than $\mathbb Q$.
\item We have $\operatorname{Gal}(L/E)\simeq H$. Even the \textbf{smallest cyclic tower over the rationals containing $E$} is $L$. Here smallest means that every finite tower of cyclic extensions from the rationals containing $E$ contains $L$.
\item For \textbf{every} non-CM elliptic curve over $D$ geometrically nonisogenous to its conjugate, the quadratic restriction has the full signed laws (3.1)--(3.2) over \textbf{every} intermediate of $L/\mathbb Q$ and every cyclic tower over such an intermediate, with every relative class through the remaining closure and all native line tests. One may first replace $L$ by $LR_0$ for \textbf{any} totally real or CM finite Galois $R_0/\mathbb Q$, including every new intermediate, with no bound on its group. The statement includes (3.3) and the projectively independent systems of \S3.2. On $E$ the group is disconnected.
\item One may arrange that the ordinary partition (6.4) on $L/\mathbb Q$ cannot even express the permutation character of $E$. Thus treating the exchanging component separately is essential to this particular proof.
\end{enumerate}
For example $H$ may be a dihedral group of order twice any odd integer or $J\times C_2$ for any odd-order $J$. The statement does not assume the action splits as a direct product. Curves with the required independence exist for every $D$, by the split valuation prescription in \S6.6(c).

\needspace{3\baselineskip}
\noindent \textbf{(a) Embedding with the involution retained.}

An involution $c$ of $H$ acts on the regular permutation set of $H$ by an odd number of transpositions. The sign kernel $J$ is of odd order and $H=J\rtimes\langle c\rangle$. The odd order theorem \cite{FT} gives solvability of $J$ (one can simply take solvable $H$ to avoid this input). We construct

\begin{equation}\label{eq:6.11}\tag{6.11}
G=O\rtimes\langle c\rangle,
        \qquad |O|\text{ odd},\quad O^{\mathrm{ab}}\simeq C_q,
\end{equation}
where $q$ is a large odd prime not dividing $|H|$, and $c$ acts on the abelianization by inversion. The embedding of $J$ in $O$ will be $c$-equivariant. Start with $C_q$ and inversion.

Choose a sequence expressing $J$ by successive extensions of smaller groups by elementary abelian normal subgroups stable under $c$. Recursively take a minimal nontrivial normal subgroup of $J\rtimes\langle c\rangle$ inside $J$ and pass to the quotient. Read this list in reverse order for the construction. At a step let $J'$ already embedded be the quotient and $B$ the elementary abelian kernel of characteristic $p$. Take an equivariant set section of the projection onto $J'$. Each fixed fibre has odd size so has a fixed point, and other fibres occur in pairs. The ordinary regular wreath embedding embeds the extension into $B^{J'}\rtimes J'$ equivariantly. Indeed label each fibre by left multiplication of $B$ on its chosen lift, and use the right regular action of the extension. The translations are in $B$ and the permutations are regular on $J'$. Identify right with left regular permutations by inversion, using inverse right translations for a left action. The involution acts on both the indices and the vector entries by the given actions.

For the current ambient odd group $O$ use its left regular module over $\mathbb F_p$ with basis $e_a$ and let $V$ be the augmentation subspace. Extend $c$ by $e_a\mapsto e_{c(a)}$. Replace $O$ by $V\rtimes O$. Its abelianization is unchanged. Indeed $[V,O]=V$, since for the augmentation ideal $I$ the quotient $I/I^2$ is generated by the differences $g-1$ additively through $O^{\mathrm{ab}}$ and $p\ne q$. This works even if $p$ divides the current group order. All previous embeddings persist in the section.

Here is room for the required module $B^{J'}$ inside $V$. Diagonalize $c$ on $B$ with eigenvalues $\pm1$. For each eigenvector choose a fresh pair of opposite nonzero indices in the quotient $C_q$. Take $q$ larger than twice every dimension needed plus one at the outset. Choose $a$ lifting the positive choice of the pair. The elements $h$ of $J'$ map to zero in that quotient since $q$ does not divide $|J|$. For the vector of sign $+$ or $-$ use respectively the family indexed by $h\in J'$

\begin{equation}\label{eq:6.12}\tag{6.12}
e_{ha}+e_{h c(a)}-2e_h,\qquad
                  e_{ha}-e_{h c(a)}.
\end{equation}
Their distinguished supports at the chosen indices are disjoint across eigenvectors and separate $h$. They are independent in the augmentation ideal, transform regularly under $J'$ and under $c$ transform by the required sign times permutation of $h$. This gives the claimed equivariant embedding and hence eventually $H$.

\needspace{3\baselineskip}
\noindent \textbf{(b) Height and absence of a smaller tower.}

Append as many further augmentation layers as necessary, at least one, each of fresh odd prime characteristic coprime to the current group order. Keep $H$ in the section. Each new action of $O\rtimes\langle c\rangle$ is faithful. The affine permutation of $O$ is faithful since the translations act regularly and $c$ is nontrivial on the quotient $C_q$. Faithfulness on the augmentation ideal follows by looking at differences of basis vectors. At each appended step the new Fitting subgroup of the odd group is precisely $V$. Indeed it contains $V$, any other Sylow factor of the Fitting subgroup would centralize $V$, and $V$ is already a full Sylow subgroup with centralizer $V$ by faithfulness. Thus the Fitting height increases by one. The full group is solvable and (6.11) persists.

At the last step if a subnormal subgroup of $G$ inside $H$ contains $1\ne h$, then repeated commutation with $h$ starting in the last $V$ lies in that subgroup. But $[V,h]$ is nonzero by faithfulness and is its own commutator with $h$ by coprimality. This contradicts $V\cap H=1$. Hence $H$ has trivial core and contains no nontrivial subnormal subgroup. The latter conclusion works even for towers outside $L$. On restriction to $L$ the successive images from a cyclic tower form a subnormal chain, and its last image is in $H$ if the tower contains $E$. Conversely $L$ is a cyclic tower by solvability.

The involution normally generates $G$. Indeed on killing $c$ the odd group has a quotient with trivial abelianization by inversion on (6.11), so that solvable quotient is trivial. Its conjugate products generate $O$, since making all conjugates equal makes the quotient generated by just one involution. Moreover the final $V$ contains a nonzero $c$-fixed vector, for example $e_a+e_{c(a)}-2e_1$ for an index moved by $c$. For a nonzero such vector $v$, $vc$ has order divisible by the final fresh prime. Thus $vc$ is in no conjugate of $H$, whereas $c$ fixes the identity coset. But $G'=O$ by (6.11) and inversion, so $c$ and $vc$ are in the same ordinary part $cO$ for the kernel $O$. This proves assertion 4 even for $H=C_2$.

\needspace{3\baselineskip}
\noindent \textbf{(c) Fields and prime laws.}

Realize the start above the specified $D$ by a split module with inversion. Each later module with its prescribed action of the current group is a quotient of a finite direct sum of its regular modules. For each summand prescribe at a separate rational prime split completely in the old field and the prime cyclotomic field a cyclic extension of that prime exponent over the old field, ramified at just one selected prime of the fibre, split at all other places of that fibre and all the other selected fibres. This is Grunwald--Wang at odd prime exponent. Conjugate characters in all summands are jointly independent by inertia at the selected primes. The action on embeddings in each family gives the full regular split wreath group over the common quotient by equality of orders, as in \S6.1(b). Pass to the module quotient. At the last layer select a fresh ramification prime on a summand whose generator survives. This yields infinitely many closures.

In $G$ all involutions are conjugate by Sylow theory, and complex conjugation maps nontrivially to $D$. Choose the embedding with conjugation $c$. Thus $E=L^H$ has a real embedding, and also a nonreal one since the conjugates of $c$ generate $G$. Products of conjugations act trivially on every totally real or CM subfield by centrality in its normal closure. Thus every such field lies inside $D$, which is not contained in $E$. Core triviality proves the claimed minimal normal closure. In particular no hidden real or CM starting subfield of the point field shortens this example.

For an additional $R_0$ take $R=DR_0$ and consider $LR_0/F$ with $F=\mathbb Q$. Its kernel over $R$ injects into $O$ and is solvable. Every two-element on the ordered side projects trivially to $O$ since $O$ is odd, so centralizes that kernel by the embedding in the product of the two Galois groups. Its cyclic subgroup is normal in the group it generates with the kernel. The same is true of the square of each exchanging two-element. Thus in (6.1) the closure is just the indicated cyclic subgroup. Both conditions of (6.2) hold on every subgroup and after every cyclic tower. Apply \S6.2. This also shows directly why the ordinary one-component failure at $c$ has no bearing on the new two-component law.

\needspace{4\baselineskip}
\subsection{Larger finite records and the converse for twice odd order}\label{subsec:6.8}
\textbf{(a) Field setting.} Recall Theorem A with ground field $F$, initial totally real or CM Galois field $R$, and preliminary tower $T/F$. In this subsection we first extend its range, and then return to the point fields of \S6.7.

\needspace{3\baselineskip}
\noindent \textbf{(b) A wider sufficient hypothesis.}

In Theorem A one can replace $RK$ by any finite Galois field $L/F$ containing $R$ with $N=\operatorname{Gal}(L/R)$ solvable, such that

\begin{equation}\label{eq:6.13}\tag{6.13}
C_{A_y'}(y)=1,\qquad
 A_y=S_{N\langle y\rangle}(y),\qquad
          y\in\operatorname{Gal}(L/F)\text{ a two-element}.
\end{equation}
This applies to all the surfaces of Theorem A in the indicated fields. Take $T\subset E\subset TR$, $Y/E$ a tower, $Y\subset M\subset YL$, and the full class record $YL/M$. An arbitrary additional totally real or CM Galois factor and an arbitrary additional metabelian Galois factor can also be included. The starting field for the tower $Y$ may use the enlarged real or CM factor. Alternatively, on an arbitrary $E_0=L^H$ and a tower $Y/E_0$ the corresponding conclusion on $Y$ and the indicated further intermediates follows by requiring (6.2) with $d=1$ for every two-element of $H$. In that version keep $E_0$ fixed when adjoining extra records. In cases with two exchanged planes (6.2) can be weakened to the test over the ordered side alone, when the ordering field is in $R$.

To verify stability write $\widetilde G$ for the group of the enlargement with new residual subgroup $\widetilde N$ above the enlarged real or CM part. For any two-element $\tilde y$ its stable closure $\widetilde A$ in $\widetilde N\langle\tilde y\rangle$ maps \textbf{inside} $A_y$ on $L$. Indeed intersect the old subnormal chain with the image and pull back. Its derived group is contained in $\widetilde N$, thus trivial on the new real or CM part. Every element of $\widetilde A'$ centralizing $\tilde y$ therefore dies on $L$. On the new metabelian field use the same normal-generator argument as (4.6) on the image of $\widetilde A$, whose derived group is abelian. Thus it dies on every coordinate. The containment test inside the preimage of $H$ follows from the same inclusion. For the ordered variant apply this first on the ordered subgroup, then to squares on the exchanging component.

For $X$ inside the enlarged real or CM factor the group over $X$ contains the entire new residual subgroup and has the identical test on its own two-elements. For a general $E_0$ use \S6.2 with the containment just checked. The arguments of \S4.5 then apply, using the true descended binary of \S4.2 and the determinant and angular lines as needed. For the case of one CM and one non-CM factor the class law on a field where the angular coordinate is ordered uses the native tests of \S6.2 on the ordered field. This follows by intersecting the preimage of $H$ with the subgroup fixing the CM field of definition placed in the real or CM quotient. For a further intermediate project its ordered tests to the ordered tower field as in \S4.5(c). No native twists are required on that last arbitrary intermediate.

For example if $L/F$ itself has odd order, (6.13) is automatic, irrespective of Fitting height. More generally it suffices that all two-elements in $\operatorname{Gal}(L/F)$ lie in a normal two-subgroup. In that case each such cyclic subgroup is subnormal and every containment test holds as well. The condition that the kernel alone be odd would not suffice for (6.13). An involution outside that kernel can centralize part of the commutator, as in \S6.7. There the original two-plane theorem uses the sharper square test.

\needspace{3\baselineskip}
\noindent \textbf{(c) Why the twice-odd examples are sharp for one mechanism.}

Suppose $F=\mathbb Q$, $D$ imaginary quadratic, $L/\mathbb Q$ solvable Galois with maximal totally real or CM portion exactly $D$, $N=\operatorname{Gal}(L/D)$, and $E_0=L^H$ of mixed signature. Let $B$ be the largest subgroup of $H$ subnormal in the full group. Its field is the smallest cyclic tower containing $E_0$. For an elementary justification, intersect all cyclic-tower subfields of $L$ containing $E_0$. The intersection of two such fields is again a tower in this solvable Galois context by Wielandt's finite subnormal join theorem \cite{Is} and refinement. Restriction of any outside tower to $L$ gives the same minimality. Assume the all-native span of \S6.1 on both components. Then

\begin{equation}\label{eq:6.14}\tag{6.14}
|H/B|\equiv 2\pmod 4.
\end{equation}
Indeed each two-element $u\in H\cap N$ has its stable closure inside $H$ by (6.2). This closure is subnormal in $N$ and hence in the whole group. Thus $u\in B$, making the image of $H\cap N$ odd. A real embedding supplies a conjugate of complex conjugation inside $H$. It normally generates the whole group, because the fixed field of the subgroup generated by all conjugations is totally real and thus trivial. No proper subnormal subgroup contains it. Consequently $H/B$ has even order and the previous odd image has index at most two. This proves (6.14). By \S6.7 every group of this numerical kind actually occurs, with arbitrarily high solvable height and with all the native tests. This is a converse for the stated character mechanism, not a necessary condition for Sato--Tate by other means.

\needspace{4\baselineskip}
\subsection{Successive layers and exact equations}\label{subsec:6.9}
\begin{theorem}
Let $F$ be CM, $A,B$ non-CM elliptic curves over $F$, geometrically nonisogenous when both occur. Let $L/F$ be finite Galois containing a CM Galois subextension $R/F$ with $N=\operatorname{Gal}(L/R)$ solvable. Let $H\le\operatorname{Gal}(L/F)$, $E=L^H$. Let $K\triangleleft H$ be contained and subnormal in $N$, allowing $K=1$. On a series $1=N_0<\cdots<N_b=N$ normal in $NH$ with elementary abelian factors, test every simple $H$-factor of
\begin{equation}\label{eq:6.15}\tag{6.15}
N_i/\big(N_{i-1}(K\cap N_i)\big).
\end{equation}
\end{theorem}
A cyclic tower $T/E$ is arbitrary, and includes $E$. All lines below are arbitrary native unitary Hecke characters of $T$. All finite twists and classes are through $TL^K/T$.

\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item If two-elements of $H$ act trivially on the odd-characteristic factors, the signed Sato--Tate law for either curve and the independent joint law hold in every relative class, including cancellation of every nonconstant moment with every line.
\item If also three-elements act trivially in characteristics above three and their \textbf{cubes} act trivially in characteristic two, the true completed products in degrees $m$ and $(m,1)$, $m>0$, have single-valued meromorphy of finite order, the prescribed functional equations and both closed exteriors free of divisors, with simultaneous line and finite twists.
\item If instead in that last binary-layer condition the three-elements themselves act trivially, the same analytic conclusion holds in \textbf{every} pair of degrees $(m,n)$ with $m,n\ge0$, $m+n>0$.
\end{enumerate}
In particular for any normal two-kernel and odd-order $H$, the joint prime assertion requires no further condition, even when $H$ contains elements of order nine or larger. For a normal nilpotent subgroup of index prime to six in a solvable Galois group over $F$, the last assertion applies to every intermediate and every further tower with every twist through the closure. Indeed take $R=F$, $K=1$. Each two- or three-element belongs to the nilpotent subgroup, whose normal Sylow subgroups act trivially on chief factors of other characteristics by commutation with each such minimal normal layer in the corresponding quotient. The same argument with odd index gives the prime assertion. These results include mixed nonnormal extensions whose fixing subgroups are not subnormal.

\needspace{3\baselineskip}
\noindent \textbf{(a) The common elementary fields.}

We will use the local comparisons in Appendices A and B. We specify the fields, degrees and hypotheses at the point of application.

For a fixed prime moment include the two prescribed positive degrees in \S2.5. For part 2 include the binary systems and all degrees through $\max(m,4)$ on the first curve. For part 3 include the two binaries and the necessary degrees on both curves. Enlarge these finite sets whenever a low lift is used. Obtain the CM field $C$ of \S2.5 with $C\cap L=R$ and put $P=CL$, $N_*=\operatorname{Gal}(P/C)$. Restriction identifies $N_*$ with $N$, so $K$ has a corresponding subgroup $K_*$ normal in $\operatorname{Gal}(P/E)$.

View $\Gamma=\operatorname{Gal}(TP/T)$ inside $\operatorname{Gal}(P/E)$. The pulled finite twist is trivial on $\Gamma\cap K_*$. Use Brauer induction on $\Gamma/(\Gamma\cap K_*)$. For the preimage $I$ of an elementary inducing subgroup put $J=IK_*$. Then $J/K_*$ is elementary and

\[
\Gamma\cap J=I,\qquad (TP)^I=TP^J,\qquad
       X=P^{N_*J}=C^{\bar J},\quad Y=P^J,
\]
where $\bar J$ is the image on $C$. The field $X$ is CM, the required symmetric powers are genuine on $X$ by \S2.5, and $TP^J/Y$ is a cyclic tower. Thus after projection the line required is a native line on the latter tower. All the selections below are made over the fixed fields in $P$, before that final tower.

\needspace{3\baselineskip}
\noindent \textbf{(b) The edge calculation.}

Between $X$ and $Y$ multiply $J$ by the successive terms of the lifted series. In each layer first remove the preceding term and then the intersection of the remaining translations with the stabilizer. This intersection is normal. Refine the resulting module by a composition series and remove the stabilizer kernel on each simple section. This gives steps with effective group $V\rtimes D$, $V$ simple and $D$ a faithful acting image. Here $K_*$ acts trivially on simple sections. Indeed repeated commutation with $K_*$ along its subnormal chain in $N_*$ eventually enters $K_*$, and the descending commutator filtration is stable under $J$ by normality of $K_*$. The resulting factors are subquotients of (6.15). For a primary element of order invertible in the layer, triviality on simple factors implies triviality on the module by semisimplicity of this operator. Its powers have the same property. Thus the tests pass to restrictions of acting groups and to further simple sections. Primary elements of quotient groups have primary lifts.

For $J_2$ the preimage of the Sylow two of $J/K_*$, the field $P^{J_2}$ is reached by cyclic steps from $X$. First use subnormality of $N_*J_2$ in $N_*J$, and then the edge calculation with stabilizer $J_2$. All effective actions are trivial. In characteristic two use the fixed-vector lemma for a two-group. In odd characteristic use test 1. Now $P^{J_2}/Y$ is odd nilpotent Galois. This supplies the odd comparison, even when the complement itself has unbounded exponent.

\needspace{3\baselineskip}
\noindent \textbf{(c) Prime moments.}

On each prime step in the odd descent the ambiguity of a descent is a character of the step. Duality acts on the character torsor by inversion followed by translation. There is precisely one self-dual choice. Invariance at the next step follows from its prescribed top and uniqueness. More explicitly two descents with common cuspidal top differ by a character through the relative solvable group by the cuspidal fibre theorem, and the odd group has no quadratic ambiguity. This applies also after the final tower by actual cyclic changes. The upper symmetric powers stay cuspidal by irreducibility on all open subgroups. Hence the descents are tempered, with the prescribed complex infinity types. Their arithmetic good polynomials are rational by Clozel arithmeticity, since conjugation over the rationals preserves the upper identification in arithmetic units and self-duality after undoing the shift. The twist to the algebraic normalization is trivial in rank $m+1$, with arithmetic shift $-m/2$. This argument uses arithmeticity for regular algebraic cusps on number fields, not an attachment on a mixed field.

At a density-one set of good primes the original two roots are exchanged over any fixed cyclotomic enlargement and their ratio has infinite order. The usual open image proof is particularly simple here. Use arbitrarily many large primes split in the enlargement, the independent special linear reductions from Serre, and a fixed positive lower proportion of nonsplit polynomials on each determinant coset. Finite Chebotarev gives a geometric upper bound tending to zero for the upper natural density of the exceptional places. Torsion ratios are a finite list by the degree bound and have measure zero by algebraic Chebotarev. Pull back these sets by bounded degree. At a remaining prime each actual candidate root is its uniquely labelled prescribed monomial times an odd root of unity from the comparison group. Exchanging the original roots over those roots of unity identifies multipliers at opposite labels. Duality makes them inverse. They are therefore one.

For a positive pair of degrees the two candidates cannot have a translated dual pole, by the endomorphism comparison after changing to the common top as in \S2.7(c). This argument also covers native lines. Rankin prime cancellation and bounded replacement on a natural-density-zero set give the desired prime means. Projection of a first coefficient involves precisely the places of relative degree one in an induction. All other primes upstairs cost $O(\sqrt Z)$ through norm $Z$. Thus projection uses no uncontrolled downward image of a sparse set. Expand the class indicator and apply \S2.7(d).

\needspace{3\baselineskip}
\noindent \textbf{(d) Actual binary change and the finite range of the recurrence.}

With test 2 adjoin to the two-part the three-part of $J/K_*$ to form $J_{23}$. On the route to $P^{J_{23}}$ the only nontrivial effective complements are three-groups of exponent three on binary layers. For characteristic three the normal three-part acts trivially on simple sections and the two-part is killed by hypothesis. In larger characteristic both parts are killed. Hence the true binaries are available there by the primitive reduction and alternating quartic proof of \S8.5(a)--(b). The top cusps remain cuspidal by the original elliptic open image.

The remaining index to $Y$ is prime to six. At each descending prime step of order $r\ge5$ take the determinant-normalized binary. Its arithmetic supports are rational, including ramified places by the Tate-normalized coefficient equivariance of Clozel--Thorne \S2.1 applied to the arithmetic conjugates identified by upper uniqueness. At any local element with zero monodromy the two candidate and true pairs have the same $r$-th powers. A discrepancy would give a primitive $r$-th root of unity in a compositum of two quadratic fields, impossible since its Galois group has exponent at most two. The arithmetic elliptic polynomials at local elements are rational by the finite-field endomorphism description after potential good reduction. At multiplicative-type places odd restriction determines the special block by its determinant and the odd-power comparison. Infinity is already known.

Apply the odd comparison with actual binary in the proof of Appendix B, \S\S{}B.2--B.8. Its field hypotheses are a genuine binary over $Y$, and true symmetric powers on the odd comparison. Here the phrase ``all powers'' in that proof can be truncated for degree $m$. The errors $R_i=S_i-US_{i-1}+S_{i-2}$ have $5\le i\le m$. The integral recurrence uses just these candidates against powers of the binary through four and line inductions. The auxiliary quartics obtain their fresh candidates from a solvable extension of the same odd top, using cyclic steps above that top and descending over an odd comparison field. They do not call for larger degrees. Thus the common field selected in \S6.9(a) suffices. The local traces at good absolute degree-one primes have rational prime norm and integral elliptic trace even for a genuinely CM-field curve. The angular characters in that argument are pulled from the rational Eisenstein quadratic independently of the field of definition. There are no real signs. This gives the single and binary-twisted equations, with the possible equal-rank pole excluded by the independence of the two curves. The low transfers used there are unchanged.

\needspace{3\baselineskip}
\noindent \textbf{(e) Every pair of degrees.}

With test 3 every effective complement in \S6.9(b) has order prime to six. Along an edge $V\rtimes D$, all fields above the field of $V$ are reached by cyclic steps, so the selected powers are genuine there. The odd comparison for every intermediate of that edge now gives strong change by the argument of Proposition A.4. To recall the decisive checks, at an absolute degree-one prime of nonzero trace the arithmetic quadratic root field contains no nontrivial root of unity of order dividing $|D|$. Powering gives distinct labels away from finitely many primes by the odd valuation of the rational prime norm. Hence each candidate root is the unique prescribed root in its powered field. At zero trace the involution negating the ramified square root of the negative rational prime while fixing the bounded cyclotomic field gives the binary equality. The signed degree-zero phase comparison of Appendix A.1 then identifies the binary good lists and the tensor lists with the binary. Cancellation at vanishing binary trace uses the squared lists and the odd common power. The local tests of Appendix A.2 and Proposition A.3 recover each omitted parameter because a symmetric power has the stated binary types, cubic line inductions or quadratic inductions of planes as its basic types. No total reality is used at a mixed edge. Only the binary and each selected degree occur in these comparisons. This proves the needed strong changes on $Y$ and hence on $TY$. Apply \S2.7(b)--(c) term by term and project.

\section{Individual cycles of primes}\label{sec:7}

\needspace{4\baselineskip}
\subsection{Cubic and quartic first moments}\label{subsec:7.1}
\textbf{Analytic lemma.} Let $W/Z$ be cyclic of degree $d=3$ or $4$ and let $\pi$ be a unitary cuspidal binary on $W$. Suppose that after cyclic changes along a common tower, Galois over $Z$, its $d$ conjugates have the actual good lists of independent weight-two binaries, pairwise projectively inequivalent on every open subgroup with full connected special linear images. Include elliptic curves with pairwise geometrically nonisogenous conjugates. We allow $W$ itself as the top. Assume the changes to the top remain cuspidal. For every unitary Hecke character $\chi$ of $Z$, at unramified primes $v$ with a \textbf{specified generator} of $\operatorname{Gal}(W/Z)$ as Frobenius let $w$ be the unique prime above $v$. Then

\begin{equation}\label{eq:7.1}\tag{7.1}
\sum_{\mathrm N v\le X}\chi(v)\operatorname{tr}\pi(w)
                             =o(\operatorname{Li}(X)).
\end{equation}
Use unitary Satake normalization and the specified Frobenius condition in the sum. This is a signed first moment. The upper count has scale $\operatorname{Li}(X)$ up to norm $X^d$.

We require matching on the common top of good lists for the full cyclic changes, outside finitely many places. No density-one matching on the top is substituted here. The powers to that top give unitary-modulus roots at good places even before change. Translated twist equivalences between conjugates are impossible by the comparison of endomorphisms on the top.

\needspace{3\baselineskip}
\noindent \textbf{(a) A unit for the exterior cube.}

In degree three put $I=\operatorname{AI}_{W/Z}\pi$. It is a unitary cusp of rank six since the three conjugates are distinct. Write $\rho$ for a generating cubic character and fix a finite common omission containing infinity, all ramification and the exceptional primes in the comparisons. For $j=0,1,2$ set

\[
H_j(s)=L^S_Z(s,\wedge^3 I\otimes\chi\rho^j).
\]
We claim \textbf{all three} are units on the line of one. The available exterior-cube pole theorem by itself would not give this conclusion for arbitrary characters.

First multiply the three. By the good cyclic restriction identity this gives the incomplete exterior cube on $W$ of the direct sum of the three conjugates $\pi_0,\pi_1,\pi_2$, twisted by $\chi_W$. Expanding gives the six standard terms $(\det\pi_i)\pi_j$ for $i\ne j$ and the tensor $\pi_0\pi_1\pi_2$. Realize the last by the binary tensor transfer of the first two paired with the third. The tensor of the first two is cuspidal. Indeed after change to the top its endomorphism product has the four terms from the two adjoints plus the trivial lines, with only the constant pole by independence and Rankin theory. Thus it is a cusp there and also below, since a genuine sum cannot change to one cusp. Equivalently use the two adjoints already over $W$ and exclude equality after change. There is no translated Rankin pole with the third binary by rank. All seven incomplete products are units at the line of one. Use the usual strict local bounds for removed standard or pair factors. Consequently $\prod_j H_j$ is a unit there.

For separation we only need the meromorphic continuation of the three partial products \cite[Theorem 3.2]{GR}. Fix a height $t$ and put $\nu=\chi|\cdot|^{it}$ and $\mu=\omega_I\nu^2$. Write $n_j$ for the integral orders at one after translation, poles counted positively. They sum to zero by the preceding product. Let $\zeta$ be a primitive cube root and label Frobenius classes by $\rho(v)=\zeta^k$. Let $a_k$ be the conditional logarithmic prime mean of the exterior trace times $\nu(v)$, with weights $(\mathrm N v)^{-\sigma}/\log(1/(\sigma-1))$ as $\sigma\downarrow1$ and class normalization by three. These means exist by Fourier inversion of the three Euler logarithms: higher powers have bounded sum and the normalized logarithm tends to the integer order. Thus

\begin{equation}\label{eq:7.2}\tag{7.2}
n_j=\tfrac13\sum_k a_k\zeta^{jk},\qquad
 a_0=0,\qquad \sum_j n_j^2=\tfrac13\sum_k |a_k|^2.
\end{equation}
On each generating class the exterior trace is the upper binary trace, as verified below. The determinant of the induced matrix is the determinant around the cycle. Thus the twisted trace $u_v$ is a square root of $\mu(v)$ times a real number in $[-2,2]$. In any direction $\phi$ we have

\[
(\Re(e^{-i\phi}u_v))^2\le 2+2\Re(e^{-2i\phi}\mu(v)).
\]
If $\mu$ is not a character of the step, its conditional logarithmic means are zero by the Hecke prime theorem or the three Hecke logarithms at one. Cauchy in the direction of each mean gives $|a_k|^2\le2$ for $k=1,2$. Then $\sum_j n_j^2\le4/3$, below the minimum two for a nonzero integral vector of sum zero. Otherwise multiply $\nu$ by a cubic step character to make $\mu$ trivial. This permutes the orders. Both generating means are now real, so $n_1=n_2$ and $n_0=-2n_1$. The squared norm would be at least six if nonzero, whereas $|u_v|\le2$ gives at most $8/3$. Thus all three products are units at every height.

\needspace{3\baselineskip}
\noindent \textbf{(b) Reading the first coefficient.}

For a generating Frobenius the action on $I$ is one three-cycle of planes. In the exterior cube only the term using one vector from each plane contributes to the trace. The sign of the cyclic reordering is positive. The trace is the trace of the product around the cycle, namely $\operatorname{tr}\pi(w)$. Equivalently the determinant polynomial is $\det(1-u^3\pi(w))$ and the coefficient of $u^3$ is minus the desired trace. Use the three cubic twists for finite Fourier projection and the prime argument of \S3.1(c) on the partial products of \S7.1(a). This proves (7.1) for each generator separately.

\needspace{3\baselineskip}
\noindent \textbf{(c) The quartic.}

Let $Z_2$ be the quadratic intermediate. Transfer the binary by positive Asai from $W$ to $Z_2$ with Ramakrishnan \cite[Theorem D(a)]{Ram02}, adjusting by the quadratic character if necessary. The resulting rank-four isobaric representation $S$ becomes the tensor of positions zero and two on $W$, hence is cuspidal by the adjoint argument above. Its conjugate becomes the tensor of positions one and three. They cannot be translated twisted duals, as comparison of endomorphisms on the common top would make the connected action on the first position simultaneously trivial and nontrivial. Thus both analytic Asai functions from $Z_2$ to $Z$ for $S$, with any lower line, are units on the line of one as in \S3.1(b). At generating Frobenius the two successive swaps give precisely the binary trace at $w$ for the positive convention. Project onto a specified generator by the four characters of $W/Z$, using the same analytic assertion for each line. This proves (7.1). We needed the first Asai to be an actual transfer only in binary rank, and the second only as a partial function.

\needspace{4\baselineskip}
\subsection{Marked cycles in a permutation field}\label{subsec:7.2}
Let $F$ be totally real or CM, let $R/F$ be finite Galois totally real or CM, and let $K$ be \textbf{any} intermediate. Use an elliptic curve on $K$ or a binary as in \S3.2, writing $\Omega$ for the $F$-embeddings of $K$ in $R$. Fix a finite Galois $L/F$ containing $R$, $N=\operatorname{Gal}(L/R)$ solvable, $G=\operatorname{Gal}(L/F)$. Take an intermediate $E=L^H$ and a cyclic tower $Y/E$. Put $H_1=\operatorname{Gal}(YL/Y)$ inside $H$. At a good prime $v$ of $Y$ with Frobenius represented by $x\in H_1$, the primes of the \'etale algebra $Y\otimes_F K$ are indexed by the cycles of $x$ in $\Omega$. A cycle $I$ of length $d$ gives a residue field of size $(\mathrm N v)^d$. If the prime is recorded without a choice of Frobenius lift, the intrinsic marking is an orbit $\mathcal I$ of these cycles under $C_{H_1}(x)$. Count \textbf{all} primes in that orbit, with multiplicity one per cycle.

\begin{theorem}
Assume the $d$ conjugate binaries at the positions of the chosen cycle are pairwise projectively independent on all open subgroups over $R$, with connected special linear derived images. For elliptic curves it suffices that they be non-CM and pairwise geometrically nonisogenous in that cycle. No independence with other cycles is required. With $y=x_2$ put
\begin{equation}\label{eq:7.3}\tag{7.3}
A=S_{N\langle y^d\rangle}(y^d),\qquad
                          A\le H,\quad C_{A'}(x)=1.
\end{equation}
Then the normalized traces in $\mathcal I$ with the specified relative conjugacy class of $x$ have the full signed semicircle law for $d=1,2$. For $d=3,4$ their signed first moment is zero. Use finite determinant cells as in \S3.2. Every stated nonconstant character test also vanishes with a native unitary line on $Y$, or a line on the selected upper field component evaluated at its prime. The latter assertion uses a fixed character on that actual factor of $Y\otimes_F K$. The number of marked primes through upper norm $Z_0$ is asymptotic to
\begin{equation}\label{eq:7.4}\tag{7.4}
|\mathcal I|\,\frac{|\operatorname{cl}_{H_1}(x)|}{|H_1|}
                              \operatorname{Li}(Z_0^{1/d}).
\end{equation}
\end{theorem}
In particular with $N=1$ there are \textbf{no finite tests to check}. This includes every real or CM field $K$ of arbitrary degree with its real or CM normal closure, and every cyclic tower above any intermediate of that closure. One can compose in any further real or CM Galois field at the start. If $y^d=1$, (7.3) is automatic even with arbitrary solvable $N$. For a mixed extension reached by base change, only the original systems on $K$ are being used. There is no potential automorphy assumption on arbitrary curves given solely on mixed fields.

\needspace{3\baselineskip}
\noindent \textbf{(a) A cyclic return field.}

The group $H_1$ is subnormal in $H$ by restriction, so $A\le H_1$ by the normal generator argument. Write $U=A\langle x\rangle$, $V=L^U$ and $Q=L^A$. Since $x$ normalizes $A$ and centralizes its normal generator, $U'=A'$ and $U/A'$ is cyclic generated by $xA'$. Thus $xA'$ is a single $U$-class by (7.3). Its indicator is a combination of lines on $U$.

Choose $i$ in the cycle, with corresponding field $K_i$. The action of $A$ fixes every position of $I$ because its image modulo $N$ is generated by $y^d$, a power of $x^d$. The stabilizer of $i$ in $U$ is $A\langle x^d\rangle$. Thus $VK_i/V$ is cyclic of degree $d$, $Q/V$ is cyclic, and $Q/VK_i$ has odd degree. The last assertion follows since the two-part of $x^d$ is in $A$. As in \S6.2, $Q$ is reached by cyclic steps from $X=L^{N\langle x\rangle}$.

Project first to $V'=YV$. The relative group of $YL/V'$ is $U$, so none of these cycle lengths drops at this stage. For a fixed Frobenius lift $x$ the cosets $hU$ contributing to $xA'$ are precisely $C_{H_1}(x)U/U$. They send $I$ to the cycles of $\mathcal I$ with identical multiplicities by transitivity. At each degree-one lift the corresponding prime of $V'K_i$ has residue field identical to the selected marked residue field, by the length $d$ on both sides. The same statement holds for any chosen native upper line pulled there by norm from the factor through $YK_i$. Consequently vanishing for the prime sum on $V'$ with the indicator of $xA'$ proves vanishing for the marked prime sum, up to a fixed positive multiplier. Higher-degree lifts of the \textbf{lower} primes contribute $O(\sqrt X_1)$ through lower norm $X_1$. Formula (7.4) follows directly from Chebotarev and the cycle count.

\needspace{3\baselineskip}
\noindent \textbf{(b) Potential automorphy and comparison in the correct density.}

For a fixed moment take the simultaneous CM auxiliary $P/F$ of \S3.1 for the selected conjugate systems over $R$, using a CM enlargement if necessary. Resolve the constant by Brauer on $\operatorname{Gal}(V'P/V')$. On a term $Z=V'P^J$, $M=ZQ$ has all the requisite true upper cusps. Indeed $X\subset P^J$, and starting at $P^J K_j$ for each position $j$ one reaches $M$ by adjoining $Q/X$ and then the tower. Every conjugate in the designated cycle is defined on $Q$. The argument of \S3.1(b) uses the original Galois system on each $K_j$ in descending to $P^J K_j$. Enlarge all ground fields by a fixed CM auxiliary on the potential side only, if needed for selecting $P$.

If the order of the action on $I$ drops on passage to $Z$, no degree-one lift to $Z$ can belong to $xA'$. Such a term contributes zero in the lower-density calculation. Otherwise $W=ZK_i$ is cyclic of degree $d$ over $Z$, $M/Z$ is cyclic and $M/W$ odd. The other fields $ZK_j$ for $j\in I$ coincide with $W$, using the common stabilizer in the cyclic permutation group. The indicator of $xA'$ restricts to a combination of lines supported in sum on a specified generating Frobenius of $W/Z$. Insert this generator indicator in each summand. A pulled upper line on $W$ evaluated at the unique prime over the lower one becomes its diagonal restriction, by the unchanged uniformizer. This also handles the upper determinant indicator.

Apply the odd descent of \S6.2 to a selected symmetric power on $W$. Here one needs the following version of its root exchange. On primes of $Z$ with the specified generating Frobenius, the roots at the unique upper prime have infinite ratio and are exchanged over any prescribed fixed number field outside a set of \textbf{lower} density zero. To check it, induce the binary from $W$ to $Z$ at the coefficient level. On the subgroup fixing $W$ its $d$ conjugates have the product of special linear groups in the connected image by the subdirect argument of \S2.8. Thus the product of matrices around the generating cycle has varying squared trace over determinant on every relevant component. This excludes torsion ratios as in \S6.2.

For the residual argument first restrict the conjugates to a common Galois field containing $R$ and $W$. At large split coefficient primes Lemma 7.1.3 of Allen et al. gives the individual groups over the original CM fields. Restricting further by a \textbf{fixed} finite degree cannot remove the special linear subgroups for all sufficiently large primes. Indeed intersect with the special linear group and act on the cosets. Its only possible nontrivial simple quotient has order larger than the factorial of the degree. Perfection excludes an abelian image. The graph exclusion of \S6.2 gives the full joint product there, by comparing characteristic-zero traces on that common open subgroup. Hence the induced residual image on the subgroup fixing $W$ contains that product too. On each generating coset, varying one factor varies the product around the cycle uniformly in a determinant coset. The nonsplit count at arbitrarily many independent split coefficient primes in \S6.2 applies unchanged. This proves exchange. In the case $d=1$ this is ordinary root exchange.

Consequently (6.3) gives the prescribed first traces at the desired places after bounded replacement, although these places can have density zero on $W$. Use the standard function in degree one of the field extension, both Asai signs in degree two, and \S7.1 for degrees three and four with the binary itself. The latter candidates have actual cyclic changes to the common top by construction. Apply the line projections above and return to $Y$. No extrapolation to higher moments in degrees three or four enters.

\needspace{3\baselineskip}
\noindent \textbf{(c) When the extension sees an actual power.}

Even the proposed target measure changes for descended data. Suppose the upper curve is obtained from one on $F$ and the lower signed semicircle law holds in a chosen relative class, for example by \S3.1 on a tower with additional real or CM Galois conditions using the single-coordinate argument. A length $d$ then reads $2\cos(d\theta)$ for lower trace $2\cos\theta$. For $d\ge3$ its law is the arcsine density $1/(\pi\sqrt{4-t^2})$ on $[-2,2]$. Indeed all positive cosine modes of $d\theta$ integrate to zero against $(1-\cos(2\theta))\,d\theta/\pi$ on $[0,\pi]$. For $d=2$ the mean is $-1$ and the density is $(1-t/2)/(\pi\sqrt{4-t^2})$. Thus the independence hypothesis has mathematical content.

For truly independent conjugates there is a precise obstruction to deducing the missing moments by proper-subtuple laws. In the group $\mathrm{SU}(2)^p\rtimes C_p$ on a prime cycle $p\ge3$ change Haar density only on the generating components to

\begin{equation}\label{eq:7.5}\tag{7.5}
1+b\,C_4(\operatorname{tr}(g_1\cdots g_p)),
                       \qquad 0<|b|<1/5,
\end{equation}
taking the product in the order of the component cycle. This is positive, central and normalized on each component. All ordinary proper marginals of the independent block matrices are unchanged by integration over one omitted matrix. The entire identity component, all components' masses, and the generating first moments are unchanged, but the fourth character mean on a generating component is $b$. The same construction works for a cyclic quartic by leaving the nongenerators alone. For a prime cycle a genuinely invariant scalar test nonzero there must see an orbit-stable highest weight, hence has equal indices all around that cycle by restriction and Clifford theory. The doubled or higher diagonal tensor is exactly the kind of test missing from the first-moment argument. This is an obstruction to that inference, not an arithmetic counterexample or a claim of impossibility by other methods.

\needspace{4\baselineskip}
\subsection{Geometric periods one and two}\label{subsec:7.3}
Use the fields, cycle $I$, length $d$, generator $x$, marking and counting of \S7.2. Let $A/K$ be a non-CM elliptic curve. The $d$ conjugate curves on this cycle need \textbf{not} be pairwise geometrically nonisogenous. Let $k$ be the size of the orbit of the geometric isogeny class of its first member under $x$. This is the period of the cyclic list up to geometric isogeny. Write $e=d/k$.

\begin{theorem}
Suppose $k=1$ or $2$, with \textbf{no bound on $d$}. In (7.3) use $k$ in place of $d$, thus
\begin{equation}\label{eq:7.6}\tag{7.6}
A_* = S_{N\langle y^k\rangle}(y^k)\le H,
                            \qquad C_{A_*'}(x)=1 .
\end{equation}
\end{theorem}
In particular no test is needed when $N=1$. Then on every marked cycle orbit of \S7.2 the upper normalized trace has the distribution of

\begin{equation}\label{eq:7.7}\tag{7.7}
\lambda\,2\cos(e\theta),
       \qquad \theta\sim (1-\cos(2\theta))\,d\theta/\pi
                           \quad(0\le\theta\le\pi),
\end{equation}
with the finite sign $\lambda$ determined below. One can condition on the sign data before taking the measure. The count is (7.4) before refinement. If $k=1$ and $d$ even, \textbf{no condition (7.6) is necessary even with arbitrary solvable $N$}.

Thus for $e=1$ the law is semicircle, for $e=2$ the reflected or unreflected quadratic law of \S7.2(c), and for \textbf{every $e\ge3$} it is arcsine, independently of the sign. For a cycle of prime degree $p\ge3$, geometrically dependent conjugates necessarily have period one and give the arcsine law in the covered setting. There is no claim of the same measure for $p$ independent conjugates.

\needspace{3\baselineskip}
\noindent \textbf{(a) The short orbit over a real or CM field.}

Let $i$ be the first chosen position. Put $X=R^{\langle x|_R\rangle}$, $K_*=XK_i$ with $K_i$ the corresponding embedded field, and let $X_*$ be the intermediate of $K_*/X$ of degree $k$. These are totally real or CM fields. The extension $K_*/X$ is cyclic of degree $d$ since the stabilizer is generated in the cyclic image by the $d$-th power. Its subgroup over $X_*$ is generated by the $k$-th power. Thus all conjugates of the curve over $X_*$ are geometrically isogenous. Apply \S3.3(a) to $K_*/X_*$. Obtain a strongly irreducible binary $r$ on $X_*$ of finite unitary determinant $\delta$, restricting to the original binary times a finite character $\xi$ over $K_*$. For $k=2$ the conjugates of $r$ over $X$ are projectively independent on every open subgroup. Otherwise on a finite extension the corresponding elliptic binaries become scalar twists. Comparing determinants and killing a finite character would contradict the minimal period via Faltings.

Take a good prime with the designated generating action on $K_*/X$. At the corresponding prime of $X_*$ let $g$ denote Frobenius and $Q$ the residue size. Write $d_0=\delta(g)$ and choose a square root on that finite cell. The roots of $r(g)$ divided by $\sqrt Q\,d_0^{1/2}$ are $e^{\pm i\theta}$. At the upper prime of $K_*$ the normalized elliptic roots are therefore

\begin{equation}\label{eq:7.8}\tag{7.8}
\lambda\,e^{\pm i e\theta},\qquad
                     \lambda=\frac{(d_0^{1/2})^e}{\xi(g^e)} .
\end{equation}
The square of this scalar is one since $\xi^2=\delta|_{G_{K_*}}$. Changing the choice of square root changes the sign convention for the angle as well. The scalar is intrinsic for even $e$. The value of $\xi$ at the upper place is read downstairs by diagonal restriction to $X_*$ and then to $X$. Both extensions have one prime with unchanged uniformizer. The determinant values are likewise read by a finite line. The same calculation works on scalar extension whenever the cycle is still full. These characters concern the lifted counting field. There need not be a globally preferred label or square root on the original field $F$.

\needspace{3\baselineskip}
\noindent \textbf{(b) Projection with and without the test.}

Let $U=A_*\langle x\rangle$, $V=L^U$ and $Z=YV$. Under (7.6), $U$ is contained in $H_1$, as in \S7.2(a). Its derived group is $A_*'$, and $xA_*'$ is its class of $x$. Every element of this part has the identical action on $R$ as $x$, since $A_*'\le N$. Although $A_*$ need not fix the point $i$, it acts through powers of $x^k$ on the original cycle. In particular it preserves that cycle as a set. Consequently degree-one lifts with this indicator count all the cycles in the chosen centralizer orbit with equal multiplicity, precisely as in \S7.2. For a finite refinement such as (7.8) one counts on the lifts and pushes their contributions back. Its masses are the ordinary counts in the joint finite image there. The unrefined multiplicity is constant since the eligible cosets are $C_{H_1}(x)U/U$.

For $k=2$ the quadratic field is $X_*/X$ and the chosen $x$ in $U$ exchanges it. The proof on the field of the part in \S6.2(b) applies over $X$, with $R/X$ cyclic and $N$ unchanged, to $r$ with the indicator $xA_*'$ and the tower $Z/V$. Indeed $L^{A_*}$ contains $X_*$ and the comparison over $VX_*$ is odd cyclic. For $k=1$ use the ordinary single-coordinate version of the same proof with no exchange, namely odd descent over $V$ and a standard function. In either case use the lines from (7.8). The determinant-normalized shorter trace has the semicircle law in each cell. Projection counts only degree-one lifts of lower primes and so retains the exact power in (7.8). This proves (7.7).

Finally suppose $k=1$ and $e=d$ even with no action test at all. Instead of $U$ take just $\langle x\rangle$. Then $V=L^{\langle x\rangle}$ is an intermediate over $X$ and $Z=YV$ is still a cyclic tower over $V$. This time the formula requires only the absolute value of the trace of $r$ on $Z$, since $2\cos(e\theta)$ is an even polynomial in $2\cos\theta$. Use the unrestricted ordinary folded theorem of \S3.3(a) over $X$ with residual solvable kernel over $R$. Include the finite record on $Z$ prescribing $x$ and the finite lines of (7.8). The same degree-one projection proves the result.

As a further example without (7.6), take $k=e=2$, so $d=4$. With just the cyclic subgroup and its marking the unrestricted \textbf{second moment} of \S6.6 on the short orbit over $X$ gives conditional first moment $-\lambda$ on the original orbit in each sign cell. This differs from the zero in (7.1) for four independent positions. For the law here the entire second-character distribution would be needed, so this last assertion is only a mean.

\needspace{4\baselineskip}
\subsection{An integer criterion for the remaining moments}\label{subsec:7.4}
\textbf{Conditional theorem.} Let $W/Z$ be cyclic of degree $d>1$. At good primes take tempered determinant-one binary lists on $W$ and their conjugates. For $m>0$ let $T_m$ denote the positive tensor induction to $Z$ of the degree $m$ symmetric parameters. This just defines good Euler matrices. For a generator of the dual cyclic group write $\rho$. Assume:

\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item For all $m>0$ and $0\le i<d$, the good Euler products for $T_m\rho^i$ have single-valued meromorphic germs at every point of the line of one, agreeing from the right.
\item In every \textbf{nongenerating} Frobenius class of the cyclic group the first traces of $T_m$ have prime mean zero, also after every imaginary norm translation. For this hypothesis the corresponding logarithmically normalized Euler means of \S7.4(a) suffice.
\end{enumerate}
If $d$ is not a power of two, all those germs are units and the upper traces at the inert primes have the signed semicircle law separately for each generator. In particular this holds for every odd prime degree. If $d$ is a power of two the same conclusion holds with the extra input that the \textbf{average second character over the generating classes} has logarithmically normalized mean zero at height zero. A positive probability model in \S7.4(c) shows why an exception is needed for this order argument.

For $d=3$ hypothesis 2 follows from 1 for the independent conjugate curves of \S7.2 in the cyclic totally real or CM setting, or on scalar extensions by cyclic towers retaining degree three. In this case the only missing hypothesis is meromorphy of the indicated tensor inductions in the remaining degrees. The binary case is supplied by \S7.1. Neither meromorphy for every $m$ nor the resulting unconditional full cubic law is asserted.

\needspace{3\baselineskip}
\noindent \textbf{(a) Orders as a simultaneous Fourier vector.}

Fix a generator of the cyclic group and let $\zeta$ be its $\rho$-value. Write $j$ for a class exponent. For $\sigma\downarrow1$ use prime weights

\[
\frac{(\mathrm N v)^{-\sigma}}
                             {\log(1/(\sigma-1))}.
\]
Each class has mass tending to $1/d$ by Chebotarev. At a generating class the trace of $T_m$ equals $C_m(z)$ for the upper trace $z$ by the cyclic product formula. For a fixed real $t$ write $a_j(m,t)$ for the limit on that class of the weighted mean of $C_m(z)(\mathrm N v)^{-it}$ normalized within the class, setting $a_j=0$ at nongenerators for the first traces under hypothesis 2. All limits exist. Indeed the Euler logarithms of the $d$ twists divided by the same logarithm tend to integers $n_i$ (poles positive), since a meromorphic germ is a power of the local variable times a unit. A bounded choice of the argument near the point along the horizontal ray is sufficient, since the Euler branch differs by a fixed integral turn. Higher prime powers are bounded in the logarithm. Thus by inversion

\begin{equation}\label{eq:7.9}\tag{7.9}
n_i=\frac1d\sum_j a_j\zeta^{ij},\quad
 a_j=\sum_i n_i\zeta^{-ij},\qquad
 \sum_i n_i=0,\qquad \sum_i n_i^2=\frac1d\sum_j|a_j|^2 .
\end{equation}
In particular at height zero $n_i=n_{-i}$ by reality. The $a_j(m,0)$ on a generator are integrals against probability measures on $[-2,2]$, by compactness and the limiting moments. Put $z=2\cos\theta$.

\needspace{3\baselineskip}
\noindent \textbf{(b) Vanishing at height zero.}

At the first nonzero degree other than two, $|a_j|\le2$ on every generator. This follows in degree one from the trace bound and for $m\ge3$ from $C_m-C_{m-2}=2\cos(m\theta)$. When $d$ is odd the integer vector in (7.9), if nonzero, has squared norm at least four. Indeed its sum is zero, its zeroth entry is even by the pairing, and any nonzero pair needs compensation. This contradicts $4\varphi(d)/d<4$. When $d$ is even but not a power of two the upper bound is strictly below two, which already contradicts a nonzero integer vector of sum zero.

For degree two the bounds are $-1\le a_j\le3$ on generators. Write $h=\varphi(d)/d$. Then $-h\le n_0\le3h$. For odd $d$ the only possibilities are zero and two. For even $d$ not a power of two the possibilities are zero and at most one. If $n_0=0$, the function $1+a_j$ on \textbf{all} classes is nonnegative with average one and integral Fourier coefficients. It is positive at zero and at some generator, since the generator mean of $a_j$ is zero. Thus each nontrivial coefficient has modulus strictly below one by strict triangle inequality and must vanish. This gives the desired conclusion.

If $n_0=2$, use $3-a_j$ instead. It is nonnegative with average one and integral Fourier coefficients. Some nonconstant coefficient must be nonzero since the value at zero is three. Its modulus is then one, forcing the support inside the kernel of the corresponding nontrivial character since zero belongs to the support. Hence $a_j=3$ on every generator. This forces $h=2/3$ and $z=\pm2$ almost surely on each generator. But $C_4(\pm2)=5$, giving the impossible integer $5h=10/3$ in degree four. For even $d$ not a power of two, if $n_0=1$, use $a_j^2\le2a_j+3$ on generators. The squared norm in (7.9) is at most $2+3h<4$, hence exactly two by integrality and parity. Symmetry forces $n_{d/2}=-1$ and no other nonzero coefficient beyond $n_0$. This makes $a_j=2$ on every odd $j$, including a nongenerator since $d$ has an odd prime factor. This is impossible. Thus the first nonzero degree cannot exist.

For a power of two impose the extra average test. In degree two $n_0=0$ forces zero as above. To rule out any first nonzero degree other than two, the squared norm bound is now two. Equality requires $|a_j|=2$ on \textbf{every} generator, and the integer vector of squared norm two, sum zero and inversion symmetry can only be supported at $0,d/2$. Hence all generators have the same value $2$ or $-2$. For $m=1$ this concentrates at an endpoint, contrary to the zero average second test. For $m\ge3$ equality forces $\cos(m\theta)$ identically one or minus one there. Take $k=2m+2$. Then $\cos(k\theta)=\cos(2\theta)$ almost surely. The average of $2\cos(2\theta)$ over the generators is $-1$ by the second test. The zeroth Fourier coefficient for $C_k-C_{k-2}$ would therefore be $-1/2$, impossible.

Thus on all generators the logarithmic distribution is $\mu$ by polynomial approximation. At arbitrary $t$ its absolute moments give $|a_j(m,t)|\le\int |C_m|\,d\mu\le1$ by orthogonality. Equation (7.9) has squared norm at most $h<1$. Every boundary order is zero. The logarithmic derivative and positive-shift prime theorem of \S3.1 now give \textbf{natural} means, and finite Fourier inversion gives the separate generator laws.

\needspace{3\baselineskip}
\noindent \textbf{(c) An order obstruction at powers of two.}

Give the nongenerators the usual component measures of $\mathrm{SU}(2)^d\rtimes C_d$ with independent Haar blocks. On each generating component instead give the cycle angle the law

\[
(1+\cos(2\theta))\,d\theta/\pi,
                           \qquad 0\le\theta\le\pi .
\]
This is a probability, realizable by weighting the Haar cycle product by the corresponding Radon--Nikodym derivative. Its odd symmetric means vanish and its positive even symmetric means are two, by the cosine expansion. Every nongenerating first trace of $T_m$ has zero mean by the independent Haar products around the cycles. The Fourier coefficients on positive even modes are $1$ at zero and $-1$ at $d/2$, zero elsewhere, since the generators are precisely the odd exponents. These pass all the integer tests at height zero. This example concerns possible order data, not construction of arithmetic Euler products.

\needspace{3\baselineskip}
\noindent \textbf{(d) Why the cubic input reduces further.}

If $d=3$, multiply the three meromorphic products for a fixed $m$. This is the good product over $W$ of the three conjugate symmetric powers tensored together. On $W$ the proper pair laws hold by the single and pair proof of \S3.1, or \S2.7 and \S2.8, over the indicated bases. Let $A=C_m(x_1)C_m(x_2)$ and $B=C_m(x_3)$. Each has second moment one and $\max|A|=(m+1)^2>m+1\ge |B|$. On a positive proportion of primes the gap between the absolute values is uniformly positive by the pair law. Thus the upper absolute mean of $AB$ is strictly below one by $2|AB|=A^2+B^2-(|A|-|B|)^2$. Partial summation gives the same strict bound for the normalized logarithm at every height. Its order is integral and hence zero. The product is a unit. Projection of its first coefficients gives zero on the identity component, since these are the only degree-one lifts and the identity weight is multiplied by three. This proves hypothesis 2. In the binary case the six cross terms of \S7.1 are over $W$. Over $Z$ the ordered pairs of unequal positions form \textbf{two} cyclic orbits represented by $(0,1)$ and $(0,2)$. Divide the exterior cube over $Z$ by the two ordinary inductions of $(\det\pi_0)\pi_1$ and $(\det\pi_0)\pi_2$ from $W$, with the pulled-back line. The dimensions are $6+6+8=20$. The remaining eight is the positive tensor induction since a three-cycle has positive sign. The lower cubic twists restrict trivially on the two induced terms. This proves the required meromorphy. In particular no general analytic triple tensor transfer is needed for the reduction in higher degrees.

\appendix

\section{Comparison by absolute degree and local recovery}\label{app:A}

\needspace{4\baselineskip}
\subsection{A phase lemma and absolute degree one}\label{subsec:A.1}
For different forms of strong multiplicity one see Rajan \cite{RaJ} for Galois representations, Ramakrishnan \cite{Ram94} for $\mathrm{GL}_2$, and Kaczorowski and Perelli \cite{KP} for the Selberg class with polynomial Euler product. Here we need a statement for signed quotients of degree zero, possibly over different fields. The hypothesis measures the absolute logarithmic coefficients together in unit intervals, and the conclusion recovers every retained rational-prime factor before we separate places by twists.

\begin{lemma}\label{lem:A.1}
Here and below a finite omission can be enlarged to contain all places over finitely many rational primes. Consider a quotient of finite products of completed standard and Rankin functions, in unitary normalization, with integral exponents and total signed degree over the rationals zero. The same argument applies to meromorphic products furnished with (2.1) whose dual is obtained by complex conjugation in the unitary convention and whose archimedean factors are the usual gamma products, with total signed degree zero. Denote the logarithm of its incomplete Euler product by
\[
\sum_{p,k\ge1} a_{p,k}p^{-ks},
\]
with $p$ running over retained rational primes. Assume the logarithm at each fixed $p$ is absolutely convergent at one half and
\begin{equation}\label{eq:A.1}\tag{A.1}
\sum_{j\ge0} M_j^2<\infty,\qquad
 M_j=\sum_{j\le k\log p<j+1}|a_{p,k}|p^{-k/2}.
\end{equation}
Then every $a_{p,k}$ vanishes.
\end{lemma}
\begin{proof}
On $\Re s=1/2+\eta$ with $\eta>0$ the absolute sum is bounded by $\sum_j M_j e^{-\eta j}$, finite by Cauchy--Schwarz. For any finite subsum with frequencies $\lambda=k\log p$ and coefficients $b_\lambda=a_{p,k}p^{-k/2}$, Gaussian majorization gives, for $T\ge1$,
\[
\frac1T\int_T^{2T}\left|\sum b_\lambda e^{-it\lambda}\right|^2dt
 \ll\sum_{\lambda,\mu}|b_\lambda b_\mu|e^{-T^2(\lambda-\mu)^2/4}
 \ll\sum_j M_j^2 .
\]
For the first inequality majorize the interval indicator by $e^4 e^{-t^2/T^2}$ and take the Gaussian Fourier transform. For the second, group the frequencies into the unit intervals of (A.1) and use $2M_jM_l\le M_j^2+M_l^2$. The resulting constant is at most $C=e^4\sqrt{\pi}\sum_{h\in\mathbb Z}\exp(-(\max\{|h|-1,0\})^2/4)$.

Write $F$ for the incomplete product, $F_X$ for the product over retained primes $p\le X$, and $M_j(X)$ for the mass in (A.1) from $p>X$. On the line $s=1/2+\eta+it$ the same bound applies to the tail of the logarithm, since damping only decreases the masses. For $z\ne0$ put $\Phi(z)=z/\bar z$. The identity $\Phi(e^w)=e^{2i\operatorname{Im} w}$ gives $|\Phi(e^w)-\Phi(e^{w'})|\le2|w-w'|$. As $\eta$ decreases to zero, the finite prime product converges pointwise by local absolute convergence, and $F$ has boundary values off its discrete divisor. Fatou's lemma therefore gives
\[
\frac1T\int_T^{2T}|\Phi(F(1/2+it))-\Phi(F_X(1/2+it))|^2\,dt
 \le 4C\sum_j M_j(X)^2 .
\]
The right side tends to zero independently of $T\ge1$ by dominated convergence in (A.1).

On the critical line the completed equation gives the complete product divided by its conjugate as a constant unit times a linear phase. Removing gamma factors and applying Stirling gives
\[
u e^{iat}t^{ic}(1+o(1)),\qquad |u|=1,\quad a,c\in\mathbb R,
\]
since the signed degree cancels the term in $t\log t$. Deleting the exceptional primes adds finitely many circle phases. They are smooth after cancelling removable points on the circle, since the quotient by the conjugate has modulus one. Include their inverses with the approximants. At a retained $p$ the phase is the exponential of the difference of an absolutely convergent power series without constant term and its conjugate on the unit circle. Its winding number is zero. If any coefficient at $p$ is nonzero, it is nonconstant by Fourier uniqueness. Every Fourier coefficient then has modulus bounded by a fixed $\rho<1$, since equality in the triangle inequality would give a monomial and the coefficients tend to zero.

If a coefficient at $p$ is nonzero, fix $X\ge p$. Take the normalized mean of the approximating phase, including the inverses of the exceptional phases, against $\bar u e^{-iat}t^{-ic}$ on $[T,2T]$. Replace each circle function by its Fej\'er polynomials. They converge uniformly, and the coefficient bounds $1$ and $\rho$ are preserved. By unique factorization at most one frequency tuple cancels the linear frequency $a$. Its contribution has modulus at most $\rho$, even with the factor $t^{-ic}$. Every other term tends to zero by integration by parts. Passing to the uniform limit bounds the limsup of the absolute mean by $\rho$. For the true phase the mean tends to one by Stirling. Cauchy--Schwarz and the preceding tail bound give a contradiction as $X$ tends to infinity.
\end{proof}

\textbf{Application.} For bounded good traces at all powers, equality of first traces at the absolute degree-one places off finite omissions gives (A.1) whenever the logarithm in question is the corresponding signed difference. The terms of absolute exponent two have mass $O(1/j)$ by the elementary prime upper bound on each such interval. Higher exponents are absolutely summable. A finite character can be chosen trivial at one place and ramified at its companions over the same rational prime by Grunwald--Wang \cite{NSW}, allowing order enlargement. New ramification in an unramified comparison makes both factors one, also after pullback along unramified extensions. Consequently the fixed deletion can be kept independent of this choice. This separates individual places when the twists are native to that field, and separates the aggregate over a base place for twists from the base.

\begin{proposition}\label{pro:A.2}
On all intermediate fields $D$ of a solvable Galois extension $L/F$, let $\Pi_D,\Theta_D$ be unitary isobaric sums of fixed respective ranks. The second can be the trivial line. Compare their good tensor lists with restriction of the tensor list on $F$. Suppose at every place where they differ the lists, after cancelling common terms, have all surviving entries of modulus one. Suppose further that at every good place of absolute residue degree one their traces agree with the prescription. Both hypotheses allow fixed finite exceptions. Then the full good tensor lists agree outside a finite set.
\end{proposition}
\begin{proof}
For any nested pair in the family the two conditions hold relative to that pair. Indeed taking powers preserves a signed difference supported on the circle, and a place of absolute degree one has degree one down the entire chain. The term \emph{tensor list} requires only ordinary Rankin factors.

We shall compare quotients of signed degree zero whose good logarithms are the indicated differences, with a common character on the target. At an absolute exponent $b=k f(w/p)$ the damped log difference is bounded by a constant times $p^{-b/2}/k$. Terms with $b=1$ vanish. For $b=2$ the unit interval masses are $O(1/j)$ by the elementary upper bound for the prime count, and those with $b\ge3$ are summable. Thus Lemma A.1 gives equality at each rational prime separately. We can isolate one place of the field supplying the twists by a character trivial there and ramified at its companions over the same rational prime. This follows by weak approximation of square classes or the Grunwald--Wang theorem \cite{AT}. All extensions in the calculation are unramified off the fixed deletion. At newly ramified places both local factors disappear because norms of units are onto in unramified extensions. The fixed deletion is independent of the separating twist.

Induct on the order of the Galois closure for an inclusion, using all intermediate lists. A composite step can first be split at a primitive first step and then treated over the new base with smaller closure. If the first step uses the full group, use the primitive argument directly. A cyclic prime step follows by changing both lower sums by cyclic transfer, applying the preceding comparison upstairs and separating by twists there.

In a nonnormal primitive step write $K$ for the current base and $P$ for the closure, with group $V\rtimes H$ and target $Y=P^H$. Indeed a minimal normal subgroup of a faithful primitive solvable permutation group is elementary abelian and transitive, hence regular. Its point stabilizer acts faithfully and irreducibly on it. For every proper $J<H$ the comparisons from $Y$ and from $K$ to $P^J$ are already known. For the latter first pass to $P^{VJ}$ inside $P^V$ and then use the smaller group $VJ$. Hence a prime of $Y$ whose Frobenius in $H$ generates a proper subgroup is settled by taking a place of relative degree one on $P^J$ for that subgroup.

The permutation representation on $V$ has a Fourier decomposition
\begin{equation}\label{eq:A.2}\tag{A.2}
\mathbb C[(V\rtimes H)/H]=
        \bigoplus_{[\lambda]\in H\backslash\widehat V}
           \operatorname{Ind}_{V H_\lambda}^{V H}\widetilde\lambda .
\end{equation}
Here $H_\lambda$ is the stabilizer and the tilde extends the weight trivially on it. Projection gives the prescribed good product on $Y$ as a product of genuine Rankin functions over $P^{V H_\lambda}$, twisting one factor by the indicated line. All these smaller comparisons hold by induction. The dimension identity gives signed degree zero on dividing, also with any common twist from $K$. Thus we obtain equality aggregated over each place of $K$ by the first paragraph. If some prime remains, $H$ is cyclic. A cyclic irreducible faithful action is multiplication by scalars in a finite field, so every nonidentity element fixes only zero. A Frobenius fixing a point and generating its stabilizer has just that fixed point and all other cycles of length $|H|$. The latter have trivial Frobenius in the stabilizer after taking this power and are already settled. Cancelling them proves the claim.
\end{proof}

\needspace{4\baselineskip}
\subsection{Localization and a positive form}\label{subsec:A.2}
Suppose two completed products agree at all good places with their duals and at infinity. If the comparison is available with arbitrary line twists, choose the line trivial at one finite place and sufficiently ramified at every other exceptional place. This kills all the latter local factors and duals, since inertia is finite on each Weil part and local norms map open groups to open groups. Prescribed finite-order local characters can be included, and an unramified unitary part inserted by translation of the variable. If at the remaining place the quotient and its dual are units in $\Re s\ge1/2$, (2.1) makes the quotient a unit everywhere. It is rational in the inverse norm variable and equal to one at zero in that variable, hence identically one. The same applies to an aggregate over a base place. If only the bound on the line $\Re s=1$ is known, reflection gives equality of orders at zero. These arguments allow different conductors.

For local blocks as in (2.2) write $b_k(P,Q)$ for the pole order at zero of $L_k(s,P\otimes Q^\vee)$, extending bilinearly. Put $[P,Q]_k=(b_k(P,Q)+b_k(Q,P))/2$. Clebsch--Gordan and the invariant space for Frobenius give

\begin{equation}\label{eq:A.3}\tag{A.3}
b_k((U,b,i),(V,c,j))=
 \mathbf{1}_{U\simeq V}
  \left(\mathbf{1}_{i=j,\,b=c}+\mathbf{1}_{|i-j|=1,\,b-c=-1/2}\right).
\end{equation}
Indeed the exponents are $b-c+(|i-j|+2a)/2$ for $0\le a<\min(i,j)$ and $|b-c|<1$. The off-diagonal terms join neighbors on disjoint finite paths. Each vertex has at most one neighbor of either adjacent length, since at most one of $b\pm1/2$ belongs to the open interval. A cycle is impossible at a vertex of greatest length. On each path the quadratic form is

\begin{equation}\label{eq:A.4}\tag{A.4}
\tfrac12\left(x_1^2+x_s^2+
                               \sum_{i=1}^{s-1}(x_i+x_{i+1})^2\right),
\end{equation}
including $s=1$. Thus it is positive definite. Here the paths are those on the finite union of the supports in the comparison.

We describe the tests that let us use this form. Suppose the prescribed change $R$ of an actual source and an actual sum $S$ on $Y$ agree at infinity and almost everywhere. Suppose the permutation module for $Y$ over the base is a sum of line inductions from fields already having strong changes of the source. A \emph{test} is a unitary isobaric representation on the base having strong changes on $Y$ and those fields, with bounded Weil parameters and zero monodromy at the place being tested. For the mixed comparison below we take the test tempered at all finite places. To see exactly which functional equations are available, let the base be $F$, let $\pi$ be the source, and write the permutation representation as a sum of inductions of lines $\lambda_i$ from $F_i$. For $\Theta$ equal to the source or the test and $\xi$ any character of $F$ we have, in completed notation,

\[
L_Y(s,R\otimes\Theta_Y^\vee\otimes\xi_Y)
       =\prod_i L_{F_i}\bigl(s,\pi_{F_i}\times
                  (\Theta_{F_i}^\vee\otimes\lambda_i\xi_{F_i})\bigr).
\]
On the left the restriction $\Theta_Y$ is interpreted formally when $\Theta=\pi$. This identity follows at each base place by tensor projection and the double cosets of the decomposition group, with the product over all places above it. The dual identity uses the inverse lines, which also induce to the permutation module. Thus both prescribed products have functional equations. The actual products have the same properties directly. For example the endomorphism product on an inducing field is that of the changed source with its dual twisted by the inducing line. This expansion uses the entire parameter, including the auxiliary special linear variable.

Fix a base place $v$ and take the character trivial there and sufficiently ramified at every other exceptional base place, using \cite{AT}, allowing twice a prescribed exponent. This suppresses both factors and their duals there since inertia is finite and norms of open subgroups are open. The remaining mixed ratio over $w\mid v$ and its dual are units for $\Re s\ge1/2$ by (2.2). Their functional equations make the ratio a unit everywhere, since quotients of epsilon exponentials have no divisor. It is rational in $q_v^{-s}$ and one at zero in that variable. Thus the mixed factors agree in aggregate. For the endomorphism ratio the same argument gives a unit at one since the sum of two displacements is greater than $-1$. Reflection gives a unit at zero, hence

\begin{equation}\label{eq:A.5}\tag{A.5}
\sum_{w\mid v} b_{Y_w}(S_w,S_w)
               =\sum_{w\mid v} b_{Y_w}(R_w,R_w).
\end{equation}
For a unitary basic type of the source available up to unramified twist as the local test, the mixed identity determines the multiplicities paired against its restriction, separately for each length and real center. Indeed translating $s$ reads at phase one the dimension of the intertwiner space against the Weil action on the kernel of monodromy, with endpoints $b+(j-1)/2$. Weight each block by its multiplicity against the test, adding over the completions by induction to the base or, equivalently, Frobenius reciprocity. Explicitly for a unitary basic test type $T$ over the base, a block $(U,b,j)$ at $w$ contributes

$\dim\operatorname{Hom}_{W_{Y_w}}(T|_{W_{Y_w}},U)$

to the pole order at $s=-b-(j-1)/2$. An unramified unitary twist can be removed by shifting the whole product vertically, since the normalized absolute value restricts to the normalized absolute value. These nonnegative integer weights are paired at opposite centers by unitarity. The smallest remaining endpoint $e$ has nonpositive center, so $(j-2)/2<e\le(j-1)/2$ determines $j$. Remove it and its partner $j-1-e$ if distinct, and iterate. This argument is valid for a reducible restriction. If all original types are available, (A.3) therefore gives

$\sum_{w\mid v}[S_w-R_w,R_w]_{Y_w}=0$.

Subtract twice this equality from the difference in (A.5). Positivity forces equality at each completion.

In the simultaneous problem the permutation hypothesis is obtained by induction on the target degree. For $Y=L^H$ choose a subgroup in which $H$ is maximal, pass to its faithful primitive quotient, apply (A.2), inflate and induce to the whole group. Every orbit on $\widehat V$ has size less than $|V|$ because the trivial weight is fixed and $|V|>1$. Thus every inducing field has smaller degree than $Y$ over the original base. In this induction the tests are needed only for the original types. For an individual target the same proof works if the inducing groups in its permutation decomposition can all be taken subnormal in $G$ and the tests are available on that target. In this case cyclic towers supply the inducing fields directly.

The multiplicity calculation applies to signed sums of paired blocks as well. For the endpoint reconstruction place all terms with negative coefficient on the other side, moving both members of an opposite-center pair together. In particular at a finite place of zero monodromy and finite unitary image, testing against the inverse of a line gives its virtual multiplicity by the order at zero. If the completed equations and good equality are available on all towers with every native line, this multiplicity is known on every finite-index subnormal local restriction. Indeed refine the corresponding local chain to cyclic prime steps and globalize one at a time with the entire degree at the chosen place by Grunwald--Wang \cite{NSW}. At the end prescribe the given line, allowing a larger global order. One can restrict first to a finite quotient recording all the local actions. On a metabelian quotient these tests determine the entire virtual character. For an irreducible choose a weight on the abelian derived subgroup. Its stabilizer contains that subgroup and hence is normal. On the weight space the derived subgroup acts by scalars, so the image is nilpotent of class at most two. Every irreducible of a finite nilpotent group is induced from a line on a subnormal subgroup. Indeed a primitive faithful irreducible would make every abelian normal subgroup central by the weight decomposition. In a nonabelian nilpotent group the preimage of a nontrivial cyclic subgroup in the center modulo the center contradicts this. Induction on the order now gives the assertion, including the original induction from the stabilizer.

\needspace{4\baselineskip}
\subsection{Low transfers and simultaneous local tests}\label{subsec:A.3}
In small ranks we use the binary tensor product, the tensor product of ranks two and three, the symmetric square and cube, and the fourth power when the cube is cuspidal \cite{Ram}, \cite{GJ}, \cite{KS}, \cite{Ki}. Specifically use the all-place tensor comparisons of \cite{Ki} Proposition 5.1.5 and \cite{KS} Theorems A and 5.1. The tensor with the dual gives the adjoint after removing the trivial line, also by \cite{Ki} Corollary 5.1.7. Use \cite{KS} Theorem B for the cube and \cite{Ki} Theorem 7.3.2 for the fourth. In particular $\wedge^2(\operatorname{Sym}^3 U)=(\det U)\operatorname{Sym}^4 U+(\det U)^3$. For a binary input of determinant $\epsilon$ Kim's fourth is $\operatorname{Sym}^4\otimes\epsilon^{-1}$. Tensoring it by $\epsilon$ gives the full symmetric power. Tensoring it instead by $\epsilon^{-1}$ gives the projective five used in \S8.3(a). For the exterior square of a cuspidal four we use \cite{Ki} Theorem 5.3.1 with the local theorem \cite{Hen}.

\textbf{The binary and cubic tests.} We use the full character-twist converse in ranks two and three \cite{JL}, \cite[Theorem 1, p. 121, with no omitted places]{CPS}. In each application take the restricted tensor product given by the prescribed local correspondences. The central character is global by the determinant, initial convergence follows in a right half-plane, and the tests use all unitary characters including imaginary translations. For the finite or unitary Weil inputs boundedness gives local genericity. For a restriction of a unitary generic parameter the exponents remain in the strict range of \S2.1. The blocks are still unlinked in the sense of the generic classification. Indeed if the center difference permits overlapping integral translates, equal parities force equal centers and different parities force a difference of one half. In the latter case the longer segment contains the shorter. This also verifies genericity after a restriction.

A finite-image irreducible binary Galois representation with solvable image has a cuspidal match at almost all places by Langlands and Tunnell \cite{La}, \cite{Tu}. To see the all-place assertion, form its local candidate and twist by any unitary character. Brauer induction \cite{SeR} supplies the full equation and finite-order meromorphy. In $\Re s>0$ compare with the entire cuspidal twist by removing the finitely many exceptional factors by multiplication by polynomials and reciprocal gamma functions and inserting the tempered finite-image data. The resulting product is holomorphic there. The dual equation gives entireness everywhere. On a sufficiently far right vertical line absolute convergence and Stirling give boundedness. Use reflection on the left and Phragm\'en--Lindel\"of for the entire finite-order function in between. The converse theorem and uniqueness give the assertion. A unitary Weil representation with finite solvable projective binary image is a character twist of one of these or a sum of lines, by Tate lifting \cite[\S1.1 and Theorem 2.1.1]{Pat} and the scalar ratio of two lifts. To see why a finite lift suffices, choose determinant-one representatives of the finite projective image. Their scalar defect is a cocycle with values in roots of unity. Identify all roots of unity with the discrete group $\mathbb Q/\mathbb Z$ with trivial action. Tate's vanishing gives a continuous cochain on the absolute Galois group cancelling the defect. Its image is finite by compactness, so the corrected lift has finite image.

An irreducible induction of a unitary line from a cubic extension is strongly cuspidal. Every character test is a Hecke product on the cubic field. A pole up to translation would extend the inducing line to the ground field and make the induction reducible. Apply the ternary converse theorem. In a reducible induction there is a line summand, so the line extends by reciprocity. The remaining issue is the permutation module. In the nonnormal case this is one plus the dihedral two induced from a character of order three over the discriminant quadratic. The cyclic case is immediate.

For a binary or ternary cusp restricted to a nonnormal cubic apply the converse theorem to the prescribed restriction. The tests are Rankin products with the line inductions just constructed, by projection. In rank two the only possible pole comes from a twist of the dihedral two, which restricts to a sum of two lines. In rank three the exception is a twist of an irreducible cubic induction. Absorb the twist in its inducing character. Mackey restriction to the cubic is the sum of that line and a quadratic induction from the closure. These give the exact transfers also in the exceptions. This is the cubic method of \cite{JPSS}.

\textbf{The alternating quartic.} We also use strong isobaric change of a binary cusp to the field fixed by a subgroup of order three in an $A_4$-extension. Appendix B.1 proves this by realizing the induction of a line from the quartic, comparing the exterior square after passage to the cubic field and applying the character converse. When the acting group is smaller, use all orbits of the restricted four-letter action. A transitive proper subgroup is the Klein group, giving a tower. An orbit of length three comes from a cyclic three acting on that orbit, and the shorter orbits require only quadratic or trivial change.

\textbf{Globalization.} We give details of globalization, since an arbitrary local twist over a nonnormal field cannot be used in place of a restriction from the base. An irreducible unitary Weil type becomes finite after an unramified twist. A power of Frobenius centralizing the finite inertia image is scalar, so we can make that power trivial.

Lines of finite order globalize by \cite{AT}. We only prescribe finitely many local components, allowing the global order to double in the special case of Grunwald--Wang. For a line in a unitary Weil test we first remove an unramified unitary twist. A local induction of a line from a quadratic or cubic field globalizes by approximating a defining polynomial and applying Krasner's lemma, then globalizing the line. Its restrictions are sums of inductions in degrees at most three by Mackey theory. The preceding argument supplies their strong matches.

For a primitive binary local type the finite projective group is tetrahedral or octahedral. We use here that finite local Galois groups are solvable, and the finite subgroup classification in $\mathrm{PGL}_2$. Approximate the polynomial of the four-letter point field with the local permutation action unchanged. Indeed in the local splitting field choose disjoint small balls about the four roots and use Hensel's lemma. The global permutation group contains that local group, hence is $A_4$ or $S_4$. The projective embedding extends in the larger case since the tetrahedral embedding lies in an octahedral group inducing all its automorphisms. Lift the finite projective representation by Tate's lifting theorem \cite[\S1.1 and Theorem 2.1.1]{Pat} and adjust the scalar character at the place by \cite{AT}. The resulting linear group is solvable as a central extension. Each irreducible binary restriction has a cusp at almost all places by Langlands and Tunnell \cite{La}, \cite{Tu}. The character converse just proved upgrades each such match to all places.

Availability of tests is closed under induction through local cyclic towers. Realize each prime step globally by \cite{AT}, with one place above the given one, and use cyclic induction. On every intermediate field the Mackey terms are obtained after scalar extension of the tower, again by cyclic steps. In particular this proves availability for types with abelian inertia, including scalar wild inertia. Indeed the stabilizer of an inertia weight contains inertia, the weight extends across its cyclic Frobenius quotient, and the resulting multiplicity representation is a line. Induce along the unramified orbit.

\begin{proposition}\label{pro:A.3}
For simultaneous weak changes to all intermediate fields of a finite solvable Galois extension, with the prescribed parameters at infinity, all changes are strong if the original finite basic types are lines, binary types, inductions of lines of degree three or inductions of binary types across a quadratic extension. One can also use the cyclic towers just described. This includes every symmetric power of a binary parameter, with any character twist.
\end{proposition}
\begin{proof}
The induction on intermediate fields in \S{}A.2 applies because the Galois group is solvable. It remains to check the last inclusion. Nontrivial binary monodromy gives only lines as basic types, as does a sum of two characters. For a finite projective dihedral group all types have dimension at most two. In the tetrahedral and octahedral cases take the inverse image in $\mathrm{SL}_2(\mathbb C)$, since multiplication by scalars does not change the invariant spaces of a homogeneous power. For the constituents trivial on the central sign the only types beyond dimension two are the ordinary threes. In the tetrahedral case these come from a nontrivial weight of the Klein four. Indeed its three nontrivial weights form one orbit, and an irreducible above that orbit is induced from a line on the four itself. In the octahedral case the same three weights are permuted transitively and their stabilizers have index three. Each weight extends across its cyclic stabilizer quotient of order two, so again the multiplicity space is one-dimensional. A three-dimensional constituent nontrivial on the four is therefore induced from a line, and one trivial there factors through $S_3$.

For nontrivial central sign the binary tetrahedral group has just its natural plane and the two twists by nontrivial cubic characters. They are distinguished on a lift of a three-cycle by its nonzero trace, and exhaust the squared degree sum $12$. Restrict from the binary octahedral group to this index-two subgroup. Each irreducible with nontrivial central sign restricts irreducibly or is induced from a plane, since an invariant plane extends over a cyclic quotient. The same reducibility on this index-two subgroup holds for the actual Weil action because the change of individual matrix representatives is scalar. Frobenius reciprocity gives the quadratic induction in dimension four. This proves the proposition.
\end{proof}

\needspace{4\baselineskip}
\subsection{Lifting across an odd comparison}\label{subsec:A.4}
\begin{proposition}\label{pro:A.4}
Suppose the genuine cuspidal powers of a non-CM elliptic curve over a number field $D$ are available there, with their prescribed local parameters. The signature of $D$ is arbitrary. Take a solvable Galois extension $W/D$ with group $\Gamma$ and $U\triangleleft\Gamma$ of odd index. For a fixed degree it suffices throughout to include that degree and the binary. Suppose the specified powers have genuine changes to every intermediate containing $W^U$. For an unramified good prime $v$ of $D$ write $d_v$ for the Frobenius order in $\Gamma/U$. Assume, off fixed omissions, at all primes of absolute degree one with nonzero trace that the splitting field over $\mathbb Q$ of the elliptic polynomial omits the primitive $r$-th roots of unity for each prime $r\mid d_v$. Then each specified power has strong cuspidal change on every intermediate of $W/D$.
\end{proposition}
\begin{proof}
For $Y=W^H$ let $M=YW^U$. The group of $M/Y$ is $H/(H\cap U)$, a subgroup of the odd group $\Gamma/U$. The assumed changes above $W^U$ supply the powers on $M$ for every $H$ simultaneously. By Lemma 2.4 there are self-dual candidates $S_{j,Y}$ with true change to $M$ in each selected positive degree. Their arithmetic polynomials are rational and their infinity parameters correct. They are tempered by the upper change. No preliminary binary change to $Y$ is needed.

At a good absolute degree-one prime $w$ of $Y$ over $v$ the original arithmetic roots $\alpha,\beta$ have product the rational prime $p$ below $v$ and sum $a_v\in\mathbb Z$. The local degree to $M$ is exactly $d_v$ by restriction of Frobenius. If $a_v\ne0$, the ratio $u=\alpha/\beta$ is nontorsion off finitely many primes. Otherwise $u$ belongs to the finite list of roots of unity of degree at most two and $a_v^2=p(2+u+u^{-1})$ has odd valuation at $p$ away from that finite list of nonzero factors. The prescribed monomials of any degree remain distinct after raising to $d_v$. Each powered entry has a unique preimage in the candidate list and in the true list. Both preimages belong to the field of the powered entry by rationality of the two lists. Their ratio is a $d_v$-th root of unity in the original splitting field, hence trivial.

If $a_v=0$ the original pair is $\alpha,-\alpha$ with $\alpha^2=-p$. The binary candidate entries are these up to roots of unity of odd order dividing $|\Gamma/U|$, since the two powers are distinct. For $p\nmid 2|\Gamma/U|$ the cyclotomic field $\mathbb Q(\zeta_{|\Gamma/U|})$ is unramified at $p$. At any place above $p$ the polynomial $X^2+p$ is Eisenstein. Thus the quadratic involution over this field negates both candidate entries and hence the candidate trace. Rationality forces that trace to be zero. The determinant is one in unitary normalization by Lemma 2.4. This gives the prescribed binary list. Proposition A.2 applied simultaneously on all intermediate fields gives all good binary lists. Proposition A.3 gives every remaining local binary parameter.

For general $j$ use the actual binary as the second argument of Proposition A.2. The product traces agree at absolute degree one even at zero trace. Thus the good tensor spectra agree. To cancel the binary, write its unitary roots as $x,y$ and compare at a positive power $k$. If $x^k+y^k\ne0$ we can divide the traces. Otherwise $y^k=-x^k$ and the prescribed $k$-th powered monomials lie in $\{x^{kj},-x^{kj}\}$. The auxiliary trace is nonzero at all powers $2ka$, $a\ge1$. Hence the squared lists at power $k$ agree by Newton's identities. Every candidate $k$-th power lies in the same pair. Equality at the odd multiple of $k$ given by the local degree to $M$ determines the multiplicities of both signs. This proves all good powers. At this point the weak comparisons hold for every intermediate of $W/D$, with infinity already fixed by Lemma 2.4. Proposition A.3 applies to the original symmetric power of the binary parameter on $D$, giving the omitted local parameters simultaneously. Cuspidality follows also by the genuine change to $W$.
\end{proof}

\section{A binary twist over an odd comparison field}\label{app:B}
Let $X$ be a number field. Assume a non-CM elliptic curve $A/X$ has its true binary cusp $U$ there and all its symmetric cusps on one odd solvable Galois extension $M/X$. For each $m>0$ we prove the completed equation of finite-order meromorphic functions with a unitary line and with any unitary cuspidal binary over $X$ or over a tower from it. The products are units on the closed exteriors except at the ordinary translated duality poles in the binary case $m=1$. One needs only the selected upper powers through $\max(4,m)$ for this conclusion. We work with virtual local parameters, using addition for direct sum and multiplication for tensor product. At finite places we retain the auxiliary special linear group. All polynomial identities below are identities of characters when evaluated on group elements. We distinguish carefully the places where an identity of full characters is needed from those where equality of local factors suffices.

\needspace{4\baselineskip}
\subsection{Alternating quartic change}\label{subsec:B.1}
Here is the low-rank result used in the proof. We include the exterior-square argument for alternating quartics associated with Junwu Wang, deriving the assertion from the published transfers.

We use the character converses, genericity verification, solvable plane realization and cubic line induction of \S{}A.3. In particular the upgrade of a weak binary match there uses solvability only to obtain the weak match. Once given, the comparison by Brauer equations, holomorphy by inserting tempered finite-image factors on the right, reflection and the character converse also applies to a finite binary with nonsolvable projective image.

Let $L_1/k$ have group $A_4=V\rtimes C_3$, with $V$ the Klein group, $Y=L_1^{C_3}$, $K=L_1^V$. We first realize

\[
\sigma=\operatorname{Ind}_{W_Y}^{W_k}\theta
\]
for every unitary line $\theta$. The four weights on $W_{L_1}$ are either equal or distinct by double transitivity. When they are equal the projective action factors through $A_4$. A line summand gives the permutation up to twist, with its three induced from a nontrivial Klein weight over $K$. Otherwise the decomposition is two plus two. Indeed the matrix algebra on an irreducible summand is spanned by at most twelve lifts of the projective group elements, so has degree at most three. Apply the binary assertion.

For distinct weights the restriction to $W_K$ is irreducible, since the regular Klein action is transitive on its four weight lines. Induce the line by two cyclic quadratic steps \cite[Ch. III, Theorem 6.2]{AC}, with all-place compatibility by the restriction and induction argument of \S2.2. The orbit sets at each step are disjoint from their translates outside the corresponding subgroup, so the inductions are cuspidal. This realizes the restriction as a cusp invariant by the cubic action, by good comparison. Choose its descent $B$ on $k$ with determinant $\det\sigma$. The quotient of the determinants factors through the cubic, and raising to the fourth power is bijective there.

The six lines of $\bigwedge^2\sigma$ are indexed by unordered pairs of the four letters before any weights are combined. Over $K$ they group in three planes indexed by pairs of opposite edges. Each plane is induced from the line of a single edge on the preimage of its Klein stabilizer of order two, including the sign of an interchange. Different planes have disjoint weights on $W_{L_1}$ since edges in different planes share one vertex. The cubic permutes the planes transitively. Inducing one plane cyclically from $K$ therefore realizes the whole exterior square, allowing a reducible plane. By \cite[Theorem 5.3.1]{Ki}, \cite{Hen} the exterior square of $B$ is available with its local parameters. Its change to $K$ is this same upper list by uniqueness. Every constituent of that list has orbit length three, since the weight sets of the planes are disjoint. Hence every descent of the list is the sum of the corresponding cyclic inductions with the prescribed multiplicities, by the cyclic fibre theorem. The exterior squares agree everywhere.

At a local element projecting outside $V$, the list of $\sigma$ is

\[
a,\ b,\ b\omega,\ b\omega^2
\]
where $\omega$ is a primitive cube root of unity. The cubes on $B$, the product $ab^3$ and all six pair products are known. If $a^3\ne b^3$, the three pair products over $a^3b^3$ are distinct. Thus the three entries over $b^3$ exhaust the choices and the determinant fixes the last entry. Otherwise take $b=a$ by reordering. After division by $a$, the four exponents modulo three have sum zero and each pair sum occurs twice. Four equal exponents fail this count. Three equal force the fourth equal. Two equal pairs would be opposite, giving at least four zero sums. The remaining multiplicities $2,1,1$ force the repeated exponent to be zero. This is the desired list. On the preimage of $V$ the comparison already holds by cyclic change, and monodromy vanishes by restriction. This proves strong induction.

Finally restrict a binary or ternary cusp of $k$ to $Y$. Its character tests are the Rankin products against the preceding inductions by projection. A pole up to translation requires a twist of the dual of a constituent of equal rank. Such a constituent occurs only in the equal-weight case. It is scalar on $W_{L_1}$, hence splits into lines on $W_Y$ by cyclicity of the quotient. Restrict directly in this case. Otherwise all character tests are entire with the required equations and bounds. Apply \cite{JL} in rank two and \cite[Theorem 1]{CPS} in rank three with the exceptional set empty to obtain strong change. This proves the assertion used in \S{}A.3. For any subgroup acting on the same four letters use its orbits. The possible orbit lengths are one, two, three and four. A length-three orbit comes from a cyclic three. A transitive four-letter action inside the alternating group is Klein or alternating. Thus all orbits except the full alternating case require only cyclic steps.

\needspace{4\baselineskip}
\subsection{The recurrence and the range of the tests}\label{subsec:B.2}
Write $P_i=C_i(U)$ for the prescribed symmetric parameters. Apply Lemma 2.4 with $S_0=1$. The candidates $S_i$ are self-dual and tempered, remain cuspidal in positive degree on towers, agree with the prescription at infinity and through degree four, and have rational arithmetic support at each finite Weil element by the coefficient argument there. In applying that lemma over an arbitrary $X$, the needed strong irreducibility is given by the elliptic open image theorem \cite{Se72}. The exchange argument of Lemma 2.3 starts with this same elliptic system on $X$ itself. In particular neither step requires a totally real field of definition. Regularity in the indicated shift follows from the prescribed elliptic infinity type on $M$, and \cite[\S2.1]{CT} gives local coefficient equivariance in Tate normalization. At potentially multiplicative places there is just one monodromy block of full length after restriction, hence also downstairs. Its arithmetic extremal line is rational. The relative error is a rational root of unity of odd order, hence trivial.

Set

\begin{equation}\label{eq:B.1}\tag{B.1}
R_i=S_i-US_{i-1}+S_{i-2}\quad (i\ge5),\qquad
 S_m-P_m=\sum_{i=5}^m C_{m-i}(U)R_i .
\end{equation}
The second equality is the inhomogeneous binary recurrence with zero initial difference. Coefficients in the next calculations are integral sums of products of inductions of unitary lines along towers. Their tensor products have the same form by Mackey, since components of composita of towers are again reached by towers. For any such coefficient polynomial $F$ of degree at most three, the product for $F(U)R_i$ with any line on any tower has a meromorphic equation with its prescribed local factors. Indeed expansion requires one candidate against powers of $U$ only through the fourth, supplied by the low lifts and Clebsch--Gordan. The rank and infinite parameters of the difference vanish.

When the first traces of such a test vanish at all retained places of absolute degree one, they still vanish after any tower. The estimates in \S{}A.1 apply, since the surviving virtual terms are tempered and unimodular (so the local logarithm at each fixed $p$ is absolutely convergent at one half), the bounded terms at absolute exponent two have mass $O(1/j)$ at one half in the $j$-th unit logarithmic interval, and higher exponents are summable there. We obtain vanishing of all good power traces and by \S{}A.2 vanishing of all local line multiplicities after subnormal restriction wherever monodromy is zero. In detail a subnormal chain in a finite solvable local quotient refines to prime cyclic steps. Realize each prescribed local step successively by Grunwald--Wang \cite{NSW}, preserving the local degree. At the last step prescribe the inverse of the desired local line, allowing enlargement of global character order. Localization and the order at zero give the stated multiplicity. Fourier inversion therefore gives zero trace sum on each abelianization fibre of every such subgroup. For a metabelian finite joint image this gives pointwise zero. In fact a weight of its abelian derived group has a subnormal stabilizer, and the projective multiplicity action has a nilpotent finite central lift since its quotient is abelian. Monomiality there, with scalar restoration as in \S4.6, gives induction of each irreducible from a subnormal line.

\needspace{4\baselineskip}
\subsection{The arithmetic roots and the split supersingular places}\label{subsec:B.3}
Put $C=\mathbb Q(\omega)$, $\omega^2+\omega+1=0$, and let $c,d$ be the quadratic characters of $C,\mathbb Q(\sqrt{-1})$ respectively. All rational data below are restricted to the current field, including both components of a split induction. The six units of the Euclidean ring $\mathbb Z[\omega]$ map bijectively onto its residue units modulo three. The unique ideal generator congruent to one modulo three therefore defines an algebraic Hecke character $\psi$ on ideals prime to three. Let $\psi^\circ$ be its unitary normalization and define $\kappa$ on ideals prime to both two and three by reducing the arithmetic values modulo two and lifting to the cube roots of unity by inverse reduction. Extend this finite character by its ray class. Write

\[
W_0=\operatorname{Ind}_{C/\mathbb Q}\psi^\circ,\qquad
 W=\operatorname{Ind}_{C/\mathbb Q}(\psi^\circ\kappa^{-1}).
\]
The two characters in each restriction to $C$ are reciprocal. Use $x,w$ for traces of $U,W$.

At potential good reduction over $p$ take a Weil element with positive absolute Frobenius exponent $h$, the product of its local exponent with the absolute residue degree. On the geometric special fibre it acts in arithmetic units by a relative Frobenius of degree $p^h$ followed by an isomorphism. Indeed extend the descent maps over a Galois good reduction field using the N\'eron property and reduce. This description applies to the actual prime-to-$p$ torsion action \cite{Sil}, \cite{Ro}, using the inverse Frobenius on the covariant Tate module under our cohomological convention. The degree of one minus this endomorphism gives its integral trace. Taking a power over the good reduction field gives absolute values $p^{h/2}$ and slopes $0,h$ in the ordinary case or $h/2,h/2$ in the supersingular case, with $v_p(p)=1$. The normalized supersingular roots are roots of unity by integrality and Kronecker's theorem. Thus the semisimple normalized Weil image is finite, using finite inertia and a Frobenius power centralizing it. Identities at positive exponents suffice throughout. Fix inertia $i$ and a lift $g$ of Frobenius. Each trace sequence at $ig^a$ satisfies an invertible recurrence by Cayley--Hamilton, also for virtual tensor operations. Hence the identities extend backwards.

At ordinary slope the root ratio has infinite order. The prescribed arithmetic monomials in any one degree are distinct even after common odd powering to $M$. For each powered value, the entry in either rational list over it lies in the field of that value by uniqueness under every automorphism fixing it. Hence any discrepancy gives a nonidentity odd root of unity in the quadratic root field. This forces the field $C$ and the unequal valuations force $p$ split. Unique factorization gives the two roots as a unit times the $h$-th power of one prime generator and its conjugate. In particular this applies at good absolute degree-one places of nonzero trace outside a finite deletion, since supersingularity there forces zero trace for $p>3$. At an ordinary discrepancy, with the adjusted generator the trace in arithmetic units is even precisely when the remaining unit is a sign. Equivalently the action on the three nonzero two-torsion points is then not a three-cycle. Indeed the adjusted generator reduces to one and the other two units modulo two have trace one.

We claim that at every split supersingular prime the candidates are prescribed. Such a prime is at least five. The special fibre cannot have $j=0$, since for $y^2=x^3+b$ the coefficient of $x^{p-1}$ in $(x^3+b)^{(p-1)/2}$ is nonzero when $p\equiv1\bmod3$. Thus its origin-preserving automorphisms have order dividing four. For even $h$ the endomorphism above is multiplication by $p^{h/2}$ followed by such an automorphism. Indeed both compared maps are purely inseparable of degree $p^h$, and a purely inseparable subfield of that index in the function field contains all $p^h$-th powers, already of that index. For odd $h$ the squared normalized trace is an integer at most four with $p^h x^2$ a square, hence zero. The normalized operator then squares to minus identity.

It follows that the local image on $A[4]$ is a two-group. Every element can be represented at positive exponent and has two-power order by these descriptions. Pass to $X_1=XC X(A[4])$, globally a solvable Galois extension by reduction modulo two. At the places in question $U$ is now unramified scalar. Finite inertia in the level-four principal kernel is trivial by the two-adic logarithm, and a Frobenius there has arithmetic trace two modulo four, excluding the trace-zero cases. On $X_1$ test

\[
(U^2-W^2)R_i .
\]
At retained degree-one primes the trace is two modulo four, so ordinary, and the preceding unit calculation gives vanishing. By \S{}B.2 its local standard factor at the designated place is one. There $W$ is unramified with eigenvalues $z,z^{-1}$ of infinite order by the distinct valuations of the split generator. At power $k>0$ the multiplier is $4-(z^k+z^{-k})^2>0$. Thus every power trace of the inertia invariants of $R_i$ is zero. Induction in $i$ starting with the genuine low degrees recovers the full prescribed lists on inertia invariants of $S_i$, since $U$ is unramified. Power sums determine the nonzero eigenvalues with multiplicity, so the invariant space already has full dimension. Each original local element now has a two-power with both lists the same scalar and an odd power with equal lists by comparison over $M$. The odd power is injective on the possible roots of the common scalar. This returns equality downstairs.

\needspace{4\baselineskip}
\subsection{A fourth-degree relation for the line tests}\label{subsec:B.4}
Let $s,V$ be the sign and standard plane of the permutation on nonzero two-torsion. Put $J=1+s-V$ and $K_0=1+s+2V$. Their traces are three on three-cycles and six on the identity respectively, zero elsewhere. The plane is induced from the alternating subgroup in $S_3$, with all components taken on restriction. Consider

\begin{equation}\label{eq:B.2}\tag{B.2}
\begin{aligned}
 Q_*(t)&=(t^2-W^2)(t^2-2(1+s)W^2)
                  +J((2W^2-2)t^2+3-2W^2-W^4),\\
 Q(t)&=Q_*(t)+(1-c)(-2t^2+J(t^2-1))
                          +K_0(1-d)(t^2-W^2).
 \end{aligned}
\end{equation}
We prove $Q(U)R_i=0$ on every local group. The three rows of $Q_*$ for identity, transposition and three-cycle respectively are

\[
(t^2-w^2)(t^2-4w^2),\qquad t^2(t^2-w^2),\qquad
                        t^4-(6-w^2)t^2+(w^2-3)^2 .
\]
At an ordinary element where the trace of $R_i$ is nonzero (otherwise the product $Q(U)R_i$ vanishes trivially), the even row has $x^2=w^2$. On the odd row the two possible traces up to a common sign are $\omega z+\omega^2z^{-1}$ and $\omega^2z+\omega z^{-1}$ with $w=z+z^{-1}$. Their sum is $-w$ and product $w^2-3$. This verifies the third row and both corrections vanish on the required values.

For odd supersingular $p$ the squared trace is $0,1,4$ for even $h$, and zero or $p$ for odd $h$, with the latter nonzero case possible only at three. For inert $p\ne2$ the inert prime generator is $-p$. For odd $h$ we have $x=w=0$ and $J=0$. For even $h$ we have $w^2=4$, $c=d=1$. At $x^2=1$ use the three-cycle row, at $4$ the even row. At zero the permutation must be a transposition since a matrix equal to identity modulo two has trace congruent to one plus its determinant modulo four, here two.

At three $d=(-1)^h$. The permutation is a three-cycle for $x^2=1,3$, identity at $4$ by scalarity and a transposition at zero for even $h$. On $c=1$ we have $w^2\in\{0,3\}$ for odd $h$ and $w^2\in\{1,4\}$ for even $h$. Indeed a uniformizer $1+2\omega$ has angular square minus one and the finite unit factor of the primary character has values in the sixth roots by the principal id\`ele relation. The adjustment is cubic. At $x^2=3,1$ the third row gives respectively $w^2(w^2-3)$ and $(w^2-1)(w^2-4)$. At $4$ the first row vanishes. At zero the transposition row vanishes, and for the identity at odd exponent the corrected second factor is $x^2-4w^2+12$. For $c=-1$ we have $w=0$ and the first two terms of $Q$ give $x^2(x^2-4)$ for $J=0$ and $(x^2-1)(x^2-3)$ otherwise. The last correction can enter only at the identity with odd exponent, where $x=0$. This proves the identity away from two.

\needspace{4\baselineskip}
\subsection{Dyadic fibres}\label{subsec:B.5}
It remains at two to treat potentially good supersingular reduction. Potentially multiplicative reduction was settled in \S{}B.2, and an ordinary discrepancy would require two to split in the Eisenstein field by \S{}B.3. In the supersingular case use the finite joint image of the normalized binary, the comparison group and the auxiliary records. The candidates factor through the binary and comparison images together, since on the kernel of the latter they equal the actual symmetric powers. The angular records are finite here. The local image $H$ in the odd comparison has cyclic tame inertia $I$ and cyclic quotient. To test a particular element with coordinate $h_0$ we may restrict subnormally to the preimage of $\langle I,h_0\rangle$. In this smaller image

\begin{equation}\label{eq:B.3}\tag{B.3}
H'=[h_0,I],\qquad h_0H'=\{a h_0 a^{-1}:a\in I\}.
\end{equation}
This follows by taking the image of the commutator homomorphism on the cyclic inertia.

Write $D$ for the determinant-one binary image (under our cohomological convention, passing to inverse Frobenius on covariant torsion preserves the scalar and permutation tests below). A cyclic or dihedral projective image lifts to a metabelian image, since the rotations lift into a torus. In the remaining solvable cases the projective group is tetrahedral or octahedral, by the finite subgroups of the projective linear group in dimension two. The lifts of different Klein involutions anticommute, giving the full central sign. For even absolute exponent we can normalize on a three-adic lattice by the unit $2^{-h/2}$. The finite image injects on reduction by torsion-freeness of the level-three kernel. Scalar reduction is detected projectively too, after multiplying by a possible central sign. Thus the even-exponent projective group embeds in $A_4$. Equivalently the four lines of the three-torsion carry the projective permutation with sign the determinant modulo three, namely $c$.

Over $XC$ the two-torsion image at two is abelian. Indeed a full $S_3$ would have trivial wild inertia, cyclic inertia of order three and unramified quadratic quotient. Inversion on that inertia requires odd absolute residue degree, so adjoining $C$ removes the quotient. The angular records split into lines there. In the nonmetabelian even-exponent case $D$ is binary tetrahedral. Its derived group is quaternion, of order coprime to $|H'|$. The commutator of the joint group therefore projects onto $D'\times H'$ and is trivial on the abelian records. On a nontrivial cubic coset there are two equally large binary classes with traces $1,-1$. Their separate values are constant as the other coordinate ranges over $h_0H'$. In fact an inertia conjugator in (B.3) can be lifted and its binary coordinate adjusted by $D'\times1$ to a power of the binary element under test, since the latter generates $D/D'$. Each binary class is an orbit under $D'$ itself. Consequently sums over an abelianization fibre with weights $1,x$ separate the two values. On the quaternion subgroup one uses subnormal restriction to its preimage and metabelianity.

Here are the tests to use with this calculation. On the even-exponent group $x^2\in\{0,1,4\}$ and $w^2\in\{1,4\}$, with $w^2=4$ just when $\kappa=1$.

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item For $x=0$ the projective residual image of the element at three is an involution. Over $XC$ take the inverse image of its order-two subgroup, subnormal through the Klein group. Let $\lambda$ be the nontrivial sign on this subgroup. The test $(1-\lambda)R_i$ has zero first traces in absolute degree one. Indeed such primes are split in $C$ and a discrepancy forces repeated eigenvalues modulo three by the ordinary generator calculation or is excluded by \S{}B.3. The binary image on this local subgroup is projectively cyclic. Section B.2 gives $R_i=0$ in trace at the element.
\item For $J=3$ the third row vanishes at $x^2=1$ and at $x^2=4,w^2=1$. If $x^2=w^2=4$, restrict to the projective kernel at three, retaining the element. The test $(1+\kappa+\kappa^{-1})J R_i$ vanishes in first trace at degree one. A scalar matrix modulo three has discriminant divisible by nine. A nontrivial cubic part of the unit multiplying the primary generator would make the difference of the roots have three-adic valuation $1/2$, since the generator is one modulo three. Thus only a sign remains, and when $\kappa=1$ both roots reduce to one modulo two. This forces $J=0$ at such a discrepancy. Locally the binary is scalar on the kernel and the test has multiplier nine at the selected element. The line tests apply.
\item For $J=0$, $x\ne0$, use $(3-J)(U^2-W^2)U^aR_i$ for $a=0,1$. The first traces vanish by parity and \S{}B.3. When $x^2\ne w^2$ the multiplier without $U^a$ is nonzero and constant on the two classes being separated. The fibre calculation, or metabelianity after the Klein restriction for a scalar, gives the assertion. When $x^2=w^2$ the displayed polynomial already vanishes.
\end{itemize}
For odd absolute exponent use on $X$

\begin{equation}\label{eq:B.4}\tag{B.4}
(1-c)UR_i,\quad (1-c)U^2R_i,\quad (1-c)J R_i .
\end{equation}
At an inert degree-one prime nonzero trace precludes an error, and zero trace makes both $x$ and $J$ zero. At the dyadic place $w=0$ on this coset. In the metabelian case use the first test for $x\ne0$ and the last for $x=0,J=3$. At $x=0,J=0$ the polynomial vanishes.

In the remaining case the full group is binary octahedral. Indeed odd exponent gives squared trace zero or two, so parity factors through $D$ and the binary tetrahedral group has no quadratic quotient. The parity is sign. Since $D^{\mathrm{ab}}$ has order two, the binary and odd groups have no common nontrivial quotient and their joint image is the full product. There is one class of transposition lifts with trace zero, since a disjoint transposition exchanges the two lifts, and two equally large classes above four-cycles with traces $\sqrt2,-\sqrt2$. By (B.3) the first two sums in (B.4) on an abelianization fibre give, up to nonzero factors, the difference and sum of the latter two class values of $R_i$. Thus both vanish. For trace zero with $J=3$ the two-torsion image is abelian, since the full symmetric image would have sign $c$ and yield a transposition. Include this abelian record in the fibre. The last test isolates the trace-zero class, proving the assertion. This finishes $Q(U)R_i=0$ everywhere.

\begin{lemma}[Local cases for $Q(U)R_i=0$]\label{lem:B.1}
For a local Weil element of positive absolute Frobenius exponent $h$, the following list records the vanishing mechanisms of \S\S{}B.3--B.5. It suffices to consider $\operatorname{tr}R_i\ne0$. We keep the notation of \S{}B.4. In particular $J=0$ allows either identity or transposition on the two-torsion.
\end{lemma}
Here is a table for (B.2). Write $r=x^2$, $b=w^2$ and use $I,T,C_3$ for the identity, transposition and three-cycle rows of $Q_*$. The last column gives the row that vanishes or the extra term or test needed. All rows concern a possible nonzero error.

\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
\toprule
Reduction or prime & Exponent and sign & Squared traces & Vanishing check \\
\midrule
Multiplicative or split supersingular & Any & Any & No error \\
Ordinary & Split & $r=b$ or shifted pair & $I,T$ or $C_3$ \\
Inert $p>3$ & Odd & $r=b=0$ & $I,T$ \\
Inert $p>3$ & Even & $b=4$, $r=4,0,1$ & $I,T,C_3$ in order \\
$3$ & Odd, $c=1$ & $b=0,3$, $r=3$ & $C_3$ \\
$3$ & Odd, $c=1$ & $b=0,3$, $r=0$ & $T$ or corrected $I$ \\
$3$ & Even, $c=1$ & $b=1,4$, $r=4,0,1$ & $I,T,C_3$ in order \\
$3$ & Any, $c=-1$ & $b=0$ & Corrected rows below \\
$2$ & Even & $b=1,4$, $r=0,1,4$ & $C_3$ or \S{}B.5 tests \\
$2$ & Odd & $b=0$, $r=0,2$ & $J=r=0$ or (B.4) \\
\bottomrule
\end{tabular}
\end{center}
The entries for two and three refer to supersingular reduction after extension. We give the substitutions explicitly.

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item For potentially multiplicative or split supersingular reduction the error vanishes directly by \S\S{}B.2--B.3.
\item In the ordinary case with a discrepancy, $p\equiv1\bmod 3$ and $c=1$. At the identity or a transposition $x^2=w^2$. At a three-cycle $J=3$ and $x=\pm(\omega z+\omega^2 z^{-1})$ or $\pm(\omega^2 z+\omega z^{-1})$. The corresponding row of $Q_*$ vanishes and so do the corrections.
\item For inert supersingular $p\ge5$ and odd $h$, $c=-1$ and $x=w=0$. Both the identity and the transposition are allowed. The first two rows vanish at this pair, as do both corrections. Indeed the curve $y^2=x^3-x+11$ at $11$ has three rational roots after reduction, and trace zero by pairing opposite arguments in the quadratic character sum. For even $h$ one has $c=d=1$, $w^2=4$, with $x^2=4,0,1$ for the identity, transposition and three-cycle respectively.
\item For $p=3$, $c=1$ and odd $h$, $d=-1$ and $w^2,x^2\in\{0,3\}$. Use the three-cycle row at $x^2=3$ and the transposition row or the $K_0(1-d)$ correction at zero. For $c=1$ and even $h$, $d=1$ and $w^2\in\{1,4\}$, with $x^2=4,0,1$ in the three respective rows. For $c=-1$, $w=0$ and $d=(-1)^h$. Use $x^2(x^2-4)$ if $J=0$ and $(x^2-1)(x^2-3)$ if $J=3$, with the last correction vanishing for the identity when the exponent is odd as in \S{}B.4.
\item For $p=2$ and even $h$ over $XC$, $c=1$, $x^2\in\{0,1,4\}$ and $w^2\in\{1,4\}$. Use the three-cycle row or the tests $(1-\lambda)$, $(1+\kappa+\kappa^{-1})J$ and $(3-J)(U^2-W^2)U^a$ of \S{}B.5. For odd $h$, $c=-1$, $w=0$ and $x^2\in\{0,2\}$. The polynomial vanishes at $x=0,J=0$. The tests (B.4) kill the remaining cases $x\ne0$ and $x=0,J=3$.
\end{itemize}

\needspace{4\baselineskip}
\subsection{The single line equation}\label{subsec:B.6}
For a monic polynomial $D$ let $r_j(t;D)$ denote the remainder of $C_j(t)$ modulo $D(t)$. By (B.1) we have the integral identity

\begin{equation}\label{eq:B.5}\tag{B.5}
P_m=S_m-\sum_{i=5}^m r_{m-i}(U;Q)R_i .
\end{equation}
All its twists by a line over any tower therefore have the completed meromorphic equation of finite order by \S{}B.2. For completeness, in $U^bR_i$, $b\le3$, the three candidate ranks are $i+1,i,i-1$ and the partner ranks are at most $b+1,b+2,b+1$. The only equal ranks occur at $i=5,b=3$. The two leading constituents each occur once, giving with the same line $\xi$ the quotient

\[
\frac{\Lambda(s,P_3\times(P_3\xi))}
               {\Lambda(s,P_4\times(P_4\xi))}.
\]
Both self-pairings have a simple pole at the same translated point or are both units there. This uses absence of self twists on every tower, by Lemma 2.4. Every other term is a unit on the right exterior. Reflection proves the left assertion. In particular (B.5) gives a line equation without any power or branch ambiguity.

\needspace{4\baselineskip}
\subsection{Quadratic remainders and the four letters}\label{subsec:B.7}
A fourth-degree relation leaves too many tensor copies of $U$ for a binary twist. We next construct an integral expression using only quadratic remainders. Here we need agreement at degree-one good primes, at infinity, at monodromy and at two. Section B.8 will recover exactly the other local data required.

First suppose $C\subset X$ and the image on $A[3]$ lies in a cyclic six in $\mathrm{SL}_2(\mathbb F_3)$. Use a line $\gamma$ reading the scalar sign, trivial on the three-part. In particular it takes a repeated eigenvalue to the corresponding sign. Set $W_\gamma=\gamma W$ and

\begin{equation}\label{eq:B.6}\tag{B.6}
Q_\gamma(t)=t^2+W_\gamma t+W_\gamma^2-3
                                        -(3-J)(W_\gamma^2-1).
\end{equation}
At any ordinary discrepancy the cubic adjustment in $W$ reduces to one at the prime above three, so the remaining unit cubed is the residual sign. In the even row $x=w_\gamma$, and the last summand cancels $3(w_\gamma^2-1)$. In the odd row the two choices have sum $-w_\gamma$ and product $w_\gamma^2-3$. This proves vanishing of $Q_\gamma(U)R_i$ in first trace at all retained degree-one primes, the zero cases following from \S{}B.3. The same applies on towers. At the remaining potentially good supersingular dyadic places the normalized projective binary image injects into the cyclic residual image by \S{}B.5. The other records are abelian there except for the tame odd image, itself metabelian. Thus \S{}B.2 proves the identity at two on the entire local group. Put

\[
V_m(D)=S_m-\sum_{i=5}^m r_{m-i}(U;D)R_i .
\]
For $D=Q_\gamma$ this agrees with the true prescription in the indicated comparisons. After multiplying by a native binary test the expression is analytic in the required meromorphic sense with its own exact equation. Indeed the partner of any candidate involves at most $U^2=1+P_2$ times the binary, available by \cite[Theorem M]{Ram} and \cite[Theorems A and 5.1]{KS} with the local conventions of \S{}A.3. Lines used in the coefficients only require cyclic changes.

Return to arbitrary $X$. Put $D_0(t)=t^2-W_0^2$, $V^0=V_m(D_0)$. This expression too has the required analytic products. The projective residual action at three is in $S_4$ with sign $c$. From its quotient $S_3$ by the normal Klein four take the character

\[
F_0=3-(1+\operatorname{sgn}-V_2),
\]
where $V_2$ is the standard plane of that quotient. It is zero on projective three-cycles and three elsewhere. We claim the first traces of $F_0 D_0(U)R_i$ and its multiple by $U$ vanish at degree one. For an ordinary discrepancy the repeated residual eigenvalue forces a scalar or a projective three-cycle. In the scalar case the discriminant argument in \S{}B.5 leaves only a sign relative to the unadjusted generator. For an inert zero trace both traces $x,w_0$ vanish and at split supersingular primes \S{}B.3 applies.

At the remaining supersingular dyadic places, on the even-exponent subgroup we need only the preimage of the normal Klein four, a subnormal restriction. The projective injection there makes the binary image metabelian. The angular, permutation and tame comparison records together with it still have metabelian image. On the odd coset $F_0=3$ and $w_0=0$ in trace. In a metabelian binary group the individual tests suffice. Otherwise use the octahedral argument of \S{}B.5 with weights $x^2,x^3$, which separate the two nonzero traces, the zero trace being killed already. Thus at two $F_0 D_0(U)R_i=0$ as a parameter. By (B.1) the error $P_m-V^0$ in these comparisons is supported on projective three-cycles.

On $X'=XC$ use the four-letter character of $A_4$ in its two forms

\begin{equation}\label{eq:B.7}\tag{B.7}
B=\operatorname{Ind}_{C_3}^{A_4}1
                  =1+\operatorname{Ind}_{V_4}^{A_4}\eta ,
\end{equation}
where $\eta$ is a nontrivial Klein line. The nonconstant three has exactly those three nontrivial weights. Use all orbits on restriction to the actual image. Every three-cycle fixes exactly one letter. For each component field $Y$ of the first expression we have the true binary by \S{}B.1. The residual image at three there is contained in a cyclic six. To obtain fresh higher candidates let $P=MX'(A[3])$. It has the true family by solvable change over $M$. Over $Y$ its group embeds in the product of the original odd group and a cyclic six. Its Sylow two has order at most two. The possible involution fixes $M$ and acts on $A[3]$ by $-I$, the unique involution in that cyclic six. It therefore centralizes all of $\operatorname{Gal}(P/M)$, since $X'\subseteq X(A[3])$ by the Weil pairing and the action on $A[3]$ is faithful over $M$. The fixed field of this Sylow subgroup is Galois of odd degree over $Y$ and carries the true family by cyclic changes from $M$, since the fixing subgroup is central in the solvable group $\operatorname{Gal}(P/M)$. Use this field for the comparison on $Y$. In particular no original high candidate is changed through a nonnormal quartic.

On $X'$ form

\[
D'=\sum_Y\operatorname{Ind}_{Y/X'}V_{m,Y}(Q_\gamma)
                                      -B\,V^0|_{X'}.
\]
Use the second expression in (B.7) for the last term, so only cyclic change is needed there. At degree-one primes the fixed letters have relative degree one, and at two all local identities have been proved on full groups. Thus in these comparisons $D'$ represents the restriction of $P_m-V^0$. At infinity and potentially multiplicative places all component comparisons are exact. For $X'=X$ take $V=V^0+D'$. Otherwise let $\theta$ be a nontrivial line of $A_4/V_4$ pulled to $X'$ and set

\begin{equation}\label{eq:B.8}\tag{B.8}
V=V^0-\operatorname{Ind}_{X'/X}(\theta D').
\end{equation}
The two angular orientations of the cubic quotient are interchanged by an odd permutation, so the induced line has trace $\omega+\omega^{-1}=-1$ on every projective three-cycle. Off these cycles the error being corrected vanishes. This proves the claimed comparisons for $V$ without a denominator.

On any tower from $X$ take all base extension components. Over each old component field the new one is a tower, and a binary cusp native to the final base changes to every new component by the quadratic, cyclic and alternating quartic cases of \S{}B.1. If the changed binary splits, keep both line summands on that component. Thus $V$ has meromorphic completed products of finite order with its own equation for every such binary test and every line on every tower. All inductions use the ordinary local projection laws, whose global induction constants multiply to one.

\needspace{4\baselineskip}
\subsection{Local factors at the remaining odd places}\label{subsec:B.8}
Write $D=P_m-V$. It has rank zero, vanishes at infinity, at two and at all places of nonzero monodromy, and is a tempered virtual prescription. With every line on every tower its completed product has the predicted equation by \S\S{}B.6--B.7. The first traces vanish at retained degree-one primes. Apply the phase lemma of \S{}A.1 to the line-twisted difference itself: its tempered unimodular virtual support ensures absolute convergence of the fixed-$p$ logarithm at one half, its first traces vanish in absolute degree one, the absolute exponent-two terms have the summable squared masses of \S{}B.2, and its signed degree is zero. Separation by lines therefore gives zero good power traces. At unramified places these determine the full virtual parameter. For the remaining finite set $S$ we claim, at each $v\in S$, that the standard factor and dual factor of $D_v$ twisted by any local line are one. Prescribe a finite character there and highly ramified characters at the other members of $S$, using Grunwald--Wang with order enlargement. All other discrepancies disappear. The lone ratio and its dual are units for $\Re s\ge1/2$ by temperedness. Reflection implies the ratio has no divisor anywhere. As a rational function of $q_v^{-s}$ with constant term one it is identically one. Unramified translations allow arbitrary local lines. The same argument holds on all towers.

Use a fixed global additive character and its trace pullbacks. The global epsilon product of $D$ is now one, also after any finite-order character twist. Prescribing that character locally at $v$ and the trivial character at the other members of $S$ shows that the local epsilon quotient is unchanged. In particular translations by finite-order unramified characters give arbitrarily small imaginary periods to an exponential of integral conductor exponent. The exponent is zero. Hence this quotient is a constant $e_v$ unchanged by any line twist, and $\prod_{v\in S}e_v=1$.

For a prescribed quadratic extension of $X_v$ take a global quadratic extension with that completion and split at all other members of $S$, by weak approximation of square classes. At the chosen place upstairs the epsilon quotient is $e_v^2$, by the upper product-one relation and the two unchanged copies at each other place. Thus a local plane induced from a line over this quadratic has trivial standard and dual factors against $D_v$ and epsilon quotient $e_v^2$ by local induction, since the induction constant has exponent $\dim D_v=0$.

At an odd residue characteristic every irreducible Weil plane is a line induction from a quadratic extension. After an unramified twist it has finite image, since a Frobenius power centralizing inertia is scalar by Schur. The projective group is solvable. Tetrahedral and octahedral groups have no nontrivial normal odd wild subgroup and cannot be cyclic by cyclic as tameness would require. A cyclic projective image gives commuting operators. In the dihedral case the rotations lift to commuting matrices and the two eigenlines are interchanged. This proves the assertion. For a special block of length $a$ the basic twist has zero virtual inertia-invariant Frobenius list by the standard factor calculation, since $D_v$ has no monodromy. The shifted standard factors are therefore one and the extra determinant in the epsilon formula is one. The $a$ shifted Weil epsilon factors give $e_v^{a\dim T_0}$ for basic type $T_0$. This includes nontempered twists. Thus for any binary family the standard and dual factors agree individually and the global epsilon products agree. We have used no claim that the odd local comparison image is nilpotent.

It remains to check the exteriors. With a native binary cusp $\Theta$ compare the true product to the Rankin product with $S_m$. The two lists differ at most on a set $\mathcal E$ of natural density zero by Lemma 2.4. On approaching a point $1+it$ from the right at real part $\sigma$, Cauchy--Schwarz bounds the modulus of the incomplete logarithmic difference by the geometric mean of

\[
4(m+1)^2\sum_{v\in\mathcal E,\ j\ge1}\frac{q_v^{-j\sigma}}j,\qquad
       \sum_{v,\ j\ge1}\frac{|\operatorname{tr}\Theta_v(g_v^j)|^2}
                                  {j q_v^{j\sigma}} .
\]
The first is $o(\log(1/(\sigma-1)))$ by partial summation. The second is $O(\log(1/(\sigma-1)))$ by the incomplete self-pairing. Its nonnegative series converges for $\sigma>1$ by Rankin theory, or by applying Landau's theorem to its logarithm. Thus the meromorphic quotient has order zero on the line. Finite omissions are units there by temperedness on the elliptic side and the strict center bounds on the other side (Luo--Rudnick--Sarnak and M\"uller--Speh, reported in \cite[\S1.1, discussion following (1.1) and n. 1]{BB}). The same estimates give absolute convergence farther right. The left assertion follows by duality. Only $m=1$ allows a translated duality pole. This proves the asserted comparison, including an additional line on the field of the binary test.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}